\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox,afterpage}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage[hidelinks,bookmarksnumbered,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Integral cell modules over parameter cones},
  pdfauthor={Yifeng Zhang},
  pdfsubject={Integral transfer, common Laurent bases and face filtrations},
  pdfkeywords={Hecke algebras, unequal parameters, Coxeter groups, cells, semicontinuity}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathcal H}

\newcommand{\ba}{\mathbf a}

\newcommand{\spc}{\operatorname{sp}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title{Integral cell modules over parameter cones}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\begin{document}
\begin{abstract}
Kazhdan--Lusztig cell modules depend on the ordered parameters of their Hecke algebra. Two weights in the same parameter cone need not induce a map between their coefficient rings preserving the parameters. In finite rank, assuming P1, P2 and P4 on a dense set of positive integral directions, we construct a common Laurent basis realizing the operator-degree formula on the closure of a nonnegative rational polyhedral cone on which all $a$-values are linear. Assuming P1, P2, P4 and P15 at every nonnegative integral weight, we showed cell modules admit filtrations whose successive quotients are direct sums of the evaluated models.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Kazhdan and Lusztig \cite{KL} defined cells by multiplication in the
canonical basis of a Hecke algebra. In the unequal-parameter theory
\cite{LusztigBook} the cells and their modules depend on the order of
the parameters. Geck studied the use of ordered parameters, asymptotic
algebras and parabolic induction \cite{Gcompute,Giso,GeckRelative,GeckInd}.
Bonnaf\'e \cite{BonSemi} formulated two semicontinuity conjectures.
The first concerns the partitions on the facets of an arrangement.
The second asks for a filtration of an integral module at a face by
modules from an incident chamber. In the dihedral case both assertions
appear in \cite[Propositions~5.1--5.2]{BonSemi}. The ordering by
Lusztig's values is suggested in the discussion of Conjecture~B
in \cite{BonSemi}.

In type $B$ the asymptotic cells and their orders were studied in
\cite{BI,BonnafeAsym,BonnafeCells,GIAsym}. For semicontinuity in this
type and order comparisons on character labels see
\cite[Theorem~4.9]{ZS} and \cite[Theorem~1.1(1)--(2)]{ZOrder}.
Under finite character hypotheses,
\cite[Corollary~3.6]{ZS} gives one basis for all lower sets.
For transfer under refinement in finite type and in type $B$ see
\cite[Theorems~5.2 and 5.5]{ZS}. The finite construction
\cite[Theorem~4.2 and Corollary~4.4]{ZFinite}
preserves two-sided products, one-sided sections and base change.
For infinite groups \cite[Definition~2.1 and Proposition~6.1]{ZAffine}
assumes finitely many left cells and uses refinement to identify
the sections. For affine examples, including incidence within
the hyperplane of zero middle weight in type $\widetilde C_n$,
see \cite[Theorems~6.4 and 7.2]{ZAffine}.
The projected bases for lower sets in \cite[Lemma~4.1]{ZFinite}
and \cite[(6.3)]{ZAffine} extend here to infinitely many left
cells. We deduce refinement under the stated hypotheses and
allow a whole antichain of finer two-sided cells in one section. We filter individual cell modules.
A cellular basis of the entire algebra in the sense of
Graham and Lehrer \cite{GrahamLehrer} is a separate requirement.

\roomfor{6}
Even for identical cells, the parameter rings need not admit
a map carrying each parameter to its namesake. The weights $(1,2)$
and $(2,3)$ on two independent classes have incomparable kernels.
We compare the modules by evaluating one common module.
For this we use specialization of the degree cuts
\cite[Theorem~4.5]{SeriesII} and the linearity criterion
\cite[Theorem~6.1]{SeriesIII}. The uniform bound on the number of
levels comes from \cite[Theorem~3.5 and Corollary~5.7]{SeriesIII}.

For a single integral weight the finite bounded lifts in Tang's notes
\cite[round~18, \texttt{main\_progress.md}, 14 November,
15:10 UTC, \S\S1--6 and 18:30 UTC, \S37.3]{TangNotes} and the operator minimum
in \cite[Theorem~4.11]{SeriesII} give the starting point for comparison.
Here the basis and its inverse must have finite columns over the
same Laurent ring, even when two value forms change their order
and when coefficients cancel on evaluation at a face.

We summarize the results. Let $(W,S)$ have finite rank, let $\bar S$
be the set of conjugacy classes of simple generators and put
$\Lambda=\Z[\bar S]$. A weight $L$ is a homomorphism from this lattice to a totally
ordered abelian group. Its coefficient ring is
$A_L=\Z[\operatorname{im}L]$. Integral weights have values in $\Z$.
The zero set consists of the $s$ with $L(\bar s)=0$.
A weak specialization $Y\to X$ is induced by a weakly increasing
homomorphism of the images carrying $Y$ to $X$.

Write $T_w,C_w$ for the standard and canonical bases. The degree
$\deg_L$ is the largest exponent of a coefficient, extended to
algebra elements by taking the maximum in the standard basis.
Put $\deg_L0=-\infty$. For the coefficient of $C_z$ in $C_xC_y$
write $h_{x,y,z}$ and let $\ba_L(z)=\max_{x,y}\deg_L h_{x,y,z}$
when this maximum exists. A nonzero coefficient gives a left
preorder relation $z\le_L y$ and a right relation $z\le_R x$.
These generate the respective preorders and together generate the
two-sided preorder. Cells are the equivalence classes. A lower set
contains all predecessors of its members. The module of a cell
is its weak lower span modulo the strict lower span.

The operator degree is $\mu_L(h)=\max_{y\in W}\deg_L(hT_y)$.
On a relatively open rational polyhedral cone $\mathcal C$ with
fixed coordinate signs put
\[
 \Xi=\Lambda/\{\lambda:L(\lambda)=0\text{ on }\mathcal C\},
 \qquad A=\Z[\Xi].
\]
Over $A$ use the Hecke algebra with simple parameters
$v^{\bar s}$, writing $\bar s$ also for its image in $\Xi$.
For $L\in\overline{\mathcal C}$, evaluation $\operatorname{ev}_L$
sends $v^\lambda$ to $v^{L(\lambda)}$ and fixes $T_w$.
A weight is generic on $\mathcal C$ if it induces an injection
on $\Xi$. We include ordered weights satisfying the defining signs,
and use weak inequalities for the closure. By the integral
hypothesis on a zero set we mean the four conditions
{\rm(H1)--(H4)} of Section~\ref{sub:properties} at every nonnegative
integral weight with that zero set. They follow from P1, P2, P4
and P15 there. Without a specified zero set the hypothesis refers
to all of them. Density of positive integral directions refers to
the normalized positive simplex.

\begin{theorem}\label{th:mainIV}
\leavevmode
\begin{enumerate}
\item For a weak specialization $Y\to X$ under the integral
hypothesis on both zero sets, each $X$-cell module has a basis
adapted to all two-sided lower sets at $Y$. If the difference of two nested lower sets is a union of
pairwise incomparable two-sided $Y$-cells, the corresponding
subquotient is a direct sum of specialized $Y$-cell modules.
\item Assume P1, P2 and P4 on a dense set of positive integral directions.
Suppose $\mathcal C$ is nonnegative and $\ba_L(w)=L(a_w)$ on the cone
for some $a_w\in\Xi$ for every $w$. There is a common Laurent basis
$(Y_w)$ over $A$ satisfying
\[
       \mu_L\Big(\sum_w c_w\operatorname{ev}_L Y_w\Big)
            =\max_w\big(\deg_L c_w+L(a_w)\big)
\]
at every $L$ in the closed cone, for every finitely supported family
$c_w\in A_L$. The inverse change of basis also has finite
columns with a uniform linear bound on the support lengths.
Write $\rho_L$ for the matrix of left multiplication in the standard basis.
For each $w$ the matrix
$[v^0]\rho_L(v^{-L(a_w)}\operatorname{ev}_L Y_w)$
is constant on the relative interior of each face of
$\overline{\mathcal C}$.
\item Under the integral hypothesis, constancy of two-sided cells
on $\mathcal C$ gives modules over $A$ whose evaluations are the
cell modules throughout $\mathcal C$. The transitions between generic
orders compose on each side. On two-sided sections they also preserve
multiplication and inversion.
\item Under the same hypothesis, if $Y\in\mathcal C$ and
$X\in\overline{\mathcal C}$ with the two-sided partition constant
on $\mathcal C$, every $X$-cell module has a finite filtration.
The sections are direct sums of evaluations at $X$ of the common
modules for the constituent $Y$-cells, in decreasing order of their
values at $Y$. The inclusions split over $A_X$ and survive arbitrary
base change.
\end{enumerate}
\end{theorem}

Section~\ref{sec:pre} gives the common conventions and inputs.
Section~\ref{sec:refine} proves integral transfer, including a version
with weaker hypotheses at the two ends. Section~\ref{sec:laurent}
constructs simultaneous lifts one ray at a time.
Section~\ref{sec:modules} treats transport, two-sided orders
and transitions on a single column. The composition assertion
in Theorem~\ref{th:mainIV}(3) follows from
Theorem~\ref{th:transport} for two-sided cells and
Theorem~\ref{th:columns}(2) for one-sided cells. Section~\ref{sec:incidence} compares
preorders after identifying the elements of each wall cell and
establishes the integral filtrations.

\section*{Declaration of AI use}
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist
with literature searches, proof drafting and revision, the development of
computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text
and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\section{Preliminary}\label{sec:pre}
\subsection{Weights, cells and their modules}\label{sub:weight}
Fix a finite-rank Coxeter system $(W,S)$ and write $m_{st}$ for the
order of $st$. Use $\ell$ for length, $\le$ for Bruhat order and
$\mathcal B_j=\{w:\ell(w)\le j\}$. A dot between factors denotes
addition of lengths. The standard parabolic $W_K=\langle K\rangle$
is spherical if finite, in which case its longest element is $w_K$.
We use exchange, parabolic decomposition and the subword criterion
\cite{BjBr,Humphreys}. In particular every Bruhat antichain is finite
by Higman's lemma on words in a finite alphabet \cite{Higman}.

The basis of $\Lambda=\Z[\bar S]$ is indexed by the components of the
diagram obtained by retaining just the odd finite edges.
Write $L(s)=L(\bar s)$, extend by addition along reduced words and
take the target to be $\Gamma_L=\operatorname{im}L$
\cite[Proposition~2.2]{BonSemi}. Positivity and nonnegativity refer
to the simple values. The Hecke algebra $\HH_L$ over
$A_L=\Z[\Gamma_L]$ has basis $(T_w)$ and relations
\[
  T_xT_y=T_{xy}\quad(xy=x\cdot y),\qquad
  T_s^2=1+(v^{L(s)}-v^{-L(s)})T_s.
\]
The bar sends $v^g$ to $v^{-g}$ and $T_w$ to $T_{w^{-1}}^{-1}$.
We use the bar-fixed basis for the negative-power convention of
\cite[\S\S3--6]{LusztigBook}, \cite[\S1]{BonSemi},
\[
   C_w=T_w+\sum_{y<w}p_{y,w}T_y,\qquad
   p_{y,w}\in\bigoplus_{g<0}\Z v^g,\qquad C_x C_y=\sum_z h_{x,y,z}C_z .
\]
Put $p_{w,w}=1$. The linear anti-involution $*$ inverts the indices in
either basis. The trace $\tau$ extracts $[T_1]$ and satisfies
$\tau(T_xT_y)=\delta_{x,y^{-1}}$. A superscript or subscript will
indicate the weight when needed.

Write $m_i(w)$ for the number of occurrences of
the simple class $i$ in a reduced word. At an order
injective on $\Lambda$ an exponent $\gamma$ of
$p_{z,w}$ satisfies
\begin{equation}\label{eq:geckbox}
             |\gamma_i|\le m_i(w)-m_i(z)
                              \qquad(i\in\bar S).
\end{equation}
For positive orders use Geck's polynomiality for the
coefficient and its bar conjugate
\cite[Lemma~3.2]{Gcompute}, with one independent
variable per simple class. See also
\cite[Proposition~5.4]{LusztigBook}. For $z=w$ the
claim is immediate. The sign changes recalled below
give the assertion for arbitrary injective orders.
Triangular inversion preserves the estimate by
addition along chains.
For $z\le w$ at positive equal weights $a$, the lowest term of $p_{z,w}$ is $(v^a)^{\ell(z)-\ell(w)}$
with coefficient one, by the constant term assertion
of the same lemma. For the bar coefficients
$[T_z]\overline{T_w}$ we use the standard triangular
recursion of \cite[\S\S4--5]{LusztigBook}. The equation
for $p_{z,w}$ uses only bar coefficients with both
indices in $[z,w]$ and coefficients $p_{u,w}$ with
$z<u\le w$.

In the notation of the introduction the side is indicated by the
subscript in $\le_L,\le_R,\le_{LR}$. Use $\sim_\bullet^X$ for
mutual reachability at weight $X$ and side $\bullet=L,R,LR$.
It suffices to use products by simple generators, since they generate
the algebra. In particular $x\cdot y\le_R x$ and $x\cdot y\le_L y$.
For a cell $E$, the weak lower set consists of the predecessors of
the elements of $E$, and its strict version omits $E$. The quotient
of their canonical spans is denoted $V_E^X$. It has the images of
$C_w^X$ for $w\in E$ as a basis and, in the two-sided case, carries
both actions and a product. Augmentation $v^g\mapsto1$ yields the
integral $\Z W$-module $\widehat V_E^X$
\cite[\S8]{LusztigBook}, \cite[\S2]{BonSemi}.

We recall the simple-product rule used in the examples. At positive
parameters $C_s C_y=(v^{L(s)}+v^{-L(s)})C_y$ for $sy<y$.
For $sy>y$ start with $C_{sy}$ and add multiples $M^s_{z,y}C_z$
for $z<y$, $sz<z$. In descending order the bar-fixed multiple
has the same nonnegative part as
\[
       v^{L(s)}p_{z,y}-
       \sum_{\substack{z<u<y\\su<u}} M^s_{u,y}p_{z,u}.
\]
For the right rule apply $*$. See \cite[\S6.3 and Corollary~6.7]{LusztigBook}.
At $L(s)=0$ one has $C_s=T_s$ and $C_s C_y=C_{sy}$
by bar invariance and triangularity, since multiplication by $T_s$ then permutes the standard basis.

At positive weights the right descent set is constant on a left cell
\cite[\S8.6]{LusztigBook}. Changing signs on any set of
weight classes gives an isomorphism $T'_s\mapsto\epsilon_s T_s$,
where $\epsilon_s=-1$ on the changed classes and $1$ elsewhere.
It takes $C'_w$ to $\epsilon_w C_w$ for the resulting sign
character and commutes with $*$. Thus the preorders are
unchanged, and one twists each external action accordingly
\cite[Proposition~2.4 and Corollary~2.5]{BonSemi}.

\subsection{Arrangements and specialization}\label{sub:arr}
Take finitely many nonzero $\lambda\in\Lambda$ up to rational
proportionality. The hyperplanes $L(\lambda)=0$ form a rational
arrangement, complete if it contains all coordinate hyperplanes.
A facet prescribes a consistent sign for each form, a chamber only
nonzero signs. Write $F\subseteq\overline{F'}$ when some signs on
$F'$ are allowed to become zero to give $F$. For a complete
arrangement let $W_F$ be generated by the zero-weight simple
reflections on $F$. Write $\operatorname{tr}_\bullet^F$ for the
equivalence generated by multiplication by $W_F$ on the given
side or sides and $\vee$ for the equivalence generated by a union.

We use the ordered version of Bonnaf\'e's conjectures
\cite[\S\S3.B--3.E, 4]{BonSemi}. Conjecture~A asks for a
finite complete arrangement satisfying the following for
each side.
\begin{enumerate}
\item[(a)] The partition is fixed on every facet $F$, defining
$\sim_\bullet^F$.
\item[(b)] With $C$ ranging over the incident chambers one has
\begin{equation}\label{eq:join}
          {\sim_\bullet^F}
          =\operatorname{tr}^{F}_\bullet\ \vee\
                 \bigvee_{F\subseteq\overline C}{\sim_\bullet^C}.
\end{equation}
\end{enumerate}
For this formulation by a join see
\cite[Remarks~3.5--3.6]{BonSemi}.
The inclusion from right to left in~\eqref{eq:join} is
called refinement here. The converse is generation.
When A holds, the smallest such arrangement is the essential
arrangement \cite[Proposition~3.11]{BonSemi}. Conjecture~B
uses this arrangement. Fix a cell $E$ on $F$ and a weight
in one incident chamber. The chamber cells in $E$ are to be
grouped in finitely many blocks with smaller cells placed in
the same or earlier blocks. The integral module of $E$ should
have a filtration whose sections are the direct sums of the
chamber modules in these blocks. A positive-domain statement
uses only strictly positive weights, so the translations in
\eqref{eq:join} are trivial.

\roomfor{5}
\begin{lemma}[Finite sign tests, {\cite[Lemma~2.1]{SeriesII}}]\label{lem:sign}
The signs of a finite list of integral linear forms at an ordered
weight are realized at an integral weight. Within a fixed word ball,
the columns of both transition matrices between standard
and canonical bases and products with both inputs in
the ball are determined by finitely many sign tests with linear
forms representing the exponents.
\end{lemma}
For the finite specialization step see also \cite[Lemmas~4.1--4.2]{TangDom}, \cite[Lemma~2.2]{ZS}
and \cite[Lemma~2.2]{ZFinite}.

A weak specialization $Y\to X$ is a homomorphism
$\psi:\Gamma_Y\to\Gamma_X$ preserving nonnegativity with
$\psi Y=X$. Extension along $v^g\mapsto v^{\psi g}$,
denoted by $\spc$, identifies the standard bases. One has
\begin{equation}\label{eq:trans}
       \spc(C_w^Y)=C_w^X+\sum_{z<w}n_{zw}C_z^X,\qquad
                              n_{zw}\in\Z .
\end{equation}
Indeed both triangular changes have nonpositive exponents,
and bar invariance of the resulting entries forces exponent
zero. For positive integral walls in type $B$ this argument
occurs in \cite[proof of Lemma~4.10]{TangP}. See
\cite[Lemma~5.1]{ZS}, \cite[Lemma~2.1]{ZFinite}
and \cite[(2.1)]{ZAffine} for these integral transitions.
The lexicographic lift $(X,Y)$ has
$X$ as first coordinate and specializes weakly to $X$.
We will also use the description of orders in
\cite[Appendix~A, Proposition~A.6]{BonSemi}. On a
finite-rank lattice any weight is equivalent, after
identifying the image as an ordered group, to a finite
lexicographic list of real linear forms. Each successive
form is needed only on the common kernel of the preceding
ones and may be extended to the whole space. The length
of the list is at most the rank of the lattice.

\subsection{The leading ring and the integral hypothesis}\label{sub:properties}
For $p\in A_L$ let $\deg p$ be its largest exponent, with
$\deg0=-\infty$. Write $[v^g]p$ for its coefficient at $g$.
A fold is the choice of the stationary term at a descent in a
standard product. Its coefficient is $v^{L(s)}-v^{-L(s)}$ and it
is omitted if zero. The number of folds is bounded in finite rank
\cite[Theorems~1.3--1.5, (1.2)--(1.3)]{CHbound}, independently of
the weights. For the root argument see
\cite[Theorem~B.1 and (B.2)]{CHbound} and for its use in degree
estimates see \cite[\S2.3 and Proposition~5.1]{SeriesII}.
Negative triangular basis changes preserve the global upper bound.
For integral weights put
\[
 \ba_L(z)=\max_{x,y}\deg h_{x,y,z},\qquad
 \Delta_L(z)=-\deg\tau(C_z),\qquad
 \gamma_{x,y,z^{-1}}=[v^{\ba_L(z)}]h_{x,y,z}.
\]
Thus $\Delta$ may be infinite, and $\ba\ge0$ by $h_{1,z,z}=1$.
At ordered weights we use the same definition of $\ba$
when the maximum exists. An index $d$ is distinguished if
$\ba(d)=\Delta(d)$, and then
$n_d=[v^{-\ba(d)}]\tau(C_d)$.

By the \emph{integral hypothesis} on a zero set we mean that
every nonnegative integral weight with that zero set has the
following properties. We list the exact inputs so that the
statements for general systems are conditional only where
indicated.
\begin{enumerate}
\item[(H1)] One has $\ba\le\Delta$. The value weakly increases
on moving down the two-sided preorder. A comparison at equal
value on any side implies equivalence on that side.
\item[(H2)] The leading product
$t_xt_y=\sum_z\gamma_{x,y,z^{-1}}t_z$ on
$J=\bigoplus_w\Z t_w$ is associative, with $t_w^*=t_{w^{-1}}$.
A nonzero summand requires $x,y,z$ in one two-sided cell,
$z\sim_L y$, $z\sim_R x$ and $x\sim_L y^{-1}$.
\item[(H3)] Each left cell $D$ contains a unique distinguished
element $d$, with $d=d^{-1}$ and $n_d=\pm1$. The idempotent
$f_D=n_dt_d$ selects $D$ by right multiplication and $D^{-1}$
by left multiplication. The trace $\tau_J$ given by $n_d$ on
$t_d$ for distinguished $d$ and zero on other basis elements
satisfies $\tau_J(t_x^*t_y)=\delta_{xy}$.
\item[(H4)] On a level of $\ba$, every coefficient operator
of the left action commutes with every coefficient operator
of the right action. Here the actions are on the quotient
of the span of indices of value at least that level by the
span of those of strictly larger value.
\end{enumerate}
These are the usual consequences of Lusztig's P1--P15
\cite[\S\S14,18]{LusztigBook}. In particular (H3) uses
P2, P3, P5--P7 and P13, with no global unit required.
Under P4, condition (H4) is equivalent to the independent-parameter
identity P15 of \cite[\S14.2]{LusztigBook}. For endpoints of equal
value every contributing intermediate index must have that same
value, by P4. Extracting the two coefficients separately gives
(H4), and summing recovers P15. See also
\cite[p.~5, P15]{BonnafeAsym} and \cite[\S2, P15]{Giso}.
This argument uses neither P9 nor P10. Compare the formulation in
\cite[\S14.15]{LusztigBook},
\cite[Proposition~2.3]{ZFinite} and \cite[\S2]{ZAffine}.
For the weaker hypotheses used below, P1 and P4 refer
just to the first two statements of (H1), and P7 to
cyclic symmetry of $\gamma$. Property P2 says that
$\gamma_{x,y,d}\ne0$ for distinguished $d$ requires
$x=y^{-1}$. We use these labels also at
zero or signed weights with the same formulas.
In the numbering of \cite[\S14.2]{LusztigBook}, P9
and P11 require that a comparison at equal value
give equivalence on the left and on both sides,
respectively. P13 requires a unique distinguished
$d$ in each left cell and $\gamma_{x^{-1},x,d}\ne0$
for every $x$ of that cell.

Write $J[e]$ for the lattice on the indices of a fixed value $e$.
The graph joining $y$ to $z$ if $[t_z](t_x t_y)\ne0$ for some $x$
has components called columns. Inversion gives the components of
the right graph, called rows. The joint graph uses both kinds of edges.
A ring is right $s$-unital when every finite list admits a common
right unit \cite[Proposition~2.11]{Nystedt}.
Use {\rm(T)} for existence of the maxima, P1, P4 and P7.
Under {\rm(T)} and {\rm(H4)} the graph components are the ordinary
cells and comparison at equal value implies equivalence
\cite[Proposition~4.9]{SeriesII}. At integral weights P1 and P4
give {\rm(T)} by \cite[Lemma~4.1]{SeriesII}. With P2 and P15 this
gives {\rm(H1)--(H4)} by \cite[Corollary~4.10]{SeriesII}.
On a fixed zero set the integral hypothesis transfers these
conditions to all ordered weights there \cite[Theorem~3.1]{SeriesII}.
For type $A$ with a common positive weight we use
\cite[Corollary~5.6 and Theorem~5.10]{GeckMurphy}.
Row insertion of a permutation in one-line notation
gives its insertion and recording tableaux. In each
row replace the first entry larger than the incoming
letter, inserting the displaced entry into the next
row. Append at the end if there is no larger entry,
and record the step in the new box. A two-sided
cell is specified by the shape, a left cell by the
recording tableau and a right cell by the insertion
tableau. The distinguished elements are the involutions.
Within a shape the leading basis multiplies as matrix
units with these row and column indices. The distinguished
signs in this normalization are all $+1$.
For permutations the lengths of the first row and
first column are the maximum lengths of increasing
and decreasing subsequences, respectively
\cite{Schensted}.

\subsection{Zero weights}\label{sub:zero}
Suppose $L$ vanishes exactly on $I$ and is positive elsewhere.
Let $G=W_I$,
$\widetilde S=\{gsg^{-1}:g\in G,\ s\in S\setminus I\}$ and
$\widetilde W=\langle\widetilde S\rangle$. By
\cite[Proposition~2.1]{Gal} and \cite[Theorem~1.1 and Corollary~1.4]{BonDyer},
$(\widetilde W,\widetilde S)$ is a Coxeter system and
$W=\widetilde W\rtimes G$. Its weight at $gsg^{-1}$ is
$L(s)$. In the decomposition $w=xg$ with $x\in\widetilde W$ and
$g\in G=W_I$, the length of $x$ in the positive system is the
number of letters outside $I$ in a reduced word of $w$
\cite[Corollary~1.3]{BonDyer}.
Bonnaf\'e \cite[Proposition~2.10 and Corollary~2.13]{BonSemi}
identifies the Hecke algebra with the corresponding crossed
product. For $x,y\in\widetilde W$ and $g,h\in G$ one has
\begin{equation}\label{eq:zero}
 C_{xg}=\widetilde C_x T_g,\qquad
 C_{xg} C_{yh}=\sum_z\widetilde h_{x,gyg^{-1},z} C_{zgh}.
\end{equation}
The left, right and two-sided cells are respectively
$G\widetilde D$, $\widetilde D G$ and $G\widetilde D G$,
taking a cell $\widetilde D$ on the corresponding side.

The passage of {\rm(H1)--(H4)} from the positive system to $W$
follows from \cite[\S2]{ZFinite} and \cite[\S2.4]{SeriesII}.
In particular $\ba(xg)=\widetilde{\ba}(x)$ and the leading ring is
$\widetilde J\rtimes G$ with trace supported on the identity component.
For the coefficient commutation in a triple product with indices
$xg,yh,uk$ the positive inputs are $x,gyg^{-1},(gh)u(gh)^{-1}$ in
both associations.
\subsection{Degree comparison and common primary lattices}\label{sub:comp}
At an ordered weight satisfying {\rm(T)} all three values in
a nonzero leading coefficient are equal. The support relations of
{\rm(H2)}, associativity on each level and the trace pairing
follow from \cite[\S14.8]{LusztigBook} and \cite[\S4.1]{SeriesII}.
More precisely, for $\tau_J(t_z)=[v^{-\ba(z)}]\tau(C_z)$ we have
\begin{equation}\label{eq:weakorth}
          \tau_J(t_x^*t_y)=\delta_{xy}.
\end{equation}
These statements require no uniqueness of distinguished elements.
On a dense set of strictly positive integral directions, P1 and
P4 imply {\rm(T)} at every ordered weight by
\cite[Theorem~4.7]{SeriesII}, including coordinate faces and, by
sign changes, signed weights. The same assertion holds relative to
one coordinate face and its boundary. We call a fibre of the value
function a level and use weak and strict cuts for the sets defined
by lower bounds on the value.

Write $M[I]$ for the integral lattice on the canonical indices in
$I$, $p_I$ for coordinate projection, $\HH_L[I]=A_L\otimes_\Z M[I]$,
and $M_L^{\ge b}=M[\{\ba_L\ge b\}]$, with an analogous strict cut.
For orders $Y,Z$ on the same exponent lattice $\Lambda'$ keep the
same simple weights. Let $\chi:\Lambda'\to\Gamma$ be weakly
increasing in both orders and put $B=\Z[\ker\chi]$.
The primary part $P_e$ retains the monomials projecting to $e$,
with their original exponents. Dividing by a fixed monomial of
primary degree $e$ gives an element of $B$. Under {\rm(T)} at
$Y,Z$ we have the following equality inside the same Hecke algebra
\cite[Theorem~4.4]{SeriesII}.
\begin{equation}\label{eq:relative}
 \bigoplus_{\chi(\ba_Y(w))\ge b}B C^Y_w
       =\bigoplus_{\chi(\ba_Z(w))\ge b}B C^Z_w .
\end{equation}
In particular $\chi(\ba_Y(w))=\chi(\ba_Z(w))$. The assertion
uses no cell hypotheses at the primary weight.
\subsection{Specialization}\label{sub:spec}
For a weak specialization $Y\to X$ with group map $\psi$ write
$b_w=\spc(C_w^Y)$ in the canonical coordinates at $X$, and
$B_I=\bigoplus_{w\in I}\Z b_w$. By~\eqref{eq:trans} the map
$p_I:B_I\to M[I]$ is an isomorphism for every $I$. Its inverse
has finite columns by induction in lower Bruhat intervals.

Let $Y'$ have the same simple weights in the same lattice
as $Y$, with the order on $\ker\psi$ reversed and the
order of the quotient unchanged. Thus $Y'$ is another
refinement of $X$, possibly with negative simple values.
Signs can be changed as in Section~\ref{sub:weight}.
The statements on degrees and cyclic symmetry are
unchanged by the sign character.

For the following comparison assume {\rm(T)} at $Y$ and at
the refinement $Y'$ with the reversed kernel order.
Then \cite[Theorem~4.5]{SeriesII} gives {\rm(T)} at $X$ and
the following identities.
\begin{equation}\label{eq:height}
 \ba_X(w)=\psi(\ba_Y(w)),\qquad M_X^{\ge b}=\bigoplus_{\psi(\ba_Y(w))\ge b}\Z b_w.
\end{equation}
The analogous statement holds for strict cuts. For either cut
$I$ use primary extraction with $\chi=\psi$ in standard coordinates.
Before setting the kernel variables equal to one we have
\cite[Equation~(4.10)]{SeriesII}
\begin{equation}\label{eq:zerocut}
\bigoplus_{w\in I} B P_0(C_w^Y)=\bigoplus_{w\in I}B T_w .
\end{equation}
\subsection{Relations in the standard basis}\label{sub:relations}

A relatively open rational polyhedral cone $\mathcal C$ in the
domain will be specified by linear equalities and strict
inequalities. We use the same letter for ordered weights
satisfying these tests. Write $\Lambda_{\mathcal C}=\Xi$ for $\Lambda$ modulo the
forms vanishing identically on $\mathcal C$.
This is a free abelian group, since the subgroup of such forms
is saturated. Call a weight generic here if its induced map on
$\Lambda_{\mathcal C}$ is injective. We may view such a weight
as an order on $\Lambda_{\mathcal C}$.

For the following comparison assume {\rm(T)} at all ordered
weights of $\mathcal C$, including the refinements used in
\cite[Theorems~4.4 and 4.5]{SeriesII}. Work on a cone of fixed
coordinate signs, changing signs first if necessary.
Suppose the first $j$ levels have fixed index sets and values
given by fixed forms throughout $\mathcal C$. Write $U$ for
their union, taking $U=\varnothing$ for $j=0$. In the ideal
they span, each $z\in U$ has a unique representative of the form
\begin{equation}\label{eq:reducedrel}
        r_z^L=T_z+\sum_{\substack{y<z\\ y\notin U}}
                      q^L_{yz} T_y .
\end{equation}
Indeed, eliminate lower indices in $U$ from $C_z^L$ using the
unitriangular transition. All corrections have strictly
negative exponents. Prescribing the coordinates on $U$ is an
isomorphism on the ideal.

The representatives~\eqref{eq:reducedrel} and the products of the
surviving standard basis in the quotient are evaluations of common
expressions over $\Z[\Lambda_{\mathcal C}]$
\cite[Lemma~5.2]{SeriesIII}. We recall two additional inputs.

\begin{itemize}
\item Under P1 and P4 on dense integral directions as in
\cite[Theorem~6.1]{SeriesIII}, constancy of two-sided cells on a
cone of fixed coordinate signs implies linearity of every value,
with only finitely many forms needed. Linearity implies constancy
of the leading products and leading trace, including at crossings
\cite[Proposition~6.5]{SeriesIII}. With {\rm(H4)} on the cone it
also gives all three partitions.
\item Write $c_{\rm tor}(W)$ for the number of conjugacy classes of
elements of finite order. For a common splitting number field $k$,
let $V_L$ be the $k$-span of the inverse Schur elements of the
maximal spherical parabolics. The reciprocals are the coefficients
of the irreducible characters in their standard traces, as in
\cite[\S2.5]{SeriesIII}. At a nonnegative integral weight with
P1, P2 and P4 one has $|\ba_L(W)|\le\dim_k V_L\le c_{\rm tor}(W)$
\cite[Theorem~3.5]{SeriesIII}. The last inequality needs no cell
hypotheses. The first also holds for a nonnegative ordered weight
if the three properties hold at every nonnegative integral
weight with the same zero set. Indeed the proof of
\cite[Corollary~5.7, (5.3)]{SeriesIII} uses finite sign tests
which can include the signs of all coordinates and hence preserve
the given zero set.
\end{itemize}
\subsection{The algebra of one primary value}\label{sub:primaryalgebra}

Let $X$ be a weight and let $\eta$ be a second homomorphism
on $\Lambda$ with values in an ordered group. Take the
lexicographic orders
\[
           Y=(X,\eta),\qquad Z=(X,-\eta).
\]
We identify the exponent lattices by using for both the
image $\Lambda'$ of $(X,\eta)$ and reversing the order on
the kernel $K$ of the first projection $\chi$ for $Z$.
Thus the underlying simple weights in $\Lambda'$ are the
same. Put $B=\Z[K]$ and use the $Y$-order on $K$ unless
specified otherwise. Write $\deg_+$ and $\deg_-$ for the
largest and smallest exponent in this order, respectively.
Assume {\rm(T)} for the two orders. Apply
\cite[Theorem~4.5]{SeriesII} to the primary weight $X$ and these
opposite refinements. The common level construction of
\cite[\S6.1]{SeriesIII} recalled below uses no {\rm(H4)}.
For signed weights use the sign changes of Section~\ref{sub:weight},
choosing signs separately on the zero coordinates of $X$ when
comparing the two maps to $X$.

Fix a value $e$ of $\ba_X$, choose a lift $\xi\in\Lambda'$
of $e$ and put $V=\{w:\ba_X(w)=e\}$. Write $R$ for the
$B$-lattice obtained by
taking the cut at $e$ in~\eqref{eq:relative} modulo the
strict cut. Write $c_w^Y,c_w^Z$ for its two bases, indexed
by $w\in V$. They are related by a Bruhat unitriangular
matrix over $B$ fixed entrywise by bar. Set
\begin{equation}\label{eq:secondary}
   k_w=\ba_Y(w)-\xi,\qquad l_w=\ba_Z(w)-\xi\qquad(w\in V).
\end{equation}
Here $l_w$ is written in the \emph{common} lattice, so the
order used in computing $\ba_Z$ takes the smallest secondary
exponent.

Use the algebra on this level after extending scalars to
$\Z[\Lambda']$. On $R$ put
\begin{equation}\label{eq:primaryproduct}
   u\circ u'=v^{-\xi}P_e(uu'),\qquad
   \sigma(u)=v^\xi P_{-e}\tau(u),\qquad
   g(u,u')=\sigma(u^*\circ u').
\end{equation}
Here $v^\xi$ denotes a monomial. Use canonical coordinates in
either basis, since the transition has primary degree zero.
Changing a representative by the strict cut does not change the
trace extraction. The product is associative, $*$ is an
anti-involution and $g$ is symmetric and $B$-bilinear. Under
augmentation of $B$ the product and trace become those of $J_X[e]$.
These facts, and the following bounds, are the primary comparison
in \cite[\S6.1]{SeriesIII}.

For every $x,y,w\in V$ we have
\begin{align}
 \deg_+[c_w^Y](c_x^Y\circ c_y^Y)&\le k_w,&
 \deg_+\sigma(c_w^Y)&\le-k_w,\label{eq:high}\\
 \deg_-[c_w^Z](c_x^Z\circ c_y^Z)&\ge l_w,&
 \deg_-\sigma(c_w^Z)&\ge-l_w. \label{eq:low}
\end{align}
An inequality for a zero polynomial is vacuous. At the
indicated exponents the coefficients are exactly the
respective leading products and leading traces. In
particular the Gram matrix of $g$ in the $Y$-basis is
the identity plus terms of strictly negative exponent,
by~\eqref{eq:weakorth}. In the $Z$-basis it is the identity plus
terms of strictly positive exponent.

By the common orthonormal-basis lemma of \cite[Lemma~6.2]{SeriesIII}, there is a
unique $g$-orthonormal basis $o_w$ Bruhat unitriangular in $c^Y_w$, with strictly
negative lower coefficients in the $Y$-basis and strictly positive lower coefficients
in the $Z$-basis. It specializes to $t_w$ at augmentation. We use the analogous
assertion on a subset whose two spans agree, provided that its specialized span is
the coordinate span on that subset.
\subsection{The least operator degree of a lift}\label{sub:torlift}

In one-variable degree calculations at integral weights we may extend
scalars from $\Z[\Gamma_L]$ to $\Z[v,v^{-1}]$ and, when needed, to
$\Q[v,v^{-1}]$. This allows all integral powers of $v$, even for a
nonprimitive weight, without changing the degrees of existing entries.
For a nonnegative integral weight take a finite sum $x$ of
standard basis elements with rational Laurent coefficients. Its
degree is the greatest degree of these coefficients. Recall
\begin{equation}\label{eq:opdef}
    \mu(x)=\max_{y\in W}\deg(x T_y).
\end{equation}
We take both degrees at zero to be $-\infty$. Use entrywise
maximum and involution followed by transposition for finite square
matrices. We collect the operator identities and their matrix forms from
\cite[\S4.6, (4.12)--(4.16)]{SeriesII}. With
$M(L)=\max_{J\ {\rm spherical}} L(w_J)$ from
\cite[Proposition~5.1]{SeriesII}, one has
\begin{equation}\label{eq:opineq}
       \deg x\le\mu(x)\le\deg x+M(L).
\end{equation}
The two degrees and the matrix at the leading operator degree
are unchanged in canonical coordinates. In the standard basis $*$
gives transposition of the operator, so $\mu(x^*)=\mu(x)$ and
\begin{equation}\label{eq:opstar}
     \mu(x^*x)=2\mu(x),\qquad \mu(h^m)=m\mu(h)
            \quad(h^*=h,\ m\ge1).
\end{equation}
Suppose now that {\rm(T)} holds. Use the canonical
section of value $b$ from Section~\ref{sub:properties},
and write $M_b(x)$ for the left action of $x$ on it.
Then
\begin{equation}\label{eq:opmax}
                  \mu(x)=\max_b\deg M_b(x).
\end{equation}
Here leading coefficients act diagonally with respect to the
level decomposition, since the matrices for $x$ and $x^*$ are
triangular in the same direction and transpose at leading degree.
Identify the constant vectors of the section with
$J_b^\Q=\Q\otimes J[b]$. For $u=\sum_z u_z t_z$
in the section write
\[
    \widehat u=\sum_z u_z C_z,\qquad L_u(y)=u y
                         \quad(y\in J_b^\Q),
\]
where $L_u$ uses leading multiplication. This
representation is faithful by~\eqref{eq:weakorth},
and $L_u$ has adjoint $L_{u^*}$. These assertions
extend to matrices, using the sum of the diagonal
traces. We have
\begin{equation}\label{eq:tororder}
 \deg M_b(C_z)\le b,\qquad
 [v^b]M_b(C_z)=
 \begin{cases}L_{t_z}&\ba(z)=b,\\0&\ba(z)\ne b.\end{cases}
\end{equation}
In particular $M_b(C_z)=0$ if $\ba(z)>b$. The entrywise
formula~\eqref{eq:tororder} also holds at ordered weights under
{\rm(T)}. The definition of $b$ bounds each entry, P4 gives the
vanishing for $\ba(z)>b$, and P7 forces $\ba(z)=b$ for a
nonzero coefficient of degree $b$.
If $P$ is the
leading operator of a self-adjoint multiplier and its degree is
attained on this section, then \cite[Equation~(4.20)]{SeriesII} gives
\begin{equation}\label{eq:tormultiplier}
P(uu')=P(u)u',\qquad (Pu)^*u'=u^*P(u').
\end{equation}
\section{Integral transfer under weak specialization}\label{sec:refine}

\subsection{Projecting a cell at a fixed value}\label{sub:column}
Fix a weak specialization $Y\to X$. Until
Section~\ref{sub:weakertransfer} we assume the integral
hypothesis on the zero sets of $Y$ and $X$.
We refer to $Y$ as the finer weight.
Use $\psi$ for the map of groups. At $e\in\Gamma_X$ write
\[
 Q_e=M_X^{\ge e}/M_X^{>e}=M[\ba_X=e],\qquad
       \bar b_w=p_{\{\ba_X=e\}}b_w\quad(\ba_X(w)=e).
\]
Both the $c$-vectors and the $\bar b$-vectors on this level
are bases by~\eqref{eq:height}. We use the same notation for
their images after extending scalars. In canonical coordinates
at $X$ the left action preserves each left cell on this level,
by the equal-value comparison. Right multiplication by $C_d^X$
for the distinguished element $d$ of a left cell $E$ gives
\begin{equation}\label{eq:rightproject}
           p_E=[v^e](\,\cdot\, n_d C_d^X)\quad\text{on }Q_e .
\end{equation}
This is the signed unit identity in the leading ring at $X$.
The projection commutes with the left action. Interchange the
sides for right cells. In particular the whole argument can
be performed at the single value $e$.

For $b\in\Gamma_Y$ with $\psi b=e$, let
$U_{\ge b}$ be the span in $Q_e$ of the $\bar b_w$ with
$\ba_Y(w)\ge b$, and define $U_{>b}$ in the same way. These
are constant two-sided ideals on the level, since before taking
this level the corresponding spans are specializations of
two-sided ideals at $Y$. Their quotient, in the indicated
basis, has the specialized actions on the $Y$-level $b$.
In particular~\eqref{eq:rightproject} acts on this quotient.

We use the following two lattice statements from
\cite[\S4.1]{SeriesIII}, with the same $Q_e,U_{\ge b}$ and lifts
$\bar b_w$. Bruhat triangular means that each basis vector is sent
to a combination of vectors weakly below it.
\begin{lemma}[{\cite[Lemma~4.1]{SeriesIII}}]\label{lem:tri}
Identify $U_{\ge b}/U_{>b}$ as a lattice with the part $J_Y[b]$
of the leading ring at $b$, by $\bar b_w\mapsto t_w$. The
operator $P$ induced by $p_E$ is Bruhat triangular with
diagonal $1_E$. It commutes with every left multiplication
in $J_Y[b]$.
\end{lemma}

\begin{lemma}[Compression to one column, {\cite[Lemma~4.2]{SeriesIII}}]\label{lem:corner}
Let $D$ be a left cell in $J_Y[b]$ and $f=n_d t_d$ its
self-adjoint idempotent. Suppose that $P$ is a Bruhat triangular
endomorphism of the lattice $J_Y[b]$ commuting with all left
multiplications. If its diagonal entry at $d$ is $\delta$, then
\[
                    R_f P R_f=\delta R_f ,
\]
where $R$ denotes right multiplication.
\end{lemma}

The diagonal in Lemma~\ref{lem:tri} is constant on each fine
column by Lemma~\ref{lem:corner}. This gives the refinement
of \cite[Theorem~4.3]{SeriesIII} on the left, hence by inversion
and passage to the join on the other sides. We now construct
the corresponding integral submodules.
\subsection{Integral transfer on a face}\label{sub:transfer}

We write $V_E^X$ for the cell module over $A_X$ and use
$\spc V_D^Y$ for extension of scalars along $A_Y\to A_X$.
For two-sided cells these are bimodules with internal
multiplication and involution. For one-sided cells we only
assert equivariance on the indicated side.

\begin{theorem}[Transfer]\label{th:transfer}
Let $E$ be any $X$-cell of value $e$, on any of the three
sides. Assume the integral hypothesis on the zero sets of $Y,X$,
as in \cite[Theorem~4.3]{SeriesIII}. After extending the coordinate
lattice $M[E]$ to $A_X$, a basis of $V_E^X$ is
\begin{equation}\label{eq:basis}
                       m_w=p_E\bar b_w\qquad(w\in E).
\end{equation}
For a two-sided lower set $I$ at $Y$, let
$F_E(I)$ be the span of the $m_w$ with $w\in E\cap I$.
These are submodules. If $I'\subset I$ is another such set
and $I\setminus I'$ consists of pairwise incomparable two-sided
cells, then
\begin{equation}\label{eq:transfer}
 F_E(I)/F_E(I')\ \simeq\
   \bigoplus_{\substack{D\subset E\cap(I\setminus I')\\
                        D\ {\rm a}\ Y\text{-cell}}}\spc V_D^Y ,
\end{equation}
where $D$ is on the same side as $E$. For a two-sided $E$
the isomorphism preserves both actions, products and $*$.
All the inclusions split over $A_X$ as modules over the
coefficient ring, and the assertions persist after arbitrary
change of that ring. In particular one may take successive
cuts at decreasing values of $\ba_Y$.
\end{theorem}
\begin{proof}
Let $U(I)$ be the span in $Q_e$ of the $\bar b_w$ with
$w\in I$ on this level. It is a constant two-sided ideal
by the argument for $U_{\ge b}$, using
$I\cap\{\psi\ba_Y\ge e\}$ before passing to the level.
For a one-sided cell,~\eqref{eq:rightproject} or its inverse-side
version preserves this ideal. For a two-sided cell use the sum of
the projections onto its left cells, finite on each vector.
In this case $p_E$ is also a bimodule and algebra projection
commuting with $*$, since the $X$-level is the direct sum of its
two-sided sections, with zero products between distinct sections.

In all cases
\[
 p_E U(I)=U(I)\cap M[E]
          =\bigoplus_{w\in I\cap E}\Z\,m_w .
\]
Indeed the leading indices of any nonzero vector in the
intersection lie in $I\cap E$. Subtract the corresponding
$m_w$ and continue in the finite lower intervals of its
support. This also proves that~\eqref{eq:basis} is a basis
and gives the simultaneous splitting for all $I$.

The quotient $U(I)/U(I')$, with scalars extended to $A_X$,
has the specialized $Y$-actions on the indicated incomparable
two-sided cells of primary value $e$. In the one-sided case
the actions on the relevant side split further over the
one-sided cells by the equal-value property. By
\cite[Theorem~4.3]{SeriesIII}, each of the resulting summands
is wholly inside or wholly outside $E$ in its index set.
Restrict $p_E$ to the sum of the inside summands. This is
equivariant, and it takes the distinguished basis of that sum
to the basis of the left side of~\eqref{eq:transfer}. For
two-sided cells use also the multiplicativity and involution
compatibility just proved. All maps are defined on free
sections with the stated simultaneous splitting, which proves
the assertion on base change.
\end{proof}

The projection in~\eqref{eq:basis} matters. Even a triangular
operator with diagonal $1_E$ on the finer coordinates can have
off-diagonal terms. The theorem uses the diagonal for refinement
and the full projection for the isomorphism. Compare the
finite construction in \cite[Lemma~4.1 and Theorem~4.2]{ZFinite} and
the affine transfer in \cite[Proposition~6.1]{ZAffine}, where
incidence of the cells is supplied separately.

For the dihedral descriptions we use
\cite[\S\S7, 8.7--8.8, 13.10--13.11]{LusztigBook} and
\cite[Propositions~5.1--5.2]{BonSemi}. See also
\cite[proof of Proposition~5.1]{Giso} for finite unequal parameters.
For an integral affine cellular filtration on each infinite
dihedral wall from either incident side, see
\cite[Proposition~6.7]{ZAffine}.
\begin{example}\label{ex:infdih}
In the infinite dihedral group take $Y(s)=(1,0)$,
$Y(t)=(1,1)$ in lexicographic $\mathbb Z^2$. Projecting to the
first coordinate gives $X(s)=X(t)=1$. The hypotheses at these
weights follow from \cite[\S\S15, 17]{LusztigBook} and
the ordered extension in \cite[Theorem~3.1]{SeriesII}.
The left $X$-cell of $s$ consists of all words
ending in $s$. Its first submodule has basis $m_w$ indexed by
such words of length at least two, and the quotient has the
single basis vector indexed by $s$. In fact the alternating
word has value $Y(t)$ as soon as it contains $t$.
The first submodule has infinite rank. The construction
requires just two nonzero successive sections.
\end{example}
\begin{example}[A rank-one coordinate face]\label{ex:oneface}
We recall the specialization in \cite[Example~5.3]{ZS}.
Let $W=\langle s\rangle$ with $s^2=1$. Specialize the positive parameter to zero. The
coarse left cell is $W$, and its module is the regular module of $A_XW=\Z W$. The
positive-weight canonical vector $C_s=T_s+v^{-L(s)}$ specializes to $1+s$. The
filtration gives the exact sequence
\[
\begin{tikzpicture}[baseline=(q.base)]
\node (z) at (0,0) {$0$};
\node (t) at (1.85,0) {$\Z(1+s)$};
\node (q) at (4.5,0) {$\Z W$};
\node (s) at (7.35,0) {$\Z_{\rm sgn}$};
\node (e) at (9.15,0) {$0$};
\draw[-{Latex[length=2mm]}] (z)--(t);
\draw[-{Latex[length=2mm]}] (t)--node[above] {$\iota$}(q);
\draw[-{Latex[length=2mm]}] (q)--node[above] {$\varepsilon$}(s);
\draw[-{Latex[length=2mm]}] (s)--(e);
\end{tikzpicture}
\]
Here $\iota$ is inclusion and $\varepsilon(1)=1$,
$\varepsilon(s)=-1$. Thus the submodule is trivial and
the quotient is the sign module.
The inclusion splits over $\Z$ because $1+s,s$ form a basis.
It persists under arbitrary base change. A splitting over $\Z W$
would require the trivial and sign eigenvectors to span, whereas
they generate a sublattice of index two. Compare the integral
statements of \cite[Propositions~5.1--5.2]{BonSemi}.
\end{example}
\subsection{Refinement without a distinguished selector}
\label{sub:weakertransfer}

We now separate the assumptions at the two weights.
For two-sided cells the coarser weight needs a
condition on multiplication in its leading ring,
and no P15. At the finer weight P15 suffices in
addition to the degree properties. For the one-sided
version there is a further test inside each
intersection with an inverse cell. It allows more
than one distinguished index.

At a weight satisfying {\rm(T)} put
$J_e^\Q=\Q\otimes J[e]$. Use the left multiplication
graph of \cite[Proposition~4.9]{SeriesII}, even when
its components have not been identified with the cells.
For a component $D$ let
\[
 B_D=\bigoplus_{x\in D\cap D^{-1}}\Q t_x,\qquad
 S_D=\{x\in D\cap D^{-1}:\tau_J(t_x)\ne0\}.
\]
These depend on the weight. In particular $B_D$
is an algebra with involution, possibly without
identity. It will be called the corner of $D$.
Left multiplications preserve the columns $D$ and
right multiplications preserve the rows $D^{-1}$.
A product $t_x t_y\ne0$ requires $x$ and $y^{-1}$
in the same column by cyclic symmetry. The term
\emph{support} of the trace below refers only to
$S_D$ in this corner. Recall the inner product
$\langle u,v\rangle=\tau_J(v^*u)$ of~\eqref{eq:weakorth}.

\roomfor{5}
\begin{lemma}[Finite trace support, {\cite[Lemma~3.1]{SeriesIII}}]\label{lem:finitetrace}
If $S_D$ is finite, then
\[
       f_D=\sum_{z\in S_D}\tau_J(t_z)t_z
\]
is a self-adjoint idempotent and right multiplication
by $f_D$ is projection onto $D$. If all the $S_D$
on a level are finite then the level has local units,
even integrally.
\end{lemma}

At a column $D$ we use the following condition.
\begin{equation}\label{eq:corneroptions}
       B_D\ \text{is commutative}
       \qquad\text{or}\qquad
       S_D\ \text{is a Bruhat antichain}.
\end{equation}
In the second case the support is finite by Higman's
lemma. There is no finiteness assumption on the
support in the first case.

\begin{lemma}[Triangular endomorphisms, {\cite[Lemma~4.4]{SeriesIII}}]\label{lem:weakcorner}
Let $A$ be a Bruhat triangular rational endomorphism
of $J_e^\Q$ commuting with all left multiplications.
\begin{enumerate}
\item If it commutes with all right multiplications
as well, it is diagonal and its diagonal is constant
on each component of the joint multiplication graph.
\item If~\eqref{eq:corneroptions} holds at $D$, the
compression $p_D A p_D$ is a scalar times $p_D$.
\end{enumerate}
\end{lemma}

\begin{theorem}[Different hypotheses at the two weights]\label{th:weaktransfer}
Let $Y\to X$ be a weak specialization and $Y'$ the
refinement reversing the order on its kernel as
in Section~\ref{sub:spec}. Suppose
\begin{enumerate}
\item {\rm(T)} holds at $Y,Y'$ and {\rm(H4)} holds
at $Y$,
\item each $J_{X,e}^\Q=\Q\otimes J_X[e]$ is right
$s$-unital.
\end{enumerate}
Then every two-sided $Y$-cell is contained in one
two-sided $X$-cell and the two-sided assertions of
Theorem~\ref{th:transfer} hold integrally. For
a left $Y$-cell $D$ satisfying~\eqref{eq:corneroptions}
at $Y$, the same containment holds on the left.
If all left $Y$-cells satisfy that test, the one-sided
assertions of \cite[Theorem~4.3]{SeriesIII}
and~\ref{th:transfer} hold on both sides. In each
containment one may replace the target cell by
a component of the corresponding multiplication
graph at $X$.

It suffices to impose the conditions on the
leading rings and on the finer coefficient operators
over the primary level under consideration.
No assertion of uniqueness of a distinguished
element is required at either weight.
\end{theorem}
\begin{proof}
Containment, also in the indicated graph components, follows
from \cite[Theorem~4.5]{SeriesIII} by the compression argument
of Lemma~\ref{lem:weakcorner} on fine levels.
We use the finite-list projection from that proof to construct
a simultaneous integral filtration. By
\cite[Theorem~4.5]{SeriesII} the primary cuts agree, and the
fine components are the ordinary $Y$-cells by
\cite[Proposition~4.9]{SeriesII}.

Fix a left or two-sided $X$-cell $E$ on $Q_e$ and let $p_E$ be its coordinate projection.
For each two-sided $Y$-lower set $I$ take $U(I)\subseteq Q_e$
as in the proof of Theorem~\ref{th:transfer}. Recall from
the proof of \cite[Theorem~4.5 and (4.3)]{SeriesIII} that, for any
finite list $v_i\in J_{X,e}^{\Q}$, a common right identity $u$ on the list gives
\begin{equation}\label{eq:finproject}
                   p_E(v_i)=v_i p_E(u).
\end{equation}
Indeed $E$ is a union of columns, so $p_E$ commutes with leading left multiplication.
Thus on this list $p_E$
agrees with a single rational combination of the right
coefficients $[v^e](\,\cdot\, C_z^X)$. For two-sided $E$
there is also a left version. Since $U(I)$ is stable under
both families of coefficients by specialization, $p_E$
preserves $U(I)$ over $\Q$, hence over $\Z$ since $U(I)$ is spanned by part of an integral basis.

For the module statement the coordinate action
on $E$ is $p_E T p_E$ for each coefficient operator
$T$ on the appropriate side of $Q_e$. This is the
cell subquotient action, even if the level is not a
direct sum of cell modules. Thus $p_E U(I)$ is
stable for this action and has basis
$p_E\bar b_w$ for $w\in E\cap I$, by the same
triangular subtraction as in
Theorem~\ref{th:transfer}.

Suppose $I\setminus I'$ consists of incomparable two-sided
$Y$-cells. On $U(I)/U(I')$ their specialized sections form a
direct sum, each in a single fine level. For a left coefficient
$T$ at $X$ and a vector $v$ in this quotient, apply
\eqref{eq:finproject} to lifts of $v,Tv$. On each summand
$T$ and the chosen right operator are sums of fine coefficients
on opposite sides, finite on each input. They commute by
{\rm(H4)} at $Y$, so $p_E T v=T p_E v$. For two-sided $E$
the same holds on the right. Hence $p_E T p_E=p_E T$ here.
On the relevant side the summands split further into cell
modules by equal-value comparison at $Y$ when necessary.
By refinement the indices of each such module lie entirely in $E$ or entirely outside
$E$. Restricting $p_E$ to the inside summands gives
\eqref{eq:transfer} integrally by the projected basis.
In the two-sided case it commutes with both
regular actions on the section, so
$p_E(xy)=p_E(x)p_E(y)$. It commutes with inversion,
since a two-sided cell is inversion stable under
{\rm(T)} by $t_x^*t_x\ne0$ and leading support.
The free bases give splitting over the coefficient
ring and arbitrary base change as before. Inversion
also gives the right version.
\end{proof}

\begin{example}[A noncommutative corner]\label{ex:cornertests}
Take $W=G\times I_2(4)$ with $G$ infinite dihedral, put weight
zero on $G$ and give the two remaining generators $s,t$ equal
weight $a>0$. Specialize to the all-zero weight. The fine leading
ring is the tensor product of $\Z G$ with the leading ring of
$I_2(4)$. For a column $D=G\times D_0$ its corner contains
$\Q G\otimes f_{D_0}$, where $f_{D_0}$ is the dihedral selector.
It is noncommutative, while the trace support consists of the
single index $(1,d_{D_0})$. Thus it is the antichain condition
in~\eqref{eq:corneroptions} that applies. At the coarse weight the
leading ring is the group ring and has an identity.

In fact the decreasing values in this filtration of $\Z W$ are
$4a,a,0$. The left cells of the finite factor at the middle value
are $\{s,ts,sts\}$ and $\{t,st,tst\}$
\cite[\S5.A]{BonSemi}. The three sections therefore have ranks
$1,6,1$ over $\Z G$, all of infinite rank over $\Z$.
The first is generated over $\Z G$ by $\sum_{u\in I_2(4)}u$,
the specialization of the canonical longest element.
\end{example}

\roomfor{6}
\begin{example}[Infinitely many columns in one section]\label{ex:infcolumns}
Let $U=\langle s,t,r\mid s^2=t^2=r^2=1,\ st=ts\rangle$,
$J=\{s,t\}$ and $N=(1+s)(1+t)$ in $\Z U$.
Let $Y$ give every generator the same positive integral weight $a$.
Specialize $Y$ to zero.
The right-angled case of \cite[Proposition~2.2]{SeriesII}
gives the integral hypothesis at positive weights and
the levels $2a,a,0$. At zero the leading ring is the
group ring and the whole group forms one left cell.
Write $\varepsilon_{\rm sgn}$ for the homomorphism
$\Z U\to\Z$ taking each generator to $-1$.
Theorem~\ref{th:transfer} gives a filtration of the regular left module
\[
 0\ \subset\ \Z U N\Z U\ \subset\ \ker\varepsilon_{\rm sgn}
     \ \subset\ \Z U .
\]

Indeed, in the free product $U=U_J*\langle r\rangle$,
the level $2a$ consists of words with a syllable $st$.
Let $\mathcal P$ consist of the empty word and the normal
forms ending in $r$ with no syllable $st$.
The shortest prefixes reaching this level are the $u\,st$
for $u\in\mathcal P$. By inversion and
\cite[Theorem~5.16]{SeriesII}, the left cells at this level are
\[
 D_u=\{x\,st\,u^{-1}:x\in U^J\},\qquad u\in\mathcal P.
\]
Here $U^J$ denotes the shortest representatives of $U/U_J$.
The last syllable $st$ in a normal form determines $u$.
In particular $(sr)^n\in\mathcal P$ for every $n\ge0$.

At zero the projection onto the unique left cell is the identity.
Thus the top section is the two-sided ideal spanned by the
specialized $C_w$ for $w$ of value $2a$ at $Y$.
Since $C_{st}$ specializes to $N$, it contains $\Z U N\Z U$. The vectors $x N u^{-1}$, for
$x\in U^J$ and $u\in\mathcal P$, have distinct longest
terms $x\,st\,u^{-1}$ with coefficient one.
These exhaust the leading terms of the specialized canonical
basis of the top section. Triangular elimination in order of
decreasing length gives a basis. Hence, as left modules,
\[
 \bigoplus_{u\in\mathcal P}\spc V_{D_u}^Y
 \ \simeq\ \Z U N\Z U
 \ =\ \bigoplus_{u\in\mathcal P}\Z U N u^{-1}
 \ \simeq\ \bigoplus_{u\in\mathcal P}\Z[U/U_J],
\]
where the last isomorphism follows from $jN=N$ for $j\in J$
and the independence just proved.
By the equal-value comparison for left cells, the specialized
canonical vectors indexed by each $D_u$ span their own left
submodule in the top section. The two decompositions need not
coincide term by term.
For example $C_{str}=C_{st}C_r$ specializes to $N(1+r)$,
which lies outside $\Z U N r$. Projection onto $\Z U N u^{-1}$
restricts to an isomorphism from the summand for $D_u$.
Indeed, with $u$ fixed the projected transition is still
unitriangular in the length of $x$.

For $w\ne1$ choose a right descent $j$. At the positive
weight $C_w C_j=(v^a+v^{-a})C_w$. After specialization,
the sign character vanishes on $1+j$, hence also on the
specialized $C_w$ since $\Z$ has no $2$-torsion.
These vectors for $w\ne1$ span the kernel, as $C_1=1$.
At value $a$, a nonempty normal form without an $st$
syllable shortens by right steps to its first letter without
changing value. By the unique shortest prefix assertion of
\cite[Proposition~2.2]{SeriesII} there are three right cells,
one per first letter, and by inversion three left cells.
Thus the numbers of specialized left cell modules in the
successive sections are countably infinite, three and one.

The sign kernel is generated as a left ideal by $1+s,1+t,1+r$,
by telescoping along words. Its submodule $\Z U N\Z U$ is
an infinite direct sum of nonzero modules, so cannot be a
direct summand over $\Z U$. The sign quotient cannot split
over $\Z U$ either, since a nonzero sign eigenvector in the
regular module would have support all of $U$. Both inclusions
split over $\Z$.
\end{example}

\section{Common Laurent bases over a parameter cone}\label{sec:laurent}
\subsection{Lifting at a ray with all parameters retained}\label{sub:raylift}

For a finite correction at one positive integral weight compare
\cite[round~18, 15:10 UTC, \S\S1--6 and 18:30 UTC, \S37.3]{TangNotes} and
\cite[Theorem~4.11]{SeriesII}. Our lift keeps all kernel variables.
The uniform bound in~\eqref{eq:raybands} below is used both to separate
secondary exponents and to obtain one finite support set in
Lemma~\ref{lem:raylift}.
Assume P1, P2 and P4 on a dense set of strictly
positive integral directions. By \cite[Theorem~4.7]{SeriesII},
\cite[Theorem~3.2]{SeriesIII} and~\cite[Theorem~5.1]{SeriesIII}, with
\cite[Corollary~5.6]{SeriesIII}, fix a finite rational
arrangement controlling the levels, their order,
their value forms and their leading tables.
Include coordinate signs and sign images of the
arrangement, using Section~\ref{sub:weight} for
signed weights. On every strictly positive chamber,
P2 holds at every ordered point by density and constancy of the
leading products and traces \cite[Theorem~6.1]{SeriesIII}.
Indeed these data detect the distinguished indices and the
support condition in P2. We use the integral local units supplied
by \cite[Corollary~4.10]{SeriesII} there. The ray itself can lie on
arbitrarily many walls.

Fix a nonzero primitive nonnegative integral weight
$X:\Lambda\to\Z$. Put $K=\ker X$, $R=\Z[K]$,
choose $\lambda\in\Lambda$ with $X(\lambda)=1$
and write $t=v^\lambda$, so $\Z[\Lambda]=R[t^{\pm1}]$.
Work in the standard algebra $\HH$ over $\Z[\Lambda]$
before specializing any parameter. Write $\deg_X$
for degree in $t$ and
\[
             \mu_X(H)=\max_{y\in W}\deg_X(H T_y),
\]
using standard coordinates and allowing matrices
as in Section~\ref{sub:torlift}. Thus a coefficient
of fixed $X$-degree is kept over the entire ring $R$.

Choose an order on $K$ and use $X$ first and this
order second. For each weak $X$-cut take the
corresponding ideal over $\Z[\Lambda]$ at the
refinement. \cite[Theorem~4.4]{SeriesII} and
\cite[Theorem~4.5]{SeriesII} identify this ideal for all
choices of the secondary order. For $u$ of
$X$-value $b$ let $r_u$ be the representative
of~\eqref{eq:reducedrel} for the weak cut at $b$.
It is independent of the secondary order by
uniqueness in standard coordinates. Its corrections
have strictly negative $X$-degree, since a term of
degree zero would have to be negative in both
orders on reversing $K$. Inversion takes $r_u$
to $r_{u^{-1}}$. On the section of the weak cut
modulo the strict cut write $M_b$ for left action
in the images of these $r_u$.

We first establish a finiteness observation. At
each fixed $t$-degree the coefficients in the
following families use only a finite set of
exponents in $K$, uniformly in all their indices,
including the input and output indices of the
matrices in
\begin{equation}\label{eq:raybands}
 [T_z]r_u,\qquad [r_z]T_u,\qquad
 [r_z](r_u r_w),\qquad M_b(T_u),\qquad \tau(r_u).
\end{equation}
To see this, take a finite list of real functionals
$\xi$ vanishing on $\lambda$ whose restrictions
to $K$ span its real dual, each injective on $K$.
For each $\xi$ choose $\epsilon>0$ small enough
that $X\pm\epsilon\xi$ are in the chambers of
$(X,\pm\xi)$, and avoid all nontrivial rational
equalities at both real points. The $X$-cuts are
cuts in both refinements by \cite[Theorem~4.5]{SeriesII}.
The representatives of the corresponding cuts
at these real points are exactly the $r_u$ above,
by \cite[Lemma~5.2]{SeriesIII} on each chamber.
Consequently the basis changes have degree at
most zero there. The product and action degrees
are bounded by the respective global maxima
of \cite[Proposition~5.1]{SeriesII}, with sign changes
if necessary. At fixed $t$-degree $d$ these
bounds on $d\pm\epsilon\xi(k)$ bound every
$\xi(k)$ in absolute value for the exponents
$k\in K$ in question. This proves the observation
by discreteness of the lattice. If $K=0$ it is
immediate.

Let $V_b$ be free over $R$ on $t_u$ for the
indices of $X$-value $b$. For $z\in V_b$ let
$\widehat z$ replace $t_u$ by $r_u$. Give $V_b$
the product and functional
\begin{equation}\label{eq:rayproduct}
 t_u t_w=\sum_{\ba_X(z)=b}[t^b][r_z](r_u r_w)t_z,
 \qquad \sigma_b(t_u)=[t^{-b}]\tau(r_u).
\end{equation}
This product is associative, with involution
$t_u^*=t_{u^{-1}}$ fixing $R$, and
\begin{equation}\label{eq:rayorth}
 \begin{gathered}
 \sigma_b(t_u^*t_w)=\delta_{uw},\qquad
 \deg_X M_b(r_z)\le b,\\
 [t^b]M_b(r_z)=
   \begin{cases} L_{t_z}&\ba_X(z)=b,\\
                 0&\text{otherwise}.
   \end{cases}
 \end{gathered}
\end{equation}
Indeed the product bounds at each output and
the trace bounds at each index hold over $R$
by using a refinement. For the product bound
at output $z$ one can first take the quotient
by values strictly above $\ba_X(z)$, and for
the trace bound use the weak cut. In the
$r$-basis the constant coefficient in $t$ of
$\tau(r_u^*r_w)$ is $\delta_{uw}$ over $R$.
The descending proof of \cite[Lemma~4.1]{SeriesII}
now applies verbatim to the finitely many
$X$-levels. More explicitly, the terms of
strictly higher levels in this trace vanish
by the mixed-input vanishing already proved
there. This gives~\cite[Equation~(4.3)]{SeriesII} over
$R$ on the next section. Associativity in degree
$2b$ then gives mixed-input vanishing there by
pairing against each basis vector. This proves
\eqref{eq:rayorth}. In particular the regular
action is faithful, and $L_z$ has transpose
$L_{z^*}$. The matrix versions use the sum of
the diagonal traces.

\begin{lemma}[Multipliers on a merged level]\label{lem:rayinner}
Let $G=G^*$ be a finite Laurent polynomial matrix
over $\HH$ and suppose $\deg_X M_b(G)\le D$.
Put $F=[t^D]M_b(G)$ acting on matrices over $V_b$.
If $F^m$ is left multiplication by a finite matrix
over $V_b$ for some $m\ge1$, then so is $F$.
It suffices that $\deg_X M_c(G)<D$ for every
$c<b$. The unique representing matrix $f$ is
given entrywise by
\begin{equation}\label{eq:rayrepr}
           [t_u]f_{ij}
                 =\sigma_b\big(F_{ij}(t_{u^{-1}})\big).
\end{equation}
\end{lemma}
\begin{proof}
First suppose all earlier action degrees are
strictly below $D$. In $G^m$ the coefficients
in the $r$-basis at all $c<b$ have degree at
most $m(D-1)$, by induction on $c$ using
\eqref{eq:rayorth}. Indeed the action degree
there is at most $m(D-1)$ and a larger scalar
degree at $c$ would give an uncancelled term
at that degree plus $c$. Taking $m>b$, the
earlier contributions on level $b$ have degree
less than $mD$. Faithfulness there gives
$F^m=L_j$ for the matrix $j$ of level-$b$
coefficients at degree $mD-b$ in $G^m$.

Now assume $F^m=L_j$. Taking degree $D+b$ in
the section identities as in~\eqref{eq:tormultiplier}
gives
\begin{equation}\label{eq:raymult}
 F(u v)=F(u)v,\qquad (F(u))^*v=u^*F(v).
\end{equation}
Consequently $F$ is symmetric by~\eqref{eq:rayorth}.
Formula~\eqref{eq:rayrepr} is necessary by the
same pairing. The issue is that a column finite
multiplier need not a priori be represented by
a finite vector.

\smallskip
\noindent\emph{One secondary variable.}
By~\eqref{eq:raybands} choose finite subsets
$E_F,E_p,E_\sigma$ of $K$ containing respectively
the exponents of all entries of $F$, of the
product in $V_b$, and of $\sigma_b$. This uses
finite Laurent support of $G$ for the first set.
Choose an integral $\eta:K\to\Z$ injective on
the finite union
\begin{equation}\label{eq:rayseparate}
 E_F\ \cup\ (E_\sigma+E_F)\
          \cup\ (E_p+E_\sigma+E_F),
\end{equation}
such that the order given by $Y=(X,\eta)$ is
in a strictly positive chamber. Here $\eta$
is extended by zero on $\lambda$. The signs
required on simple letters of $X$-weight zero
are open conditions, and we avoid finitely
many further proper hyperplanes. We evaluate
$R$ by $v^k\mapsto q^{\eta(k)}$, continuing
to use the same letters for the images.

On $V_b$ after evaluation use also the basis
$c_u$ of primary degree zero in the $Y$-canonical
vectors on this section. More precisely take
the degree-zero part in $t$ of their coordinates
in the $r$-basis on the section. This matrix
and its inverse are unitriangular with strictly
negative off-diagonal $q$-degrees. The values
of $Y$ above $b$ have the form $(b,\beta)$
with finitely many integers $\beta$. The spans
in the $c$-basis of the upper cuts in $\beta$
are ideals for~\eqref{eq:rayproduct}. On the
section of value $\beta$ let $N_\beta$ denote
the induced actions. Then
\begin{equation}\label{eq:raysecondary}
 \deg_q N_\beta(L_{c_u})\le\beta,\qquad
 [q^\beta]N_\beta(L_{c_u})=
 \begin{cases}
     L_{t_u}^{Y}&\ba_Y(u)=(b,\beta),\\
     0&\text{otherwise}.
 \end{cases}
\end{equation}
Here $L^Y$ uses the leading ring at $Y$. Indeed
taking the primary product in the $c$-basis
just extracts $t$-degree $b$ from canonical
products at $Y$, since lower primary changes
cannot contribute. Apply P4 and P7 there.
Likewise $F$ preserves the cuts in $\beta$,
because in the $c$-basis it is the coefficient
of $t^D$ of the canonical section action of $G$.
Only the degree-zero changes on the primary
section can affect this coefficient.

\smallskip
\noindent\emph{Approximation at integral secondary degrees.}
For every integer $h$ we claim there is a finite
matrix $z$ over the evaluated $V_b$ such that
\begin{equation}\label{eq:rayapprox}
                         \deg_q(F-L_z)<h
\end{equation}
on the whole level. We work with the current
remainder $A=F-L_z$, keeping $z=z^*$ and
starting at zero. It satisfies~\eqref{eq:raymult},
and $A^m$ is again a finite left multiplication.
Indeed
\[
       F L_u=L_{F(u)},\qquad
       L_u F=L_{F(u^*)^*}
\]
by~\eqref{eq:raymult}, so every mixed term in
the power has this form. All powers $A^N$
for $N\ge m$ are therefore finite left
multiplications as well.

Treat the secondary values in increasing order.
Suppose the actions at $\gamma<\beta$ have degree
less than $h$. If $d=\deg_q N_\beta(A)\ge h$,
write $P=[q^d]N_\beta(A)$. These degrees are
bounded above by~\eqref{eq:raybands} and the
nonpositive basis changes. Let $\beta_0$ be
the smallest secondary value. Take $N\ge m$
with $N>\beta-\beta_0$ and write $A^N=L_j$.
The $c$-coordinates of $j$ on lower sections have
degree at most $N(h-1)-\beta_0$. Indeed their
actions there have degree at most $N(h-1)$,
and induction using~\eqref{eq:raysecondary}
gives this bound exactly as at the start of
the proof. Since
\[
               N(h-1)-\beta_0<Nd-\beta ,
\]
no such coordinate contributes at $Nd$ on the
current section. Faithfulness gives
$P^N=L^Y_{j'}$ with $j'$ the finite matrix on
this section extracted from $j$ at $Nd-\beta$.

On the current section, taking degree $d+\beta$
in~\eqref{eq:raymult} gives the same equations
for $P$ in the leading ring at $Y$. In particular
$P$ is symmetric by the leading trace there.
Take a common integral right unit for the
entries of $j'$ by P2, and place it on the
diagonal of $g$. Then $P^N(1-L_g^Y)=0$ and
$\ker P^N=\ker P$ by successive squared norms.
Thus $P=L_{P(g)}^Y$. Its representing matrix
is self-adjoint, integral and finite. Add to
$z$ its lift in the $c$-basis multiplied by
$q^{d-\beta}$. This preserves the earlier
actions and strictly lowers $d$. The process
at each section terminates by integrality.

The resulting bound on sections gives the full
bound~\eqref{eq:rayapprox}. In fact the top
matrix of $A$ is symmetric in the $t_u$-basis.
It is unchanged in the $c$-basis and is triangular
by the secondary cuts, hence block diagonal.
Thus some section detects the highest degree
whenever $A\ne0$.

\smallskip
\noindent\emph{Recovery and descent.}
Define the coordinates of $f$ by~\eqref{eq:rayrepr},
initially allowing infinitely many. Choose the
finite exponent sets above to include zero.
After evaluation all these coordinates have
exponents in the fixed finite set
$\eta(E_\sigma+E_F)$. For the approximation
\eqref{eq:rayapprox}, orthogonality gives,
uniformly over all entries and all $u$,
\[
    \deg_q [t_u](f_{ij}-z_{ij})
                       <h+\max\eta(E_\sigma).
\]
Choose $h$ so that the right side is below
$\min\eta(E_\sigma+E_F)$. Then $f$ is supported
on the finite support of this $z$. By separation
in~\eqref{eq:rayseparate} the same holds before
evaluation. Taking arbitrarily small $h$ now
proves $F=L_f$ after evaluation, since multiplication
has the uniform degree bound $\max\eta(E_p)$.
Both sides of this identity use only exponents
in~\eqref{eq:rayseparate}, so the identity holds
over $R$ itself. Symmetry and faithfulness give
$f=f^*$.
\end{proof}

\begin{lemma}[A Laurent lift at one ray]\label{lem:raylift}
There exist a finite set $E_X\subseteq\Lambda$
and a constant $K_X$ such that, simultaneously
for all $w\in W$, there are finite integral
Laurent polynomial elements $H_w\in\HH$ with
\begin{equation}\label{eq:raylift}
 \begin{gathered}
 H_{w^{-1}}=H_w^*,\qquad
 \deg_X(H_w-T_w)<0,\qquad
 \mu_X(H_w)=\ba_X(w),\\
 \operatorname{supp}_\Lambda H_w\subseteq E_X,\qquad
 [T_u]H_w\ne0\ \Longrightarrow\ \ell(u)\le K_X\ell(w).
 \end{gathered}
\end{equation}
More generally a finite Laurent polynomial input
of nonpositive $X$-degree can be corrected by
terms of strictly negative $X$-degree to have
operator degree at most $e$, provided its terms
of degree zero are supported on indices of value
at most $e\ge0$. For a nonzero residue the minimum
is the largest value on that residue, with all
coefficients still taken over $R$.
\end{lemma}
\begin{proof}
As in~\eqref{eq:opmax},
$\mu_X(G)=\max_b\deg_X M_b(G)$, since leading
matrices for the two adjoints are transposes
over $R$ and remain so in the $r$-basis. The
standard products have bounded $X$-degree, for
example by the fold formula. At the greatest
level of a nonzero residue,~\eqref{eq:rayorth}
and faithfulness give the lower bound.

For the upper bound place the input and its
adjoint in the two off-diagonal positions of
a self-adjoint matrix $G$ with zero diagonal.
The actions on levels $c\le e$ have degree
at most $e$. Treat levels $b>e$ in increasing
order. Whenever $D=\deg_X M_b(G)>e$, we have
$D<b$ by~\eqref{eq:rayorth} and the restriction
on the residue. By Lemma~\ref{lem:rayinner},
$[t^D]M_b(G)=L_f$ for a finite self-adjoint
matrix $f$. It has zero diagonal by~\eqref{eq:rayrepr}.
Replace $G$ by
\[
                        G-t^{D-b}\widehat f .
\]
This changes only negative degrees, preserves
all earlier actions and strictly lowers $D$.
The process terminates, and the upper right
entry gives the desired correction. For $T_w$
the construction respects inversion by uniqueness
of the changes and interchange of the two
matrix indices.

It remains to verify uniformity for these
inputs. There are only finitely many pairs
$(b,D)$ in the construction, used at most once
each. At every stage discard scalar terms of
$X$-degree less than $-M(X)$ in standard
coordinates. They cannot affect any nonnegative
action degree by~\eqref{eq:rayorth} and the
nonpositive change of basis. If the current
scalar exponents range over a fixed finite set,
the exponents of the next leading matrix $F$
range over a fixed finite set by~\eqref{eq:raybands},
independently of all word indices. This is
therefore true of $f$ by~\eqref{eq:rayrepr},
and of the retained part of $t^{D-b}\widehat f$
by~\eqref{eq:raybands} at the finitely many
retained degrees. Starting at exponent zero
proves existence of $E_X$.

For the length estimate say an operator has
radius $r$ if inputs of length at most $n$
have outputs of length at most $n+r$ for all
$n$. Triangular coordinate changes have radius
zero. If $G$ has support in length at most $r$,
the initial $F$ has radius $r$ and $F^m=L_j$
in Lemma~\ref{lem:rayinner} has $j$ supported
in length at most $mr$, taking $m=M(X)+1$.
During secondary approximation keep these bounds
for $A$ with a current radius $r$. The expansion
using~\eqref{eq:raymult} gives a representing
matrix for $A^N$ of support length at most $Nr$.
For $j'$ use the selectors from the proofs of
\cite[Corollary~4.10 and Lemma~6.6]{SeriesII}. The right selector
for $t_u$ occurs up to sign at an index of $t_{u^{-1}}t_u$ by
the leading trace pairing, hence has length at most $2\ell(u)$.
This support argument applies at the ordered weight $Y$.
Consequently a common right unit for the entries of $j'$ can
be taken with support in length at most $2Nr$.
Thus $P(g)$ has support length at most $(2N+1)r$.
The same bounds with this enlarged radius hold
for the new remainder and its $m$-th power by
the mixed product identities in that proof.

Here $\eta,h,m,N$ can be fixed at each primary
step independently of $w$, by the uniform
exponent sets just proved. The initial upper
bound for $d$ is uniform as well. During the
treatment of a secondary level $\beta$ the
new terms have full degree at most
$d-\beta+\beta_{\max}$ by the canonical product
bounds on this section, where $\beta_{\max}$
is the largest secondary value. Thus finitely
many levels and strict integral decreases on
each give a uniform bound on the number of
changes needed to reach the precision used
to locate the support of $f$. This proves the
claimed length bound by multiplication of the
finitely many radius factors.
\end{proof}

At $X=0$ the assertion about the single ray
holds with $H_w=T_w$, since $X$ assigns degree
zero to every monomial.

\subsection{A common Laurent basis of minimum operator degree}
\label{sub:uniformlift}

Suppose P1, P2 and P4 hold on a dense set of
strictly positive integral directions. Let
$\mathcal C$ be any relatively open rational
polyhedral cone in the nonnegative orthant on
which the ordered levels are fixed and have fixed
integral value forms. We allow zero coordinates.
\cite[Corollary~5.7]{SeriesIII} supplies such cones.
Write $\Xi=\Lambda_{\mathcal C}$ and denote the
value form at $w$ by $a_w$. We compare these forms
on the relative interior, writing $a_u<a_w$ when
the comparison is strict there. Put
\[
 P=\{\delta\in\Xi:X(\delta)\ge0
              \text{ on }\overline{\mathcal C}\},
 \qquad P^+=P\setminus\{0\},\qquad R=\Z[-P].
\]
Thus $R$ consists of the finite Laurent polynomials
supported in $-P$. Each member of $P^+$ is strictly
positive throughout $\mathcal C$, including at
its ordered weights by Lemma~\ref{lem:sign}.
For a form $d$ let $\operatorname{cut}_d$ retain
the terms of a Laurent polynomial whose exponents
lie \emph{outside} $d-P$. These are precisely the
terms exceeding $d$ at some extreme ray of the
closed cone, before collecting equal powers.

For $u\in W$ take $r_u$ from~\eqref{eq:reducedrel}
for the weak cut starting at $a_u$, so that
\begin{equation}\label{eq:dualrel}
 r_u=T_u+\sum_{a_z<a_u}R_{zu} T_z,\qquad
 \operatorname{supp}R_{zu}\subseteq-P^+ .
\end{equation}
These are finite columns, with $z<u$ in each
nonzero correction. The support assertion follows
by testing at generic real points of the cone.
The $r_u$ form a basis by Bruhat triangularity.
The members in any weak cut form a basis of its
ideal, by triangularity in canonical coordinates.
Write $(x,y)=\tau(y^*x)$, so the standard basis
is orthonormal for this bilinear form.

\begin{lemma}[Dual description of the operator degree]\label{lem:dualop}
At every ordered weight $L$ of the cone and for
each finite Laurent multiplier $x$,
\begin{equation}\label{eq:dualop}
 \mu_L(x)=\max_{u\in W}
                 \big(L(a_u)+\deg_L(x,r_u)\big).
\end{equation}
Here the $r_u$ are evaluated at $L$. For an integral
point $X$ of the closed cone the formula holds as
well with coefficients in $\Z[\Xi]$, using degrees
before collecting terms with equal $X$-value.
In~\eqref{eq:dualrel} a term of $X$-degree zero
in $R_{zu}$ requires $X(a_z)=X(a_u)$.
\end{lemma}
\begin{proof}
The product $r_u^*x$ has degree at most $\mu_L(x)$,
by the right operator bound from transposition and
inversion. It belongs to the ideal of values at
least $L(a_u)$. Its trace therefore has degree at
most $\mu_L(x)-L(a_u)$ by P1. Conversely
\[
       [T_z](xT_y)=(x,T_z T_{y^{-1}}).
\]
The coefficient of $r_u$ in this last test vector
has degree at most $L(a_u)$. Indeed first expand
the product in canonical coordinates and use the
definition of $\ba$. The change from $C_h$ to
the $r$-basis uses only indices $u$ with $a_u\ge a_h$
and coefficients of nonpositive degree. This proves
the reverse inequality and attainment, since
the standard products use just a finite set of
exponents by the fold bound.

At $X$ keep the variables in the kernel. The bound
on every product coefficient in the $r$-basis
persists by testing at generic real points and
taking limits. In the first inequality the same
argument works since $\mu$ of a fixed finite
multiplier before collecting terms is the maximum
of finitely many linear forms. This proves the
formula, with attainment as before. Finally refine
$X$ by a generic order from $\mathcal C$. The
refinement belongs to $\mathcal C$. By
\eqref{eq:zerocut} the primary degree zero terms of
$r_u$ are supported on indices of primary value
at least $X(a_u)$. As $a_z<a_u$ implies
$X(a_z)\le X(a_u)$, equality is necessary.
\end{proof}

\begin{theorem}[Simultaneous minimum]\label{th:uniformlift}
For the entire cone there is a basis $(X_w)_{w\in W}$
of the Hecke algebra over $\Z[\Xi]$ with
\begin{equation}\label{eq:uniformlift}
 X_w=T_w+\sum_{a_u>a_w}x_{uw}T_u,\qquad
 \operatorname{supp}x_{uw}\subseteq-P^+,\qquad
 X_{w^{-1}}=X_w^* .
\end{equation}
The coefficients are Laurent polynomials and each
column is finite. A single finite set of exponents
works for all columns and for the inverse change
of basis. There is a constant $K$ depending on
the system and the cone such that the two columns
at $w$ are supported in $\mathcal B_{K\ell(w)}$.
At every ordered $L$ in $\mathcal C$,
including orders with infinitesimals, and every
finitely supported family of Laurent coefficients
$c_w$ at $L$, one has
\begin{equation}\label{eq:uniformmin}
       \mu_L\Big(\sum_w c_w X_w\Big)
             =\max_w\big(\deg_L c_w+L(a_w)\big).
\end{equation}
Both leading operator matrices of $X_w$ in the
standard basis are independent of $L$. They are
block diagonal by the common levels, zero on
levels below $a_w$, and on its own level they
are left and right multiplication by $t_w$.

There is exactly one such basis with each
$x_{uw}$ in~\eqref{eq:uniformlift} supported
outside $a_w-a_u-P$. It is given by the following
recursion in increasing order of the levels.
Start with $x_{ww}=1$ and $x_{zw}=0$ for all
other $z$ with $a_z\le a_w$. Then set
\begin{equation}\label{eq:cutrec}
        x_{uw}=-\operatorname{cut}_{a_w-a_u}
                     \Big(\sum_{a_z<a_u}R_{zu}x_{zw}\Big)
                                \qquad(a_u>a_w).
\end{equation}
\end{theorem}

By~\eqref{eq:uniformmin} the minimum for any nonzero
prescribed finite degree-zero vector, with only
strictly negative changes allowed, is the largest
value on that vector. Indeed the residue in the
$X$-basis is the prescribed vector itself, and one
can take all $c_w$ constant. This extends
\cite[Theorem~4.11]{SeriesII} to ordered weights under
the present density hypothesis. The number of
levels bounds the number of stages in the recursion.
The issue is that a \emph{row} of $R_{zu}$ can have
infinite support.

\begin{proof}
For fixed $w$ write $e=a_w$. Each individual
coefficient in~\eqref{eq:cutrec} is a finite
Laurent polynomial. It has the required strictly
negative support by~\eqref{eq:dualrel}. The recursion
solves the successive inequalities
\begin{equation}\label{eq:dualcondition}
             \operatorname{supp}(X_w,r_u)
                          \subseteq e-a_u-P .
\end{equation}
Indeed the terms of $X_w$ at still higher levels
do not enter. This proves uniqueness with the
indicated support convention, since the inequalities
are necessary by Lemma~\ref{lem:dualop} at generic
real points. Inversion preserves the recursion by
uniqueness of the reduced representatives. We
will show that its output has finite support in
$W$, with a common finite set of exponents for
all $w$.

\smallskip
\noindent\emph{Matching the lower coordinates on one ray.}
Fix a level $b>e$ and suppose by induction that
\[
                 x=\sum_{a_z<b}x_{zw}T_z
\]
is finite, with the uniform exponent bound. A
term kept by~\eqref{eq:cutrec} at $a_u=b$ must
exceed $e-b$ on one of the finitely many extreme
rays. Fix the primitive integral generator $X$
of such a ray and set $k=X(b-e)$. For $k=0$
there is nothing to retain on this ray. For
$k>0$ we claim that a finite Laurent polynomial
$h$ over $\Z[\Xi]$ can be chosen with
\begin{equation}\label{eq:raymatch}
 \mu_X(h)\le X(e),\qquad
     \deg_X[T_z](x-h)\le-k\quad(a_z<b).
\end{equation}
As in Lemma~\ref{lem:dualop}, no kernel variable
is set equal to one in measuring degrees.
Use the multipliers $H_z$ of Lemma~\ref{lem:raylift}
after mapping $\Lambda$ to $\Xi$. Their leading
term stays $T_z$ and their operator bound cannot
increase, since only terms of equal $X$-degree
are combined. Their bound is $X(a_z)$ by exact
specialization.

Start with $h=0$ and match degrees $-i$ for
$i=0,\ldots,k-1$. Suppose the earlier degrees
are matched. Let $p_z$ be the homogeneous part
of $[T_z](x-h)$ of $X$-degree $-i$, for $a_z<b$.
We first show
\begin{equation}\label{eq:matchvanish}
              p_z=0\qquad\text{if }X(a_z)>X(e)+i.
\end{equation}
For such $z$, the pairing $(x-h,r_z)$ has degree
strictly less than $-i$ by~\eqref{eq:dualcondition}
at the preceding levels and the operator bound on
$h$. In its degree $-i$ coefficient the only terms
apart from $p_z$ involve $p_y$ with $a_y<a_z$ and
$X(a_y)=X(a_z)$, by the last assertion of
Lemma~\ref{lem:dualop}. Induction in increasing
order of $a_z$ proves~\eqref{eq:matchvanish}.
Now add $\sum_{a_z<b} p_z H_z$ to $h$. This is a
finite sum. It respects the operator bound by
\eqref{eq:matchvanish} and matches the prescribed
coordinates through degree $-i$. The construction
proves~\eqref{eq:raymatch}. Throughout, the exponent
sets are contained in a fixed finite set independent
of $w$, by induction on $i$ using the uniform
assertion of Lemma~\ref{lem:raylift}. The same
induction bounds the support length by a constant
times $\ell(w)$ if this holds for $x$, since
$H_z$ has support length at most a fixed multiple
of $\ell(z)$.

\smallskip
\noindent\emph{Finiteness on the whole cone.}
For $a_u=b$ the pairing $(h,r_u)$ has degree
at most $-k$. By~\eqref{eq:raymatch} and
\eqref{eq:dualrel}, at every exponent of
$X$-degree greater than $-k$ the polynomial
\[
        -\sum_{a_z<b}R_{zu}x_{zw}
\]
therefore agrees with $[T_u]h$. Its part retained
on this ray has finite support in $u$, with the
uniform exponent bound. Taking the union over
the rays proves both finiteness assertions and
the length bound at $b$. Induction completes the
construction. For
the zero cone there is just one level and we use
$X_w=T_w$. The off-diagonal change in
\eqref{eq:uniformlift} strictly raises the level,
so is nilpotent with exponent at most the number
of levels. This proves the basis and inverse
assertions.

\smallskip
\noindent\emph{Leading matrices.}
By Lemma~\ref{lem:dualop} and~\eqref{eq:dualcondition}
the two operator degrees are at most $L(e)$.
At a generic real weight this says that all
exponents of both matrices belong to $e-P$,
by varying that weight. Hence only the monomial
of exponent $e$ can reach $L(e)$ anywhere in the
cone. In the canonical basis the top matrices
are unchanged, since the changes are the identity
modulo strictly negative exponents. They are
block diagonal by the transpose and ideal argument
of~\eqref{eq:opmax}. On a lower level of value
$c$ the whole action has degree at most $L(c)$
by the product bound. On the level of $w$ the
two leading actions are those of $t_w$ since
$X_w$ differs from $C_w$ in strictly negative
degrees. The action is faithful there by
\eqref{eq:weakorth}.

For~\eqref{eq:uniformmin} take the least level
among the maximizing indices on the right.
On this level the top contributions from the
other maximizing levels vanish. Those from the
chosen level give the regular action of a nonzero
vector, so cannot cancel. This proves the formula.
\end{proof}

\subsection{The algebra of the common leading matrices}
\label{sub:orthresidue}

Here is an integral form of the operator algebra which
uses the entire cone at once. Keep the hypotheses of
Theorem~\ref{th:uniformlift}. Define
\[
 \mathcal O_{\mathcal C}=
   \{x\in\HH_{\Z[\Xi]}:xT_y\in\textstyle\bigoplus_z R T_z
                                       \text{ for all }y\},
 \qquad
 \mathfrak m=\bigoplus_{\delta\in P^+}\Z v^{-\delta}
                                      \subseteq R.
\]
Thus $R/\mathfrak m=\Z$. Put $Q_w=v^{-a_w}X_w$.
Denote by $P_w$ the constant matrix of left
multiplication by $Q_w$ in the standard basis.
The definition of $\mathcal O_{\mathcal C}$ concerns
only standard products, with no choice of order inside
the cone.

\begin{corollary}\label{cor:orthresidue}
The algebra $\mathcal O_{\mathcal C}$ is free over
$R$ with basis the $Q_w$. Its reduction modulo
$\mathfrak m$ is the integral algebra with basis
the matrices $P_w$, with involution given by transpose.
It has an ideal filtration by the spans of $P_w$
with $a_w\ge b$. At $b$ its quotient by the strictly
higher span is the common leading ring of that level,
under $P_w\mapsto t_w$ for $a_w=b$.

At every ordered weight of the cone the integral
Laurent multipliers of operator degree at most zero
are obtained by extending scalars from $R$ to the
ring of nonpositive Laurent polynomials at that
weight. Their constant operator algebra is the same
integral matrix algebra on every such specialization.
\end{corollary}
\begin{proof}
Expand an element in the $Q$-basis over the full
group ring. By~\eqref{eq:uniformmin} at generic real
points it lies in $\mathcal O_{\mathcal C}$ exactly
when all expansion coefficients are in $R$.
At an ordered point the same formula proves the
base change assertion directly. Reduction takes
products to products of the $P_w$, which are
linearly independent by the least-level argument
in the proof of Theorem~\ref{th:uniformlift}.
The matrices and their transposes have finite
columns by the standard pairing. The span at and
above $b$ is exactly the kernel of the action on
all lower levels, by that same argument. Its
restriction to level $b$ is the faithful left
regular image of the leading ring there, proving
the identification.
\end{proof}

\begin{example}\label{ex:ortho4}
In $I_2(4)$ take $0<a=L(s)<b=L(t)$, and let
$d=stst$. The increasing list of levels is
\[
 \begin{array}{c|ccccc}
 \text{value}&0&a&b&2b-a&2a+2b\\ \hline
 \text{indices}&1&s&t,st,ts,sts&tst&d .
 \end{array}
\]
Here $X_w=T_w$ at $1,s,t,d$. For the other four
indices~\eqref{eq:cutrec} gives
\[
 \begin{array}{c|cccc}
 w&st&ts&sts&tst\\ \hline
 X_w-T_w&-v^{-a-b}T_d&-v^{-a-b}T_d&
                        -v^{-b}T_d&-v^{-a}T_d .
 \end{array}
\]
Indeed $1,s,t$ already have the required operator
bounds by the quadratic relations. In $r_{tst}$
the coefficients at $st,ts$ are $v^{-b}$, and
the one at $sts$ is zero. This follows from
$C_{tst}=C_t C_s C_t-(v^{b-a}+v^{a-b})C_t$,
and $-b<a-b$. The final cut uses
$[T_w]C_d=v^{L(w)-L(d)}$.
For example
\[
           Q_sQ_t=v^{-a}Q_{st}+Q_d,\qquad
                         P_s P_t=P_d .
\]
Thus the product across different levels can be
nonzero in the reduced algebra. The separate
leading rings appear as its successive quotients.
\end{example}

There is also a characterization of the level cones
by the existence of a basis of this kind. In this
characterization the basis need not be canonical
or have any specified support in Bruhat order.

\begin{corollary}\label{cor:orthcone}
Under the density hypothesis of
Theorem~\ref{th:uniformlift}, let $\mathcal D$ be
a relatively open rational polyhedral cone in the
nonnegative domain. The following conditions are
equivalent.
\begin{enumerate}
\item The levels, their order and their linear
value forms are fixed on $\mathcal D$.
\item There is a Laurent basis $Y_w$ over
$\Z[\Lambda_{\mathcal D}]$ equal to $T_w$ modulo
strictly negative degrees throughout $\mathcal D$,
and a finite list of strictly ordered integral linear forms
$d_1>\cdots>d_m$ on $\mathcal D$, with an assignment
$w\mapsto i(w)$, such that at every real point
$L\in\mathcal D$,
\[
 \mu_L\Big(\sum c_w Y_w\Big)
       =\max_w\big(\deg_L c_w+L(d_{i(w)})\big)
\]
for all finite sums with evaluated Laurent coefficients.
\end{enumerate}
In {\rm(2)} the assigned forms necessarily give
$\ba_L(w)$. Under either condition the basis of
Theorem~\ref{th:uniformlift} works at all ordered
points.
\end{corollary}
\begin{proof}
Only the converse needs proof. At each integral point
the minimum operator degree with residue $T_w$ is
$\ba_L(w)$ by Theorem~\ref{th:uniformlift} applied
to the facet of \cite[Corollary~5.7]{SeriesIII} containing
that point. It is also $L(d_{i(w)})$ by (2), since the
transition and its inverse preserve nonpositive
degree and act as the identity on residues. For the
inverse, take a highest coefficient of a given
finite expansion in the $Y$-basis. At that degree
its standard coordinates agree with the expansion
coefficients. This proves the comparison at integral
points. Apply Lemmas~\ref{lem:sign} and~\cite[Lemma~4.2]{SeriesII}
to transfer the equality to each ordered point.
\end{proof}

\subsection{Ideals when the value forms cross}\label{sub:gradeideals}

Suppose all the functions $\ba(w)$ are linear on
$\mathcal C$ as in \cite[Theorem~6.1]{SeriesIII}. Write
$a_w\in\Xi=\Lambda_{\mathcal C}$ for their forms.
We use {\rm(T)} and the comparisons of cuts in that
theorem. In this subsection we need neither P2 nor
{\rm(H4)}. The finite list of distinct forms is
allowed to change order. Say that $I\subseteq W$
is a union of fibres of the forms if $u\in I$ and
$a_z=a_u$ imply $z\in I$. At a generic weight this
just means a union of levels.

\begin{theorem}\label{th:gradeideals}
Suppose $I$ is a union of fibres of the forms and
its canonical span is a two-sided ideal at one
generic weight in $\mathcal C$. At every generic
weight in the cone it gives the same ideal in the
algebra over $\Z[\Xi]$. At any ordered weight in the
cone the image of this ideal is the canonical span
on $I$.

In particular, write $a_z\succeq a_u$ if
$L(a_z)\ge L(a_u)$ throughout the cone. Every
two-sided comparison $z\le_{LR}u$ at any point
of the cone requires $a_z\succeq a_u$. The sets
\begin{equation}\label{eq:jointcut}
                         I_u=\{z:a_z\succeq a_u\}
\end{equation}
therefore give common ideals.
\end{theorem}

\begin{proof}
We use a test on a proposed ideal $F$. At the
weight under consideration suppose $F$ has a
Bruhat unitriangular bar-invariant basis on the
indices of $I$, allowing shorter terms outside
$I$. Suppose also that for each value $b$ the
image on the section at $b$ of the intersection
of $F$ with the weak cut at $b$ is supported on $I$.
Then $F$ is the canonical span of $I$.

Indeed eliminate the shorter indices in $I$.
In canonical coordinates this gives
\[
              C_i+\sum_{z\notin I}h_z C_z,
                         \qquad\overline{h_z}=h_z.
\]
If a correction occurs, let $d\ge0$ be the largest
degree in the corrections and let $b$ be a value
at which this degree is attained. Put
$u=\sum_{\ba(z)=b,\ z\notin I}[v^d]h_z\,t_z$.
Multiply the displayed vector on the left by
the lift of $u^*$ in the canonical basis.
The product lies in $F$ and in the weak cut
at $b$. On its section at $b$, at degree $b+d$,
the part outside $I$ is $u^*u$. Indeed the leading
table is constant by \cite[Theorem~6.1]{SeriesIII},
and every nonzero entry has identical value forms
at all three indices, by testing at a generic
point. Thus the term from $i$ cannot contribute
outside $I$ even if $d=0$. The nonvanishing
of $u^*u$ by~\eqref{eq:weakorth} contradicts
the support condition. This proves the test.

\smallskip
\noindent\emph{A crossing of orders.}
Take two generic opposite refinements $Y,Z$ of
$X\in\mathcal C$ as in Section~\ref{sub:primaryalgebra}.
On each primary section use $k_w=l_w$ in the
notation of~\eqref{eq:secondary}. The proof of
\cite[Proposition~6.5]{SeriesIII} gives the
orthogonal decomposition in the $o$-basis at
every secondary cut $k_w\ge r$, with the two
summands spanned respectively by the $Y$-columns
on that cut and the $Z$-columns on its complement.
Both summands are stable under bar, since each
has a bar-fixed basis. Hence the projection onto
the first along the second commutes with bar.
Its matrix in the $Y$-basis has entries fixed
by bar. Yet it is diagonal in the $o$-basis,
so in the $Y$-basis all off-diagonal entries
have strictly negative exponents by
\cite[Lemma~6.2]{SeriesIII}. They vanish. The
same argument works in the $Z$-basis, using
strictly positive exponents. Varying $r$ proves
that both bases split by the \emph{individual}
secondary values, on precisely the same index sets.
Since $Y$ is generic, these values inside a primary
section distinguish the different forms.

Consequently if $F$ is the canonical ideal on $I$
at $Y$, its intersection with each common primary
cut has image supported on $I$ in the $Z$-basis
of the section. Intersecting further with any
secondary cut proves the support condition in
the test at $Z$. The basis condition holds by
triangularity. Thus $F$ is the canonical span
at $Z$ as well.

\smallskip
\noindent\emph{All weights of the cone.}
On a full dimensional piece where the forms have
fixed strict order, \cite[Lemma~5.2]{SeriesIII}
identifies all cuts for the generic orders. The
image of $F$ on each section is either zero or
the whole section, by its description at the
initial weight. Hence the same test gives the
claim throughout that piece. Join two generic
real points by a segment. There are only finitely
many crossings in the order of the forms. At
each crossing take the two generic refinements
using the endpoints as secondary weights. These
induce opposite orders on the kernel, since a
strict convex combination of the two endpoints
vanishes there. This proves the assertion for
all generic orders, using real representatives
of the finitely many strict comparisons.

For arbitrary $X$ take $Y,Z$ as above. The
specialized $Y$-columns form a Bruhat
unitriangular basis, so their subspans on $I$
and a primary cut intersect in the span on the
common indices by~\eqref{eq:height}. On every
primary section the $o$-basis goes to the standard
coordinate basis $t_w$ by \cite[Lemma~6.2]{SeriesIII}.
The splitting just proved therefore gives the
support condition at $X$. Apply the test once
more.

Finally take for $I$ every weak cut at every generic
order of the cone. The ideal assertion implies
that $z\le_{LR}u$ forces $z$ into each such cut
containing $u$. These comparisons give
$a_z\succeq a_u$ by density and Lemma~\ref{lem:sign}.
This proves the last part.
\end{proof}

\subsection{A Laurent basis across all crossings}
\label{sub:flexbasis}

We now assume P1, P2 and P4 on a dense set of
strictly positive integral directions. Keep
$\mathcal C$ in the nonnegative orthant and the
notation $a_w,\Xi$ of Section~\ref{sub:gradeideals}.
We continue to assume linearity of all the values,
allowing crossings. As in Section~\ref{sub:uniformlift}
let $P$ consist of the exponents nonnegative on
$\overline{\mathcal C}$ and put $P^+=P\setminus\{0\}$.
An ordered point of the closed cone satisfies the
weak inequalities defining the closure. In particular,
at such a point $L$,
\begin{equation}\label{eq:flexcont}
                         \ba_L(w)=L(a_w)
\end{equation}
by lifting $L$ lexicographically by an interior
weight and applying \cite[Theorem~4.5]{SeriesII}.

\begin{theorem}[Simultaneous minimum on a closed cone]\label{th:flexbasis}
There is a basis $Y_w$ over $\Z[\Xi]$ such that
\begin{equation}\label{eq:flexbasis}
 Y_w=T_w+\sum_{u>w}y_{uw}T_u,\qquad
 \operatorname{supp}y_{uw}\subseteq-P^+,\qquad
                           Y_{w^{-1}}=Y_w^* .
\end{equation}
Here $u>w$ is strict \emph{Bruhat} order.
Both changes of basis have finite columns, use
only a fixed finite set of exponents and have
support length at most $K\ell(w)$ in column $w$
for a fixed $K$. At every ordered point $L$ of the
closed cone,
\begin{equation}\label{eq:flexnorm}
 \mu_L\Big(\sum_w c_wY_w\Big)
          =\max_w\big(\deg_L c_w+L(a_w)\big)
\end{equation}
for any finite family of evaluated Laurent
coefficients. The formula also holds with
unevaluated coefficients and degrees measured
before collecting equal powers. If a term in
$y_{uw}$ reaches degree zero at $L$, then
$L(a_u)\le L(a_w)$.

On the open cone both leading operator matrices
of each $Y_w$ are fixed. Moreover a basis satisfying
\eqref{eq:flexbasis} and a formula of the form
\eqref{eq:flexnorm} on the open cone, with any
prescribed integral linear forms in place of the
$a_w$, forces those forms to give $\ba(w)$
throughout that cone.
\end{theorem}

We give the construction. It uses a finite succession
of changes each of which raises the values strictly
for \emph{one} ray. The chosen ray can change. Thus
the existence of a finite inverse does not follow
from Bruhat triangularity alone.

For $u\in W$ define $r_u$ as the unique element in
the common ideal on $I_u$ of~\eqref{eq:jointcut}
having coordinates $T_u$ on $I_u$ in the standard
basis. Existence and uniqueness follow by triangular
elimination as in \cite[Lemma~5.2]{SeriesIII}, using
Theorem~\ref{th:gradeideals}. All terms in $r_u-T_u$
are indexed by $z<u$ and have exponents in $-P^+$.
For an integral ray $X$ of the closure,
\begin{equation}\label{eq:flexopposite}
 [T_z]r_u\text{ has a term of }X\text{-degree zero}
                 \quad\Longrightarrow\quad X(a_z)\ge X(a_u).
\end{equation}
Indeed at a generic refinement of $X$ from the cone
the ideal is contained in the weak primary cut at
$X(a_u)$. In applying~\eqref{eq:zerocut} one uses
the nonpositive primary degrees of the canonical
coordinates of $r_u$, by triangularity.
Throughout the construction a homogeneous part $[j]_X$ retains
its original monomials with $X$-degree $j$.

The dual formula~\eqref{eq:dualop} holds with these
$r_u$ at every point of the open cone and, before
collecting equal powers, throughout its closure.
In fact at a generic point the canonical vector
$C_u$ is a combination of $r_z$ with $z\in I_u$
and coefficients of nonpositive degree. This follows
by eliminating within $I_u$, since $z\in I_u$
implies $I_z\subseteq I_u$. Each such $a_z$ is at
least $a_u$ there. This is exactly what is needed
for the product coefficient bound in the proof
of Lemma~\ref{lem:dualop}. The same ideal argument
works after evaluation inside the cone. The bounds
on the original coefficients at a boundary ray again
follow by limits from generic points. In particular,
with $X$ fixed,
\begin{equation}\label{eq:flexray}
 \mu_X(x)\le e
    \quad\Longleftrightarrow\quad
         \deg_X(x,r_u)\le e-X(a_u)\quad(u\in W).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:flexbasis}]
Start with the standard basis. Visit the primitive
integral generators of the extreme rays of
$\overline{\mathcal C}$ in any fixed order.
Write $Z_w$ for the current basis and $Z$ for
its matrix of standard coordinates. Maintain
\eqref{eq:flexbasis} and the two uniform bounds
also for the inverse change. Require, for
\emph{every} ray $A$, that
\begin{equation}\label{eq:flexstage}
 [0]_A[T_z]Z_w\ne0\quad\Longrightarrow\quad
                        A(a_z)\le A(a_w),
\end{equation}
and for every ray already visited that
$\mu_A(Z_w)\le A(a_w)$. We maintain
\eqref{eq:flexstage} for the inverse as well.
These conditions hold initially.

\smallskip
\noindent\emph{The equations for a new ray.}
Fix the new ray $X$, put $B=M(X)$ and, for a
fixed column $w$, put $e=X(a_w)$. Start with
$x=Z_w$ and keep the basis $Z$ unchanged while
treating all columns for this ray. We shall
subtract combinations of its vectors $Z_u$ with
$X(a_u)>e$. At step $i=0,\ldots,B-e-1$ we require
\begin{equation}\label{eq:flexstep}
          [-i]_X(x,r_u)=0
                   \qquad\big(X(a_u)>e+i\big).
\end{equation}
The equation for $i=0$ already holds by
\eqref{eq:flexopposite} and~\eqref{eq:flexstage}.
There is no step if $e=B$. For later steps assume
the earlier equations, and call an index $u$
high at step $i$ if $X(a_u)>e+i$.

We first match the terms of $x$ of degrees
strictly greater than $-i$ by a finite $h$
with $\mu_X(h)\le e$. Indeed start with $h=0$.
For $0\le j<i$, once the higher degrees have
been matched,
\[
             [ -j ]_X[T_z](x-h)=0
                        \qquad\big(X(a_z)>e+j\big).
\]
To see this, apply~\eqref{eq:flexstep} at $j$
and~\eqref{eq:flexray} to the pairing with $r_z$.
In degree $-j$ the other possible terms come from
strictly shorter indices with $X$-value at least
$X(a_z)$ by~\eqref{eq:flexopposite}. Induction on
length proves the vanishing. Thus we can add
\[
                \sum_z \big([-j]_X[T_z](x-h)\big)H_z
\]
to $h$ without exceeding its operator bound, using
Lemma~\ref{lem:raylift} over $\Z[\Xi]$ as in the
proof of Theorem~\ref{th:uniformlift}. This gives
the match through degree $-j$.

\smallskip
\noindent\emph{The correction and its finite support.}
Put $Z_0=[0]_X Z$. Since both changes of basis have
nonpositive $X$-degree, $Z_0^{-1}=[0]_X Z^{-1}$.
Compute the finite vector $p$ by
\begin{equation}\label{eq:flexp}
      p=Z_0^{-1}[-i]_X(x-h)
\end{equation}
in standard coordinates, and replace $x$ by
\[
                   x-\sum_{u\ {\rm high}}p_u Z_u .
\]
The omitted columns of $Z_0$ are supported on
indices which are not high, by~\eqref{eq:flexstage}.
Thus the new difference from $h$ has no term of
degree $-i$ at a high index. This gives
\eqref{eq:flexstep} by~\eqref{eq:flexopposite}.
All higher degrees were left unchanged.

The formula uses only finite columns. Each of the
two uniform bounds, on parameter exponents and on
length, persists through every step. Indeed the
construction of $h$ uses finitely many additions
and products of coefficient matrices with these
bounds, by Lemma~\ref{lem:raylift}. The same holds
for~\eqref{eq:flexp} and the changes of $x$.
Composition takes finite sums of exponent sets
and multiplies length bounds. The number of steps
is bounded by $B$ for all columns.

\smallskip
\noindent\emph{Preserving every earlier bound.}
Make the subtractions at step $i$ one at a time
in order of increasing length of $u$. Just before
the subtraction at $u$ write $x'$ for the current
vector. We claim
\begin{equation}\label{eq:flexreading}
                   p_u=[-i]_X(x',r_u).
\end{equation}
Indeed the terms of $x'-h$ at degrees above $-i$
are zero. In degree $-i$ only the remaining columns
of~\eqref{eq:flexp} occur. A column with index $z$
whose pairing with $[0]_X r_u$ is nonzero must
have $z\le u$ by Bruhat triangularity and
$X(a_z)\ge X(a_u)$ by~\eqref{eq:flexstage} and
\eqref{eq:flexopposite}. Thus $z$ is high. All
such columns with $z<u$ have already been removed
and the diagonal pairing is one. The term from
$h$ is zero by~\eqref{eq:flexray}. This proves
\eqref{eq:flexreading}, independently of the
auxiliary match $h$.

It follows first that a subtraction with $p_u\ne0$
requires $u>w$. Indeed, the current column is supported
on indices at least $w$, and $w$ is not high.
All terms of $p_u$ have exponents in $-P^+$ by
the two triangular changes and the strict inequality
$u>w$. On every previously visited ray $A$,
\eqref{eq:flexray} gives
\[
               \deg_A p_u\le A(a_w)-A(a_u).
\]
Hence $p_u Z_u$ respects the required operator
bound there. On any ray $A$, a term of $A$-degree
zero in $p_u$ requires an index $z$ simultaneously
in the two degree-zero supports of $x'$ and $r_u$.
Thus $A(a_u)\le A(a_z)\le A(a_w)$ by
\eqref{eq:flexopposite} and~\eqref{eq:flexstage}.
The new column therefore satisfies~\eqref{eq:flexstage}.
This proves all the assertions by induction on
the successive subtractions.

At the end of the ray~\eqref{eq:flexray} gives
the operator bound at $X$. The change from $Z$
to the new family raises $X$-values strictly
off the diagonal, so the inverse change is a
finite sum of powers of its off-diagonal part.
Each of these powers preserves the zero-degree
condition on every ray, by the inequalities just
proved for $p_u$. This verifies all requirements
for the inverse. The results respect $*$, since
\eqref{eq:flexreading} determines successive
corrections uniquely and equal-length subtractions
do not affect each other's pairing. We have
$r_{u^{-1}}=r_u^*$ by the common ideals.
This completes the construction on all rays.

\smallskip
\noindent\emph{Equality and specialization.}
The upper bounds are inequalities on the original
exponents, valid on the closure by the ray tests
and Lemma~\ref{lem:sign}. In the interior the only
possible exponent of a leading matrix is $a_w$.
The argument for~\eqref{eq:uniformmin} proves
\eqref{eq:flexnorm} there, including when different
forms take equal values. The same formula with
original exponents follows on the closure by
limits for real weights, then by finite sign
tests for the finitely many possible exponents
of each finite multiplier and its standard products.

After evaluation on the boundary, the residue of
$Y_w$ is $T_w$ plus terms at strictly larger
Bruhat indices $z$ with $L(a_z)\le L(a_w)$.
Indeed a linear form nonpositive on the cone
that vanishes in the relative interior of a
face vanishes on all its rays. Thus~\eqref{eq:flexstage} applies
to the whole face. At an ordered point take
the smallest such face given by the vanishing
inequalities, using Lemma~\ref{lem:sign}.
On the level $L(a_w)$ the leading action is
therefore regular multiplication by $t_w$
plus higher Bruhat terms of the same value,
by~\eqref{eq:tororder}. These vectors are
linearly independent by triangularity, and
on lower levels the action is strictly below
$L(a_w)$. Taking the least maximizing level
as in~\eqref{eq:uniformmin} proves the evaluated
formula. For the zero cone the standard basis
already has all these properties.

Finally the minimum at a prescribed residue
$T_w$ in the interior is $\ba_L(w)$ by Theorem~\ref{th:uniformlift} on a cone of fixed
ordered levels through $L$. Apply the argument
of Corollary~\ref{cor:orthcone} to obtain the
last assertion.
\end{proof}

\begin{corollary}\label{cor:flexarr}
Under the same density hypothesis, let $\mathcal A$ be a finite
complete rational arrangement. On each nonnegative facet the
existence of a Laurent basis as in Theorem~\ref{th:flexbasis}
with linear degrees is equivalent to linearity of every $\ba(w)$
on that facet.

Suppose in addition that {\rm(H4)} holds at all nonnegative
integral weights and that $\mathcal A$ is stable under independent
changes of signs of the simple conjugacy classes. Then these
conditions on all nonnegative facets are equivalent to
A{\rm(a)} for $\mathcal A$.
In particular the smallest complete arrangement for the cell
partitions suffices for the Laurent bases on the closures of its
nonnegative facets, and sign twists give the remaining facets.
\end{corollary}

\begin{proof}
The first assertion is Theorem~\ref{th:flexbasis}.
By \cite[Theorem~6.1]{SeriesIII}, linearity on a nonnegative
facet is equivalent to constancy of the three partitions there.
The assumed sign symmetries carry every facet to a nonnegative
facet, and the sign twists preserve the partitions.
Finally, a sign change takes any arrangement satisfying A{\rm(a)}
to another such arrangement. Uniqueness of the smallest one
therefore makes it invariant under all these changes.
\end{proof}

\begin{example}[Why independent sign changes matter]\label{ex:signchamber}
For $I_2(4)$ let $a=L(s)$ and $b=L(t)$.
By \cite[Proposition~5.1]{Giso} we have the required properties
at positive weights. On a coordinate ray the positive subsystem
is of type $A_1\times A_1$, so the zero-parameter reduction
above applies. At the origin it is trivial.
Consider the arrangement $a=0$, $b=0$, $a=b$.
The cell table in \cite[\S5.A]{BonSemi} is constant on each of
its nonnegative facets, and Theorem~\ref{th:flexbasis} applies
there by \cite[Theorem~6.1]{SeriesIII}.
For instance, in $0<a<b$ the values are
$0,a,b,2b-a,2a+2b$ by \cite[\S13]{LusztigBook}.
The points $P=(1,-2)$ and $Q=(2,-1)$ belong to the same chamber
of the three-line arrangement in Figure~\ref{fig:signchamber}.
By \cite[Corollary~2.5 and \S5.A]{BonSemi} the left cell of $t$
is $\{t,st\}$ at the first point and $\{t\}$ at the second.
The sign-stable arrangement also contains $a+b=0$,
as in \cite[Proposition~5.1]{BonSemi}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.93cm,y=0.83cm,every node/.style={font=\small}]
 \fill[black!6] (0,0) rectangle (3,-2.7);
 \draw[-{Latex[length=1.8mm]}] (-3.15,0)--(3.35,0) node[right] {$a$};
 \draw[-{Latex[length=1.8mm]}] (0,-2.95)--(0,3.05) node[above] {$b$};
 \draw[thick] (-2.7,-2.7)--(2.7,2.7) node[right] {$a=b$};
 \draw[blue!55!black,thick,dashed] (2.7,-2.7)--(-2.7,2.7) node[left] {$a+b=0$};
 \fill (1,-2) circle (1.8pt) node[below] {$P$};
 \fill (2,-1) circle (1.8pt) node[right] {$Q$};
\end{tikzpicture}
\caption{In Example~\ref{ex:signchamber}, the dashed wall separates
$P$ and $Q$. The left cell of $t$ is $\{t,st\}$ at $P$ and $\{t\}$ at~$Q$.}
\label{fig:signchamber}
\end{figure}
\end{example}

\begin{example}\label{ex:flexB}
We revisit the groups of \cite[Example~6.6]{SeriesIII}
to compare bases on closed cones.
For the two commuting generators of $W(A_1)\times W(A_1)$ one can take $Y_w=T_w$
on the closed nonnegative quadrant. Indeed the two rank-one
standard matrices have degrees equal to the
corresponding simple weights, and the two
rank-one bases tensor to the required basis.
The two middle values cross. For the infinite
dihedral group no basis with a single linear
degree at $st$ can work on that quadrant.
On each of the two closed sectors the standard
basis works. The one-fold bound gives the
required upper estimate on each standard column,
since each nonempty word has value the largest
weight of a letter occurring in it. Applying the
least maximizing level argument of the proof
to these columns gives equality.
\end{example}

\begin{example}\label{ex:flexthree}
In the following example two value forms change order inside
one region of linearity. This is the distinction between
Theorems~\ref{th:uniformlift} and~\ref{th:flexbasis}.
Use the string $0,1,2$ of type $B_3$ with
$m_{01}=4$, $L(0)=b$ and $L(1)=L(2)=a$.
For $0\le b\le a$ consider
\[
             U=T_{101}-v^{-b}T_{0101},
                     \qquad V=T_{02}.
\]
The two parabolics on $\{0,1\}$ and $\{0,2\}$
give the bounds $2a-b$ and $a+b$ respectively,
by Example~\ref{ex:ortho4} with the lighter
letter $0$ and by the commuting calculation.
They give the same bounds in the whole group,
since the standard basis splits over minimal
coset representatives for each left action.
In fact
\[
       \mu_L(cU+dV)=
         \max\{\deg_L c+2a-b,\ \deg_L d+a+b\}.
\]
For $b>0$ the two residues are distinct standard
vectors. Their values are the indicated ones by
parabolic restriction and continuity, so the least
maximizing level argument applies even at $2b=a$.
At $b=0$ the two terms of $U$ have the same
value $2a$ and remain distinct, hence their
difference has nonzero leading action. When
$a=b=0$ independence follows in the group algebra.
Thus the crossing at $2b=a$ needs no change
of either column.
\end{example}

\subsection{Reduction on a face}\label{sub:closedface}

Return to the hypotheses and notation of Theorem~\ref{th:flexbasis}.
Use $\mathcal O_{\mathcal C}$ as in Section~\ref{sub:orthresidue},
now with $R=\Z[-P]$ for this cone. Put $Q_w=v^{-a_w}Y_w$.
Write $\rho(x)$ for the standard matrix of left multiplication by $x$.
For an ordered point $L$ of the closure let $A_L^{\le0}$ be the
subring of $A_L$ with nonpositive exponents. Let $F$ be the
smallest face containing $L$, given by the inequalities of the
closed cone which become equalities at $L$.

\begin{corollary}[Constant operators on a face]\label{cor:faceoperators}
The following identities hold, the second by evaluation.
\[
 \mathcal O_{\mathcal C}=\bigoplus_w R Q_w,\qquad
 A_L^{\le0}\otimes_R\mathcal O_{\mathcal C}
     \simeq\{x\in\HH_L:\mu_L(x)\le0\}.
\]
The integral algebra of constant matrices of these evaluated
operators has basis
\begin{equation}\label{eq:faceoperator}
 P_w(F)=\sum_{\substack{\delta\in P\\ \delta|_F=0}}
                  [v^{-\delta}]\rho(Q_w).
\end{equation}
It is constant on the relative interior of $F$, even when the order
of two value forms changes there. For fixed $L$ the spans with
$L(a_w)\ge b$ and $L(a_w)>b$ are two-sided ideals. Their successive
quotient at a value $b$ is isomorphic to $J_L[b]$ by the map
\begin{equation}\label{eq:facesymbol}
 P_w(F)\longmapsto
 \sum_{L(a_z)=b}
 \big([v^0][T_z]\operatorname{ev}_L Y_w\big)t_z
 \qquad (L(a_w)=b).
\end{equation}
\end{corollary}
\begin{proof}
Expand in the $Q$-basis over the full group ring.
Testing~\eqref{eq:flexnorm} at all generic real points puts the
expansion coefficients in $R$ exactly when all standard matrix
entries are in $R$. At $L$ the same formula gives a basis over
$A_L^{\le0}$ by evaluation, without a flatness assumption.
Each sum in~\eqref{eq:faceoperator} is entrywise finite.
A form in $P$ vanishes at $L$ exactly when it vanishes on $F$,
by finite sign realization. Constant extraction is multiplicative
on $A_L^{\le0}$. A nonzero finite integral combination of the
evaluated $Q_w$ has degree zero as an operator by~\eqref{eq:flexnorm},
so the constant matrices are independent.

The $Y$-basis and its inverse have entries in $R$. For the inverse
this follows by triangular recursion in finite Bruhat intervals.
Their evaluated constant matrices are inverse to each other.
The first matrix can only lower the numerical value by
Theorem~\ref{th:flexbasis}. The same holds for the inverse,
since any nonzero off-diagonal entry of the inverse requires a
chain of nonzero entries of the first matrix. Both changes of
basis have finite columns. Thus the two matrices induce inverse
maps on every level, and the vectors on the right of
\eqref{eq:facesymbol} form an integral basis.

The matrices in~\eqref{eq:faceoperator} preserve each numerical
level by the transpose argument of~\eqref{eq:opmax}, applied
entrywise. For $L(a_w)=b$ they vanish on lower levels and act on
level $b$ by regular left multiplication by the indicated vectors,
by~\eqref{eq:tororder}. Faithfulness at the least value occurring
in a nonzero finite combination identifies the weak and strict
spans with the kernels of the actions below $b$ and at or below
$b$, respectively. This proves the ideal and quotient assertions.
\end{proof}

\begin{example}\label{ex:walloperator}
In the explicit basis of Example~\ref{ex:ortho4}, specialize to
$a=0<b$. The only off-diagonal term of degree zero occurs in
$X_{tst}=T_{tst}-v^{-a}T_d$, where $d=stst$. Both indices have
value $2b$. The positive system has commuting generators $t,sts$
and longest element $d$. Its top ring has basis $t_d$, with
$t_d^2=t_d$. The zero-weight decomposition~\eqref{eq:zero}
extends this ring to $\Z[\langle s\rangle]$ with $t_d=1$ and
$t_{tst}=s$, since $tst=ds$. The constant action of
$v^{a-2b}X_{tst}$ on the top level is left multiplication by
$s-1$. Its square is $-2$ times that action. This explains the
zero-degree coefficients in~\eqref{eq:facesymbol}.
\end{example}

\section{Hecke modules on a cone and its boundary}\label{sec:modules}

\subsection{One coefficient ring for the whole cone}\label{sub:path}

Let $\mathcal C$ be a relatively open rational
polyhedral cone with fixed coordinate signs and constant
two-sided partition. For transport inside it we assume
{\rm(T)} and the degree and cut comparisons of
\cite[Theorems~4.4 and~4.5]{SeriesII}, as in \cite[Theorem~6.1]{SeriesIII}.
We assume also P11 throughout the cone. For the
one-sided assertions of Theorem~\ref{th:transport}
assume in addition P9 and constant one-sided partitions.
Given {\rm(T)}, the cut comparisons and two-sided constancy,
{\rm(H4)} on the cone implies the remaining conditions by
\cite[Proposition~4.9]{SeriesII} and the proof of
\cite[Theorem~6.1]{SeriesIII}. The latter comparison uses only
orders on the cone and opposite refinements at points of the cone.
Both refinements stay in it, since the primary signs of its strict
inequalities are unchanged and the secondary weights vanish on its
defining equations. We will give other sufficient
conditions in Section~\ref{sub:oncejoint}. Put
\[
 \Xi=\Lambda_{\mathcal C},\qquad A=\Z[\Xi],\qquad
 \HH_{\mathcal C}=\bigoplus_{w\in W} A T_w
\]
with the Hecke relations for the images of the simple
weights in $\Xi$. No order is needed for this algebra.
A generic weight $P$ of $\mathcal C$ identifies its
parameter ring with $A$ and gives a canonical basis of
$\HH_{\mathcal C}$. Any weight $L$ in the closure defines
a map $A\to A_L$ by evaluation, since the forms vanishing
on the cone vanish also on its closure. This includes
ordered weights satisfying the corresponding weak
inequalities, by Lemma~\ref{lem:sign}. Write
$\operatorname{ev}_L$ for this change of coefficients.

For transitivity on a two-sided section along nested weak
specializations in finite type, see \cite[Corollary~4.3]{ZFinite}.
For comparisons after augmentation in open chambers in types
$\widetilde C_2$ and $\widetilde G_2$, see \cite[Lemma~6.3]{ZAffine}.
\roomfor{5}
\begin{theorem}[Transport over the parameter ring]\label{th:transport}
Fix a generic weight $P$ of $\mathcal C$ and a cell $D$
there, on any of the three sides. The free $A$-module
$V_D^P$ with its $\HH_{\mathcal C}$-action satisfies
\begin{equation}\label{eq:uniformmodule}
                   \operatorname{ev}_L V_D^P\simeq V_D^L
                       \qquad (L\in\mathcal C).
\end{equation}
The isomorphism is Bruhat unitriangular, respects bar
and intertwines the indicated actions. For two-sided cells
it also respects multiplication and $*$.

For two-sided cells and generic weights the isomorphisms
$\Phi_{Q,P}$ given below are independent of the path
in the cone and satisfy
$\Phi_{R,Q}\Phi_{Q,P}=\Phi_{R,P}$ over $A$.
In particular all weights in the cone give isomorphic
augmented integral modules on each side.
\end{theorem}

We first treat different orders that refine a common
point of the cone. For a generic $P$ and $X\in\mathcal C$
such a refinement is $(X,P)$. More generally a generic
weight refines $X$ if its order on $\Xi$ makes evaluation
at $X$ weakly increasing. For generic $P,Q$ let
$T(Q,P)$ be the transition from $P$-canonical coordinates
to $Q$-canonical coordinates in $\HH_{\mathcal C}$.
Write $T_D(Q,P)$ for the submatrix with both indices in
$D$. These matrices are Bruhat unitriangular, so the
columns of both the matrices and their inverses have
finite support.

\begin{lemma}\label{lem:flatlocal}
Suppose $P,Q,R$ are generic and refine $X\in\mathcal C$.
For every two-sided cell $D$ the matrix $T_D(Q,P)$
is an isomorphism $V_D^P\to V_D^Q$ over $A$, with
all the compatibilities of Theorem~\ref{th:transport}.
Moreover
\begin{equation}\label{eq:flatlocal}
                T_D(R,Q)T_D(Q,P)=T_D(R,P).
\end{equation}
\end{lemma}
\begin{proof}
Work on a primary level $V=\{\ba_X=e\}$ as in
Section~\ref{sub:primaryalgebra}, with lattice $\Xi$.
First compare $P$ with the order $P'$ obtained by
reversing its order on the kernel of evaluation at $X$,
keeping $X$ first. The order $P'$ still belongs to
$\mathcal C$ by the strict defining inequalities.
In the notation of~\eqref{eq:secondary}, $k_w=l_w$
by linearity of $\ba(w)$ on the cone. By
\cite[Lemma~6.3]{SeriesIII} the two preorders restricted
to $V$ agree, since their lower sets agree. If two
indices there are comparable, their secondary values
satisfy both opposite inequalities. Hence their values
at $P$ coincide and P11 puts them in the same two-sided
cell. Thus every two-sided cell in $V$ is itself a
lower set on this level, for any refining generic order.

Use \cite[Lemma~6.3]{SeriesIII} again, now for $P,Q$.
In the common primary quotient of
\cite[Theorem~4.4]{SeriesII}, the spans on $D$ agree before
any variable is specialized. After extension to $A$
each span is exactly the corresponding cell module,
with its internal multiplication. Indeed terms in
the ordinary actions originating in $D$ either stay
in $D$ or have strictly higher primary value. The
identification of the two spans is exactly $T_D(Q,P)$.
This proves the algebra, action, bar and inversion
statements. Using the very same quotient for all three
orders gives~\eqref{eq:flatlocal}.
\end{proof}

\subsection{Lower ideals and two-sided preorders}\label{sub:lowerideals}

For $I\subseteq W$ write $\HH_L[I]$ for the
$A_L$-span of the $C_w^L$ with $w\in I$. Put
$\downarrow_L D=\{x:x\le_{LR}^L d\text{ for some }d\in D\}$
for a two-sided cell $D$, using the subscript here for
the weight. We need a way to recognize a canonical span
among ideals. In this test only the coefficients on the
cell at the top of its own lower set have to be inspected.

\begin{lemma}[Detection of a missing index]\label{lem:idealtest}
At a weight $L$ satisfying {\rm(T)}, let $I$ be a union
of left cells. Let $F$ be a left ideal, either over $A_L$
or after extension to its fraction field. Suppose that
for every $i\in I$ it contains a vector
\[
   r_i=C_i^L+\sum_{z\notin I} b_z C_z^L,\qquad
   b_z\in A_L,\quad \bar b_z=b_z .
\]
Suppose further that for every two-sided cell $D$ the
coefficients on $D\setminus I$ vanish on
\begin{equation}\label{eq:cuttest}
              F\cap\HH_L[\downarrow_L D],
\end{equation}
using the extended span in the field case. Then $r_i=C_i^L$
for all $i\in I$. The same holds with right in place of left.
\end{lemma}
\begin{proof}
If some correction occurs, its column has a largest
correction exponent $M$, with $M\ge0$ by bar invariance.
Take a two-sided cell $D$ containing an index at which it
occurs, let $e$ be its value, and put
\[
         u=\sum_{z\in D\setminus I}([v^M]b_z)t_z .
\]
Use the coordinates of $u^*$ in the canonical basis to
form $u'$. The product $u'r_i$ belongs to~\eqref{eq:cuttest}.
On $D\setminus I$ its coefficient vector at $e+M$ is
$u^*u$. Indeed only leading products can contribute.
Inputs in the corrections must then lie in $D$ and
have exponent $M$. If $M=0$ and $i\in D$, the possible
extra vector $u^*t_i$ has all its indices in $I$ by
left support. It therefore disappears on projection to
$D\setminus I$. On that set $u^*u$ is unchanged, since
its outputs lie in the left cells of the inputs from $u$.
It is nonzero by~\eqref{eq:weakorth}. This contradicts the
assumed vanishing. Apply $*$ for the right-hand version.
\end{proof}

In applications, the vectors $r_i$ can be obtained by
triangular elimination. From bar-fixed vectors with leading
terms $C_i^L$ and only shorter corrections, subtract the
already constructed vectors at the shorter indices in $I$.
All coefficients used in this operation belong to the
integral group ring and are bar invariant.

\begin{theorem}[Comparison of two-sided preorders]\label{th:orders}
On the cone $\mathcal C$ of Theorem~\ref{th:transport}
suppose $P,L\in\mathcal C$ and $\ker P\subseteq\ker L$
as subgroups of $\Lambda$. Then
\begin{equation}\label{eq:genericorder}
              {\le_{LR}^L}\ \subseteq\ {\le_{LR}^P}.
\end{equation}
For every two-sided lower set $I$ at $P$, the coefficient
map $A_P\to A_L$ identifies
\[
                A_L\otimes_{A_P}\HH_P[I]=\HH_L[I]
\]
inside $\HH_L$. In particular all generic orders have
the same two-sided preorder and the same lower ideals
over $A$. The assertion requires no finiteness of the
number of cells.
\end{theorem}
\begin{proof}
Intersect the cone with the rational subspace defined by
$\ker P$. A finite basis of this kernel suffices.
In this subspace $P$ is generic, since every form
vanishing there on the intersection vanishes at $P$.
It therefore suffices to take $P$ generic.

\smallskip
\noindent\emph{Two generic refinements of one weight.}
Let $P,Q$ refine $X$ in the cone. Write $F$ for the
ideal $\HH_P[I]$ in $Q$-coordinates. It has the columns
of Lemma~\ref{lem:idealtest} by elimination. For a
two-sided cell $D$ of primary value $e=\ba_X(D)$,
its weak lower span at $Q$ belongs to the weak primary
cut at $e$. By \cite[Theorem~4.4]{SeriesII} this cut is
common to $P,Q$. Its intersection with $F$ is the span
of the common indices of the two sets, in $P$-coordinates.
Modulo the strict primary cut, the span is also on those
same indices in $Q$-coordinates, by the equality of the
individual cell spans in Lemma~\ref{lem:flatlocal}.
This proves the vanishing in~\eqref{eq:cuttest}.
Lemma~\ref{lem:idealtest} gives equality of the spans
on $I$ by unitriangularity. In particular $I$ is a
$Q$-lower set.

\smallskip
\noindent\emph{Fixed ordered levels.}
Suppose now that $P$ is generic and $L$ is arbitrary
in a relatively open subcone on which the ordered levels
and their forms are fixed, with $P$ generic also there.
Use the image $F$ of $\HH_P[I]$ at $L$.
\cite[Lemma~5.2]{SeriesIII} identifies all the weak and
strict cuts, as there are finitely many levels by
\cite[Theorem~6.1]{SeriesIII}. The intersection of $F$
with each weak cut is spanned by the evaluated columns
whose indices belong to both, since all the evaluated
columns form a basis. Its image on the level is a
two-sided ideal with a unitriangular basis on the
indicated subset of that level.

In $L$-coordinates this image is exactly the coordinate
span of the subset. In fact, by
P11, left and right actions preserve each two-sided
cell on the level. If a vector
in the image has a nonzero part on a cell $D$ outside
$I$, multiply it on the left by an element supported
on $D$. In the level product the result is supported
on $D$ alone. It can be made nonzero by taking the adjoint
of the top coefficient vector of that part, as in
Lemma~\ref{lem:idealtest}. This contradicts the leading
indices of the triangular basis. Elimination proves
the asserted equality. We have verified~\eqref{eq:cuttest}
on every cell, so the same lemma gives $F=\HH_L[I]$.

\smallskip
\noindent\emph{Crossing changes of numerical order.}
For a segment argument with augmented modules in type $F_4$,
compare the proof of \cite[Corollary~4.4]{ZFinite}.
Take the finite list of forms from
\cite[Theorem~6.1]{SeriesIII}, ignoring identical forms.
Two generic orders have strict comparisons realized by
generic real points. Join these points by a segment
in the real cone. On each open piece use the fixed-level
argument in the full relative dimension. At a crossing
$X$ use the two orders with first coordinate $X$ and
respective secondary coordinates the two endpoints.
They are generic, realize the comparisons on the two
sides and are covered by the first argument, also at a
simultaneous crossing. This proves the claim for all
generic orders. For a possibly nongeneric $L$ first
pass to $(L,P)$. \cite[Theorem~4.5]{SeriesII} identifies
its primary cuts after evaluation. On each primary
level its individual cell spans specialize to the
coordinate spans by the augmentation argument of
\cite[Lemma~6.3]{SeriesIII}, since each cell there is
lower by Lemma~\ref{lem:flatlocal}. This verifies
\eqref{eq:cuttest} again. The equality of the ideals
follows, and every $P$-lower set is $L$-lower, which
is~\eqref{eq:genericorder}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:transport}]
For a two-sided cell $D$ use its weak and strict lower
sets at $P$. Theorem~\ref{th:orders} identifies their
evaluations with the canonical spans on the same sets
at $L$. Their quotient has basis $D$ and is the indicated
cell module at both weights, since $D$ is still a cell
and both sets are lower. The isomorphism is the $D$-block
of the change of basis, with all the stated compatibilities.
For generic $Q$ it is $T_D(Q,P)$ itself. Composition on
the very same quotient proves the formula for three orders.

For a left cell use its inclusion as a column in the
two-sided module at $P$ and project to the same column
at $L$. These are left module maps, since on a two-sided
cell all comparisons on the left are equivalences by
P9. The composite is still Bruhat unitriangular in
the indicated indices, hence invertible. For right cells
use the other action. The composition law above is asserted
for two-sided transitions. The one-sided maps use the
specified projection at the target. They will also
satisfy a composition law in Theorem~\ref{th:columns}. Finally augmentation
at any $L$ gives the same coefficient map $A\to\Z$,
proving the last assertion.
\end{proof}

\begin{example}\label{ex:twoorders}
In the infinite dihedral group take the cone
$0<L(s)<L(t)$. The two weights $(1,2)$ and $(2,3)$
in the order $s,t$ are both integral, and the first
kills the form $2\bar s-\bar t$ which the second does
not. Thus there is no map of exponent groups sending
the first weight to the second. Theorem~\ref{th:transport}
realizes each of their corresponding cell modules by
evaluation from a single module over
$\Z[v^{\pm\bar s},v^{\pm\bar t}]$.
\end{example}

\subsection{Two-sided ideals at a real first coordinate}
\label{sub:korder}

In this subsection assume the hypotheses of
Section~\ref{sub:gradeideals}, in particular linearity
of the values on $\mathcal C$. Neither P2 nor
{\rm(H4)} is assumed. For an ordered weight $Y$ say
that $X$ is a real first coordinate if $X$ is real and
there is a weak specialization $Y\to X$. Equivalently,
a strictly positive sign at $X$ forces a strictly
positive sign at $Y$. We allow $Y=X$.

\begin{theorem}\label{th:korder}
Suppose $Y,L\in\mathcal C$ and
$\ker Y\subseteq\ker L$. Suppose that $Y$ has a
real first coordinate $X\in\mathcal C$. Then
\[
            {\le_{LR}^L}\ \subseteq\ {\le_{LR}^Y}.
\]
For each two-sided lower set $I$ at $Y$ one has
\begin{equation}\label{eq:korderideal}
     A_L\otimes_{A_Y}\HH_Y[I]=\HH_L[I]
                            \quad\text{inside }\HH_L.
\end{equation}
In particular all generic real points have the same
two-sided preorder and the same two-sided lower
ideals. Their ideals transport to every ordered
point of the cone. The real first coordinate may
lie on any crossing of the value forms inside the
cone.
\end{theorem}

The source condition makes the argument independent
of coefficient commutation. We allow arbitrary
two-sided lower sets, including those meeting only
part of a fibre of the value forms.

\begin{proof}
Intersect the cone with the subspace defined by
$\ker Y$. The points $X,Y,L$ still belong to the
resulting relatively open cone, and $Y$ is generic
there. Thus write $\Xi=\Lambda_{\mathcal C}$
for its lattice after this reduction. We work
first over $\Z[\Xi]$. The zero-dimensional case
is immediate.

\smallskip
\noindent\emph{The section of an individual form.}
For a value form $a$ put
\[
 D_a=\{u:a_u=a\},\qquad
 I_a=\{u:a_u\succeq a\},\qquad I_a'=I_a\setminus D_a.
\]
Both $I_a$ and $I_a'$ give common two-sided ideals
by Theorem~\ref{th:gradeideals}. Take their quotient.
Use as basis $b_u$, $u\in D_a$, the images of the
reduced representatives for $I_a$ constructed as
in~\eqref{eq:reducedrel}. Its transition to each
evaluated canonical basis and the inverse are
Bruhat unitriangular, with strictly negative lower
coefficients. Indeed this holds at every generic
real point by elimination in the common ideal.
The corrections in the standard representatives
are therefore strictly negative throughout the
cone, and the ideal assertion at every weight gives
the two changes on the quotient.

Let $p$ denote the product in this basis multiplied
by $v^{-a}$. Write $P$ for the lattice monoid of
forms nonnegative on the closed cone and
$P^+=P\setminus\{0\}$. We have
\[
                 p=m+p',\qquad
             \operatorname{supp}_\Xi p'\subseteq-P^+ ,
\]
where $m$ is the common leading table on $D_a$.
To verify this, test the products at every generic
real point. The canonical outputs on $D_a$ are
bounded by the value of $a$, and the strict changes
preserve the table there. \cite[Theorem~6.1]{SeriesIII}
makes this table independent of the point. A linear
form bounded above by zero throughout the cone
and zero at an interior point vanishes identically.
This proves the claim even when other forms cross
$a$. There is a single $\epsilon>0$ such that
$X(\delta)\ge\epsilon$ for all $\delta\in P^+$.
Indeed $X$ is in the relative interior, so every
nonzero member of a finite generating set has
positive value there.

\smallskip
\noindent\emph{Support of the ideal in this section.}
Set $D=D_a$, $U=D\cap I$, $V=D\setminus I$.
Use $\pi_U,\pi_V$ for the coordinate projections.
In the leading table $m$ the two coordinate spans
are two-sided ideals with zero mutual products.
Indeed a nonzero leading entry at $Y$ puts all
three indices in a single two-sided $Y$-cell
by {\rm(T)}. For $m$ the regular actions within
either part are faithful by~\eqref{eq:weakorth}.

Let $F=\HH_Y[I]$. The image of its intersection
with the ideal on $I_a$ in the quotient just
constructed is a two-sided ideal $\Gamma$.
It is the span of the $Y$-canonical columns on $U$.
Eliminating their shorter $U$-indices gives the
unique basis with prescribed $U$-coordinates
\[
                b_i+q_i\quad(i\in U),\qquad
         q_i\in\bigoplus_{z\in V}\Z[\Xi]b_z .
\]
Each $q_i$ has strictly negative exponents for $Y$,
hence nonpositive exponents for $X$. Write $q$ for
the map $b_i\mapsto q_i$ on the $U$-span.
For any constant vector $v_0$ supported on $V$,
membership of $p(b_i+q_i,v_0)$ in $\Gamma$ says
\begin{equation}\label{eq:korderrec}
    m(q_i,v_0)
       =-\pi_V p'(b_i+q_i,v_0)
                 +q\pi_U p'(b_i+q_i,v_0).
\end{equation}
All expressions have finite support for each
chosen input, even when a row of $q$ is infinite.

Suppose an exponent $\gamma$ of some $q_i$ lies
outside $-P$. Choose $v_0$ detecting the nonzero
coefficient at $\gamma$ on the left side of
\eqref{eq:korderrec}, by faithfulness. A contributing
term on the right uses one exponent of $p'$ and
at most two exponents from columns of $q$.
At least one of the latter, say $\gamma'$, lies
outside $-P$ since $-P$ is closed under addition.
All the other exponents have nonpositive $X$-value
and the exponent of $p'$ has value at most
$-\epsilon$. Consequently
\[
                  X(\gamma')\ge X(\gamma)+\epsilon .
\]
Repetition would give a positive $X$-value in
some column of $q$, which is impossible. As zero
is excluded by strict negativity at $Y$, every
column of $q$ is supported in $-P^+$.

\smallskip
\noindent\emph{Specialization.}
After evaluation at $L$ the graph basis of $\Gamma$
is still unitriangular with strictly negative lower
corrections in the $L$-canonical basis of the section.
Eliminate its shorter $U$-coordinates again, now
in these canonical coordinates. The resulting
vectors still have strictly negative corrections
outside $U$. The span is bar-stable since the
original $Y$-columns were bar-fixed. Thus each
resulting vector is bar-fixed by uniqueness with
prescribed $U$-coordinates. All its corrections
vanish. This identifies the image on the section
with the $L$-canonical span of $U$.

To apply the ideal test of
Theorem~\ref{th:gradeideals}, note that a specialized
$Y$-column at $i$ belongs to the $L$-canonical
span of $I_{a_i}$. On the numerical section at
$L(a_i)$ it can therefore have terms only on
$D_{a_i}$, since $L(a_z)>L(a_i)$ on $I_{a_i}'$.
For $i\in I$ these terms belong to $I$ by the
preceding paragraph. The full specialized
$Y$-basis is unitriangular, and its vectors in
each numerical weak cut span that cut by the
same support assertion and elimination. Hence
intersecting the specialized $F$ with the weak
cut amounts to keeping the corresponding indices
of $I$. This verifies the support condition in
the test even when several forms have the same
numerical value.

For clarity, the test here uses the fact that
every nonzero leading entry at $L$ has all three
indices in $I$ or all three outside $I$. This
follows from the common leading table and the
lower set property at $Y$. The
specialized $Y$-columns themselves supply the
bar-fixed triangular basis on the full algebra. The test
now proves~\eqref{eq:korderideal}. Applying it to
all principal two-sided lower sets at $Y$ proves
the preorder inclusion.
\end{proof}

\begin{corollary}[Local arrangements for two-sided cells]\label{cor:korderlocal}
Under the hypotheses of Theorem~\ref{th:korder},
take the connected components of the union of
the left and right multiplication graphs of the
common leading table. Suppose that at a generic
real point the two-sided partition is obtained
from these components by finitely many pairwise
identifications. In particular, finitely many
components suffice.

Let $K$ be a compact subset of $\mathcal C$.
There is a finite rational arrangement giving
constancy of the two-sided partition among all
ordered points of $\mathcal C$ admitting a real
first coordinate in $K$. On each real line
segment contained in the cone, the partition is
constant except possibly at finitely many points.
At the exceptional points it can only refine the
common partition on the rest of that segment.
\end{corollary}
\begin{proof}
Each component lies in a single two-sided cell
at every point by cyclic symmetry. Write $\Xi$
for the lattice on the cone. Encode a generic
order by its signs on $\Xi\setminus\{0\}$.
The space of generic orders with a first
coordinate in $K$ is compact. Indeed in the
product of $K$ and the compact space of sign
assignments the conditions of being a total
group order are closed, since violations use
finitely many signs. Compatibility of a sign
with the first coordinate $X$ imposes the
closed inequality $X(\gamma)\ge0$ for a
positive sign and its reverse for a negative
sign. The cone imposes finitely many signs.
Project this closed subset onto the sign space.

By Theorem~\ref{th:korder} all these generic
orders have the same two-sided partition.
For each of the finitely many identifications
choose two indices in the corresponding
components. At each generic order in the
compact space choose finite paths in both
directions witnessing these equivalences.
The paths persist under finitely many strict
sign tests by triangularity. Taking a finite
subcover gives a finite list of nonzero forms.

Consider an ordered point with a first coordinate
in $K$ at which none of the listed forms vanish.
Append an injective secondary order to obtain
a generic refinement. It has the same real first
coordinate and agrees on all the listed signs,
so the identifications persist at the given
point. Conversely its partition refines the
generic one by Theorem~\ref{th:korder}.
This gives equality off the listed hyperplanes.

On each listed hyperplane $H$ meeting the cone
repeat the argument in the smaller rational
subspace with the compact set $K\cap H$.
Indeed if the ordered point annihilates the
defining form then so does its first coordinate.
The leading table is unchanged. The generic
partition in this subspace refines the previous
one by Theorem~\ref{th:korder}, so still requires
only finitely many identifications. Induction
on dimension gives the arrangement after
extending the finitely many forms on each
subspace to the ambient lattice.

For a segment start in the smallest rational
linear subspace containing it. A proper rational
hyperplane there meets the segment in at most
one point. The first step of the proof gives
the last assertions.
\end{proof}

The proof of Theorem~\ref{th:korder} gives a
sufficient condition for omitting the compact
restriction. At a generic source order it
suffices, for each two-sided lower set and
each form section separately, that all the
exponents occurring in the columns of $q$ in
\eqref{eq:korderrec} are nonpositive at some
real interior point. The point may depend on
the lower set and the section. Indeed only
this bound was used in the descent by $\epsilon$.
It suffices even that the exponents outside
$-P$ form a finite set, by realizing their
strict signs at a single interior point.
If this condition holds for every generic
order also after restriction to rational
linear subspaces meeting $\mathcal C$, the
same compactness argument works on the full
space of generic orders, now using no real
coordinate. Under the finite identification
hypothesis it then gives a finite arrangement
on all of $\mathcal C$.

\subsection{Two-sided cells from one order without P15}\label{sub:oncejoint}

Assume P1 and P4 on a dense set of positive integral
directions. As in Section~\ref{sub:korder}, let
$\mathcal C$ be a relatively open rational polyhedral
cone with fixed coordinate signs and suppose that
each $\ba(w)$ is linear on $\mathcal C$. We use
\cite[Theorem~6.1]{SeriesIII} in the direction independent
of P15. Thus the leading table is constant. The forms
for the values constitute a finite list, by taking an
integral basis of directions as at the end of that proof.
Forms in this list need not stay in the same order.
A \emph{joint component} is a connected component
for the union of the left and right multiplication
graphs of the leading ring. It is always contained
in a two-sided cell by cyclic symmetry.

\begin{lemma}[Triangular bimodule maps]\label{lem:barcentral}
At a weight satisfying {\rm(T)}, take the ordinary
level algebra at value $e$, over the group ring
and in the canonical basis. Every Bruhat triangular
bimodule endomorphism $F$ commuting with bar and
having integer diagonal entries is diagonal.
It suffices to have
\[
                      F(x)y=xF(y)
\]
for the product on this level.
\end{lemma}
\begin{proof}
If a column at $x$ has an off-diagonal term, take
such an $x$ of least length. Take the largest
exponent $M$ in the off-diagonal entries of this
column. It is nonnegative by bar invariance. Choose
$z<x$ at which it occurs. Write $c_w$ for the
canonical images. In
\[
                   F(c_x)c_{z^{-1}}=c_x F(c_{z^{-1}})
\]
the second factor on the right is a multiple of
$c_{z^{-1}}$ by $\ell(z^{-1})<\ell(x)$. Thus
\[
  \sum_{u<x} F_{ux}c_u c_{z^{-1}}
        =(F_{z^{-1},z^{-1}}-F_{xx})c_xc_{z^{-1}}.
\]
The two diagonal entries are integers. Take the
coefficient at $e+M$ and apply the leading
trace. The left side gives $[v^M]F_{zx}\ne0$ by
\eqref{eq:weakorth}. On the right the trace vanishes
since $x\ne z$, a contradiction.
\end{proof}

\subsection{A test at orders with a boundary first coordinate}
\label{sub:korderp11}

Assume the hypotheses of Section~\ref{sub:korder}.
We use neither P2 nor {\rm(H4)}. On a subset $E$
of a level, join two indices by an undirected edge
if one occurs in the ordinary left or right action
on the other, retaining both endpoints in $E$.
We call the connected components of this graph the
\emph{undirected components on $E$}. In the cases
below every comparison path between indices of $E$
stays in $E$.

\begin{theorem}\label{th:korderp11}
Let $Y,L\in\mathcal C$ satisfy
$\ker Y\subseteq\ker L$.
\begin{enumerate}
\item On each fibre $D_a=\{u:a_u=a\}$ the undirected
components at $L$ refine those at $Y$. They are
therefore independent of the generic order.
\item If P11 holds at $Y$, then
$ {\le_{LR}^L}\subseteq{\le_{LR}^Y}$ and
\eqref{eq:korderideal} holds for every two-sided
lower set at $Y$.
\item Fix a generic real point $P$ of $\mathcal C$
and a two-sided cell $D$ at $P$. Then $D$ is a
single undirected component on $D$ at every generic
order $Y$ of the cone. In particular $D$ remains
one cell at $Y$ if and only if there are no strict
two-sided comparisons at $Y$ within $D$.
\end{enumerate}
\end{theorem}
\begin{proof}
By Theorem~\ref{th:gradeideals} comparable indices
of equal numerical value have the same form.
Indeed a nonzero difference nonnegative on the
cone is strictly positive at every ordered interior
point. Thus by P4 an entire comparison path at
equal value stays in one fibre. The numerical level
is the direct sum of these fibres for both ordinary
actions. The summand on $D_a$ is the quotient
for $I_a,I'_a$ in the proof of Theorem~\ref{th:korder}.
In particular its two canonical bases are related
after specialization by a bar-fixed Bruhat
unitriangular change. To see this also for
nongeneric $Y$, specialize the two common ideals
first to $Y$ and then to $L$. Each has its indicated
canonical basis at both weights, so passing to the
quotient just discards the other indices.

The projection onto an undirected component at $Y$
in this summand is a bimodule map commuting with bar.
After specialization it is triangular, with the
same integer diagonal. Extend it by zero to the
other summands of the numerical level at $L$.
This is still a bimodule map. Lemma~\ref{lem:barcentral}
shows that it is the same coordinate projection.
This proves (1).

Under P11 at $Y$, the undirected components in
each fibre are the two-sided $Y$-cells there.
Consequently for a two-sided lower set $I$ at $Y$
the specialized canonical span on $I\cap D_a$
is exactly the $L$-canonical span on that subset
in the form quotient. We recall why this suffices
even for comparisons of unequal forms. The
specialized $Y$-columns at $u$ lie in the common
ideal on $I_{a_u}$, so their terms of the same
$L$-value lie in $D_{a_u}$. The columns in any
weak numerical cut form a basis of it by triangularity.
Thus intersection of the specialized ideal on $I$
with this cut is spanned by columns on its indices
in $I$, and the image on its level is supported
on $I$ by the projection assertion. Every nonzero
leading entry stays entirely inside or entirely
outside $I$ by cyclic symmetry at $Y$ and constancy
of the table. The ideal test in the proof of
Theorem~\ref{th:gradeideals} now gives
\eqref{eq:korderideal}. Taking principal lower
sets proves (2).

For (3) take the quotient for the two lower sets
$\downarrow_P D$ and
$(\downarrow_P D)\setminus D$.
Theorem~\ref{th:korder} gives common ideals on
these sets at all ordered points. In particular
paths with endpoints in $D$ stay in $D$.
In the quotient all indices have the same
numerical value at each point, and its leading
table is the restriction to $D$. Indeed $D$ is a
union of joint components, and each such component
is closed under inversion since
$t_x^*t_x\ne0$ connects $x$ to $x^{-1}$.
Hence the proof of Lemma~\ref{lem:barcentral}
applies directly to this quotient. Its degree bound
is inherited on the retained outputs, and
\eqref{eq:weakorth} restricts to them. No splitting
of the ordinary level along $D$ is needed.
Transfer each component projection from a generic
$Y$ to $P$ on this common quotient, over the same
group ring. It must be a coordinate projection
there. As $D$ is connected at $P$, the only
nonzero one is the identity.
\end{proof}

\begin{theorem}[One test of the two-sided comparisons]\label{th:jointonce}
Suppose at one generic ordered weight of $\mathcal C$
that every two-sided comparison at equal value stays
in a joint component. Then this holds everywhere on
$\mathcal C$. The two-sided cells are precisely the
joint components. In particular P11, the two-sided
part of Theorem~\ref{th:transport} and
Theorem~\ref{th:orders} hold on this cone.
\end{theorem}
\begin{proof}
At the indicated generic order the undirected components
in each fibre are the joint components. By
Theorem~\ref{th:korderp11}(1), at every ordered point
these undirected components can only split. Yet every
joint component remains in a single cell by cyclic
symmetry and constancy of the leading table.
Comparable indices of equal value lie in one fibre by
Theorem~\ref{th:gradeideals}. This proves all assertions,
using the transport and preorder results above.
\end{proof}

\begin{corollary}[Detecting a strict comparison]\label{cor:kordersemi}
Let $E$ be a numerical level at $Y$, one form fibre,
or a generic real cell as in Theorem~\ref{th:korderp11}(3).
Write $J[E]$ for the rational leading algebra on $E$,
and $\mathcal A_Y(E)$ for the unital rational algebra
generated by all coefficients of both ordinary actions
on the indicated section, as in \cite[Section~7.6]{SeriesIII}.
Suppose $J[E]^2=J[E]$, as holds under P2 by
\cite[Corollary~4.10]{SeriesII}. A strict two-sided
comparison within $E$ gives a nonzero two-sided
ideal of square zero in $\mathcal A_Y(E)$. In particular, if
$J[E]^2=J[E]$ and $\mathcal A_Y(E)$ is semiprime at every
numerical level $E$, then P11 holds at $Y$.
\end{corollary}
\begin{proof}
A strict comparison gives an arrow from $x$ to $z$
in distinct $Y$-cells $B$ and $B'$ in $E$, so that
there is a coefficient operator $T$ with
$[t_z]T(t_x)\ne0$. No operator in $\mathcal A_Y(E)$
can send an index of $B'$ to an index of $B$.
Write $t_x$ as a sum of products $uv$ with both
factors supported on its joint component, by projecting
to that summand of $J[E]$. For one such product
$[t_z]T(uv)\ne0$. Let $L_u$ denote left leading
multiplication by $u$. These operators belong to
$\mathcal A_Y(E)$ by extraction at the level value.
The operator
\[
                       K=L_{t_{z^{-1}}}T L_u
\]
is nonzero by applying $\tau_J$ to $K(v)$ in
\eqref{eq:weakorth}. It kills the complement of
$B$ and takes values in $B'$. Consequently
$K\mathcal A_Y(E)K=0$ and the ideal it generates
has square zero. This test needs no finiteness
of the set of cells or bound on strict chains.
\end{proof}

\begin{corollary}[An arrangement from boundary tests]\label{cor:korderglobal}
Suppose that for each ordered point $Y$ of
$\mathcal C$ having no real first coordinate in
$\mathcal C$ the following condition holds.
Restrict the cone to the rational subspace
annihilating $\ker Y$. Within each generic real
two-sided cell of this restricted cone there are
no strict two-sided comparisons at $Y$. Then
under the finite identification hypothesis of
Corollary~\ref{cor:korderlocal} there is a finite
rational arrangement for the two-sided partition
on all ordered points of $\mathcal C$.
If P11 holds at all the indicated $Y$, the
conclusions of Theorem~\ref{th:korder} also hold
for every inclusion of kernels in the cone.
\end{corollary}
\begin{proof}
The final assertion follows from
Theorem~\ref{th:korderp11}(2). For the arrangement
consider any rational linear subspace meeting
$\mathcal C$. Every generic order in the restricted
cone has the generic real partition there. Indeed,
if it admits a real first coordinate in $\mathcal C$,
that coordinate belongs to the subspace and one
uses Theorem~\ref{th:korder} in both directions.
Otherwise apply Theorem~\ref{th:korderp11}(3)
and the assumed test. The partition at every
point of this restricted cone refines that generic
partition by Theorem~\ref{th:korder} from the
generic real point. Thus the finite identifications
suffice on every restriction, with possibly fewer
pairs needed. More precisely, only the original
finitely many joint components involved in
nontrivial identifications need to be considered.

Now repeat the proof of Corollary~\ref{cor:korderlocal}
using the compact space of all generic orders,
defined by the closed group order conditions and
finitely many strict signs in the sign space.
The same finite subcover gives equality to the
generic partition outside finitely many rational
hyperplanes. The argument applies on each of
these hyperplanes by the preceding paragraph,
giving the result by induction on dimension.
\end{proof}

\subsection{A test using finite parabolic subgroups}
\label{sub:korderprobe}

Continue under the hypotheses of Section~\ref{sub:korder}.
For a fibre $D=D_a$ write $J[D]$ for the rational
algebra of its common leading table $m$, with basis
$t_u$, $u\in D$. We use the monoid $P$ and the
basis $b_u$ on this section from the proof of
Theorem~\ref{th:korder}. Thus the product $p$ scaled
by $v^{-a}$ is defined over
$R=\Q[-P]$ and has constant term $m$. In this ring
constant term is a homomorphism, since $P$ is pointed.
For each spherical $F\subseteq S$ the span on
$D\cap W_F$ is a subalgebra for both products.
Indeed the ordinary canonical multiplication stays
in the parabolic subalgebra, and all the triangular
changes and eliminations keep indices in $W_F$.
This argument uses no formula for the values in
a parabolic subgroup.

\begin{theorem}\label{th:korderprobe}
Suppose that for each $D$ the two-sided ideal of
$J[D]$ generated by
\begin{equation}\label{eq:korderprobes}
         \{t_z:F\subseteq S,\ W_F\text{ finite},\ z\in D\cap W_F\}
\end{equation}
has zero left annihilator in $J[D]$. Then the
conclusions of Theorem~\ref{th:korder} hold for
every inclusion of kernels on $\mathcal C$.
The test may be applied separately on the joint
components. One may omit any fibre which consists
of just one joint component. No hypothesis on a
real first coordinate, P2, P11 or {\rm(H4)} is
required.
\end{theorem}
\begin{proof}
Consider first a generic order $Y$. Use $U,V$,
$\Gamma$ and the graph columns $b_i+q_i$ of the
proof of Theorem~\ref{th:korder}, for a two-sided
lower set $I$ at $Y$. Work over rational coefficients.
We claim that for each spherical $F$ there is an
element $h_F$ over $R$ on $D\cap W_F$ with
\begin{equation}\label{eq:korderann}
 p(\Gamma,h_F)=0,\qquad
 [v^0]h_F=\text{the unit of }J[V\cap W_F],
\end{equation}
where the zero algebra has unit zero. Here $J[E]$
for a subset $E$ means the leading algebra on $E$
whenever that subset gives a subalgebra.

Put $E=D\cap W_F$ and let $\Gamma_F$ be the
intersection of $\Gamma$ with the span on $E$.
By triangularity $\Gamma_F$ has graph basis
$b_i+q_i$ for $i\in U\cap E$ with all tails in
$V\cap E$. In particular the coefficients of these
finitely many columns belong to $R$. Indeed if
some exponent outside $-P$ occurred, choose the
largest one for $Y$ in these columns. Apply
\eqref{eq:korderrec} with a detecting vector in
$V\cap E$, using \eqref{eq:weakorth} within this
subalgebra. Each term of $p'$ has strictly negative
$Y$-degree and every exponent in the graph tails
has strictly negative $Y$-degree. Thus the equation
requires a strictly larger exponent outside $-P$
in the same finite list. All indices stay in $E$.

The graph basis defines an ideal over $R$ in the
algebra on $E$, by taking its $U$-coordinates in
products. Their constant term algebras are
$J[U\cap E]$ and $J[E]$, respectively. Also
$J[E]=J[U\cap E]\oplus J[V\cap E]$ with zero
mutual products. These finite-dimensional algebras
have units. In fact they are closed under $*$ and
inherit \eqref{eq:weakorth}. For a basis $u_j$
the element $\sum_j u_j^*u_j$ has injective left
multiplication by positivity and faithfulness.
The matrix of that multiplication is invertible,
so the identity matrix is a linear combination of
its positive powers. This gives a left identity
and inversion gives a right one.

Localize $R$ at the ideal of zero constant term.
Each of the two finite free algebras over $R$
just constructed then has a unit. Lift its residual
unit arbitrarily. Left and right multiplication by
this lift have determinant of constant term one,
so are invertible, which gives both identities.
The difference of the unit of the whole algebra on
$E$ and the unit of its graph ideal is an idempotent
with constant term the unit on $V\cap E$. Clear
denominators by a scalar $\lambda\in R$ with
constant term one, and call the result $h_F$.
Thus $p(h_F,h_F)=\lambda h_F$.

Right multiplication by $h_F$ on $\Gamma$ strictly
lowers the $Y$-degree of every nonzero vector it
does not kill. Indeed the leading coefficient of
a vector in $\Gamma$ belongs to the $U$-span and
the leading action on it is zero. A nonzero vector
in the image would be an eigenvector of eigenvalue
$\lambda$, of degree zero. This proves
\eqref{eq:korderann} on the entire ideal, even
when the ambient section is infinite.

Use the elements $h_F$ to generate a two-sided
ideal in the section over $R$. By associativity
it is annihilated on the left by $\Gamma$. Its
constant terms contain the ideal of $J[V]$
generated by the parabolic elements on $V$, since
the units in~\eqref{eq:korderann} multiply those
elements identically. The latter ideal has zero
left annihilator in $J[V]$ by the hypothesis and
the direct sum on $U,V$.

If a column $q_i$ has an exponent outside $-P$,
take the largest such exponent $\gamma$ in this
one column for $Y$, and let $u\ne0$ be its coefficient
vector. Choose a vector $h$ in the ideal just
constructed such that $m(u,[v^0]h)\ne0$.
In the zero product $p(b_i+q_i,h)$ the term at
$\gamma$ is exactly this nonzero vector. Indeed
all exponents from the product law and from $h$
belong to $-P$, and any strictly negative one
would require a larger bad exponent in $q_i$.
This contradiction proves the support assertion
for the whole graph. On a fibre with one joint
component the graph tails are zero from the start.

For arbitrary $Y$ use the same sections and the
image of $P$ in the exponent lattice of $Y$.
Every nonzero element of $P$ stays strictly
positive both at $Y$ and at $L$, so this image
is pointed and constant terms are unchanged.
All arguments apply directly on each original
fibre without merging fibres of the same numerical
value. In particular each nonzero exponent in the
graph tails stays strictly negative at $L$.
Now the specialization and ideal test at the end
of the proof of Theorem~\ref{th:korder} apply.
The graph coefficients themselves were integral,
so the assertion on ideals is integral.
\end{proof}

The assumption in Theorem~\ref{th:korderprobe} holds
in particular if every $t_u$ is a sum of products
each containing a factor from~\eqref{eq:korderprobes}.
More generally it suffices for a particular lower
set to test only the components outside it, and
only on fibres it meets. In the proof one may
use any further elements over $R$ satisfying
$p(h,h)=\lambda h$ with $\lambda$ of nonzero
constant term and $[v^0]h$ supported outside the
lower set. Their constant terms may be adjoined to
the generating list on that complement.

\par\smallskip\noindent\emph{A fibre without an identity.}
Let $U=\langle s,t,r\mid s^2=t^2=r^2=1,\ st=ts\rangle$
and take $W=U\times U\times A_1$. Give all six generators
of the first two factors weight $a$ and the last generator
weight $c$, with $a,c>0$ as independent coordinates.
For instance take $Y(a)=(0,1)$ and $Y(c)=(1,0)$
in lexicographic $\Z^2$, and put $L(a)=L(c)=1$.
Then $\ker Y=0\subsetneq\ker L$ on the lattice of the cone.
This is not a weak specialization, since $c-2a$ is positive
at $Y$ and negative at $L$. The first real coordinate of
$Y$ is on the boundary. The right-angled
case of \cite[Proposition~2.2]{SeriesII} gives the
integral input, using \cite[Theorems~9.5--9.6 and Appendix~B]{XieComplete}. In $U$
the levels are $0,a,2a$.
On the first one $t_1$ suffices. On the second, any
index $y$ has a right descent $j$, and
$C_y C_j=(v^a+v^{-a})C_y$ gives $t_y t_j=t_y$.
On the last, $t_{st}$ generates the entire level as a
two-sided ideal by \cite[Theorem~5.14]{SeriesII}.

The canonical bases factor, so the leading ring of the
fibre of $ka+lc$ is the direct sum of the tensor products
for levels $(ia,ja,lc)$ with $i+j=k$, $0\le i,j\le2$
and $l\in\{0,1\}$. Each summand has local units.
These allow us to write a product containing a given
generator $p$ as $x p x'$ even when an outer factor was
absent. Tensoring such expressions shows that products
of the indicated parabolic generators, one from each
factor, generate every summand. They belong to finite
standard parabolics of $W$. Thus the ideal in
Theorem~\ref{th:korderprobe} is the whole fibre and
has zero left annihilator.

Even when $c=a$ numerically, we distinguish the fibres
of different linear forms. For example, the fibre of the form
$2a$ has at least three
joint components, from $(2a,0,0)$, $(a,a,0)$ and
$(0,2a,0)$. The first summand has no identity.
As in Example~\ref{ex:infcolumns}, the words $(sr)^n st$, $n\ge0$, are distinct shortest
prefixes of right cells of value $2a$, since no proper
prefix has a commuting pair as a factor. This follows from the
normal form in $(C_2\times C_2)*C_2$ and the prefix description
in \cite[Theorem~5.16]{SeriesII}. Hence inversion
gives infinitely many left cells. By leading support a
finite sum of basis elements can act on the right
nontrivially only on finitely many left cells.
\subsection{Ordering the columns by their distinguished elements}
\label{sub:columnorder}

Assume P1 and P4 on a dense set of positive integral directions.
Let $\mathcal C$ be a relatively open rational polyhedral cone
with fixed coordinate signs on which all values $\ba(w)$ are linear,
as in Section~\ref{sub:oncejoint}. In particular {\rm(T)} holds.
Suppose at one weight that each left cell contains
at most one distinguished element. Each column $D$
of the leading ring contains such an element, by
\eqref{eq:weakorth} on $t_x^*t_x$ for $x\in D$
and leading support. Thus the columns are the left
cells and each has a unique distinguished element
$d_D$. Moreover, $d_D^{-1}$ is in the same column
since $d_D$ occurs in a corner, so $d_D^{-1}=d_D$.
Lemma~\ref{lem:finitetrace} gives the selector
$f_D=n_{d_D}t_{d_D}$. Since $n_{d_D}t_{d_D}^2=t_{d_D}$
and the structure constants are integral, $n_{d_D}=\pm1$.
In particular P2 and P13 hold. If P9 also holds,
inversion gives the corresponding right assertion.
P4 then shows that every two-sided comparison
at equal value stays in a joint component.

We will use this at one generic order of $\mathcal C$.
Linearity on the cone fixes all leading products and leading
traces by the implication in
\cite[Theorem~6.1 and Proposition~6.5]{SeriesIII}
that does not require P15. In particular the columns, $d_D$
and $f_D$ are common data.

Fix a joint component $E$ and use $J[E]$ for its
leading algebra. A set $I$ of indices in $E$ will
be called initial if it is a union of columns and
\begin{equation}\label{eq:initial}
 D\subseteq I,\quad D'\subseteq E,\quad d_{D'}\le d_D
                  \quad\Longrightarrow\quad D'\subseteq I ,
\end{equation}
where $D,D'$ are columns and $\le$ is Bruhat order.

\begin{lemma}[Intertwiners between columns]\label{lem:flagrigid}
Let $I$ be initial. Every strictly Bruhat triangular
map $F$ from the span of $I$ to the span of $E\setminus I$
commuting with the left regular action of $J[E]$
is zero. This holds after extension to any commutative
$\Q$-algebra.
\end{lemma}
\begin{proof}
Work over $\Q$ first. For $D\subseteq I$ and
$D'\subseteq E\setminus I$ take $u=p_{D'}F(f_D)$.
It is supported at indices $z<d_D$ in $D'$ and
$f_Du=u$. Thus $u^*$ belongs to the column $D$.
By left linearity and the selector identities,
\[
                 p_{D'}F(u^*)=u^*u .
\]
Every index here is strictly below $d_D$. But if
$u\ne0$, the trace of $u^*u$ is positive and its
only possible contributing index is $d_{D'}$.
This contradicts~\eqref{eq:initial}. Hence $F(f_D)=0$
and $F(t_x)=t_x F(f_D)=0$ for $x\in D$. The equations
for $F$ are rational linear. Applying arbitrary
rational linear functionals to the entries proves
the scalar extension assertion.
\end{proof}

\begin{example}\label{ex:flagmatrix}
For $S_4$ use the adjacent transpositions $1,2,3$
and a common positive weight. The shape $(2,2)$
gives the following matrix of indices, by row insertion
and \cite[Corollary~5.6 and Theorem~5.10]{GeckMurphy}.
\[
                       \begin{pmatrix}
                         13 & 132\\
                         213& 2132
                       \end{pmatrix}
\]
The distinguished indices satisfy $13<2132$. Right
multiplication by $t_{213}$ takes the second column
to the first, up to signs, and vanishes on the first.
It is strictly Bruhat triangular. This explains why
the initial condition in Lemma~\ref{lem:flagrigid}
is imposed in just one direction.
\end{example}

\begin{theorem}[A test using P9 and distinguished elements]\label{th:columns}
Assume the density and cone hypotheses of
Section~\ref{sub:columnorder}. Suppose that at a single generic order
$P=(P_0,\eta)$, with $P_0$ a real point of
$\mathcal C$, P9 holds and each left cell contains
at most one distinguished element. A generic real
point alone is allowed. Then on $\mathcal C$ the
following assertions hold.
\begin{enumerate}
\item All three partitions are constant and are
given by the leading multiplication graphs. P11
and P13 hold throughout. If $y\le_L^L x$ at
equal value, then $d_{D_y}\le d_{D_x}$, where
$D_x,D_y$ are the columns containing $x,y$.
The right-hand version follows by inversion.
\item The transport and composition assertions of
Theorem~\ref{th:transport} hold for each side.
In particular the one-sided maps between generic
orders, given by the corresponding diagonal blocks
of the transition, are path independent. This
conclusion applies under the full integral hypothesis.
\item For an individual column $D$, suppose
$\operatorname{ev}_L C_{d_D}^P=C_{d_D}^L$ for all
$L\in\mathcal C$. Then every left comparison from
$D$ at equal value stays in $D$, at every $L$.
Inside the two-sided module its coordinate span
is the evaluation of that at $P$.
\end{enumerate}
These conclusions require no assumption of P15.
\end{theorem}
\begin{proof}
Theorem~\ref{th:jointonce} applies. For a fixed joint
component $E$ take the weak two-sided lower set of
$E$ at $P$ modulo its strict lower set, in the sense
of taking the quotient of their canonical spans.
By Theorem~\ref{th:orders} this gives a common
algebra over $A$ for the two-sided modules at
every point of $\mathcal C$. For $x\in E$ write
$a_x$ for the image of the reduced representative
\eqref{eq:reducedrel} on the weak set. After any
evaluation the expansion of $a_x$ in the canonical
basis is unitriangular with strictly negative
off-diagonal exponents. Indeed the reduced
representative is unique in the ideal with the
prescribed standard coordinates. Elimination
therefore gives the representative for the same
set in the evaluated ideal.

Let $\lambda\in\Xi$ be the common form on $E$.
In these coordinates put $p=v^{-\lambda}$ times
the product and denote the leading product by $m$.
As in \cite[Section~7.3]{SeriesIII}, $p-m$ has
only exponents strictly negative throughout the
cone, by testing at every generic real order.
We work over $\Q[\Xi]$ for the coefficient argument.

\smallskip
\noindent\emph{A graph representing a left ideal.}
Take an initial $I\subseteq E$. At $P$ the span
of its canonical vectors is stable under the
ordinary left action by P9 and under bar. In
$a$-coordinates, eliminate the other entries in
$I$ to write this span as
\[
                 x+Fx\qquad (x\text{ supported on }I).
\]
Here $F$ is strictly Bruhat triangular, has outputs
in $E\setminus I$ and has only strictly negative
exponents at $P$. With $J=E\setminus I$ and
coordinate projections $\pi_I,\pi_J$ one has
\begin{equation}\label{eq:leftgraph}
 \pi_J p(y,x+Fx)= F\pi_I p(y,x+Fx)
                        \qquad(y\text{ supported on }E).
\end{equation}
This follows from invariance under left multiplication.
The identity holds over the group ring since $P$ is
generic. We have also retained invariance under every
ordinary left action over this ring.

\smallskip
\noindent\emph{Bounding the exponents.}
We show that every exponent of $F$ is strictly
negative throughout $\mathcal C$. If $\Xi=0$ there
is nothing to show. Choose $\delta>0$ as in the proof of
\cite[Theorem~7.1]{SeriesIII}, so every exponent
strictly negative on the cone has $P_0$-degree
at most $-\delta$. Work first with the ring of
nonpositive $P_0$-degrees modulo those at most
$-\delta$. Equation~\eqref{eq:leftgraph} reduces
to
\[
                     m(y,Fx)=F m(y,x)
\]
because $m$ preserves both sets of columns.
Lemma~\ref{lem:flagrigid} gives $F=0$ in this
quotient. Now use successive bands
$(-(n+1)\delta,-n\delta]$, $n\ge1$. If $\gamma$
in this band is not strictly negative on the
cone, taking its coefficient in~\eqref{eq:leftgraph}
gives the same intertwining identity for
$[v^\gamma]F$. Indeed any term using $p-m$
alone is excluded, as is a sum of at least two
negative exponents, all in the earlier bands and
thus strictly negative on the cone. Apply the
lemma again. This argument is coefficientwise
at each input, with no bound on the size of $E$.

\smallskip
\noindent\emph{Evaluating the ideal.}
At $L$ the graph remains bar stable and invariant
under the left action. In canonical coordinates
eliminate again on $I$. The corrections are strictly
negative by the preceding assertion and the property
of $a_x$. They are also bar invariant by uniqueness
of the vectors with their prescribed coordinates
on $I$. They vanish. Thus the coordinate span on
$I$ in every canonical basis is the same evaluated
submodule. The equal-value comparison in (1) now
follows by using all initial sets. Indeed a comparison
at equal value stays in $E$ by P11. In both directions
it forces equality of the distinguished indices,
hence of the columns. The reverse containment of
each leading column in an ordinary left cell follows
from cyclic symmetry. This proves (1).

For a given $D$ take the two initial sets defined
by $d_{D'}\le d_D$ and $d_{D'}<d_D$. The quotient
is the left cell module of $D$ at every weight,
over the indicated parameter ring. Both submodules
are defined in the common two-sided module. Thus
the maps are exactly the $D$-blocks, and their
composition law follows by taking the same quotient
for each order. They are integral, since evaluation
and the elimination on $I$ use integral unitriangular
matrices. The rational argument only established
vanishing of coefficients. Invert the indices for
the right version. Under the full integral hypothesis
the required properties at a generic real $P$
follow from \cite[Theorem~3.1]{SeriesII}.

Finally take $I=D$ under the hypothesis of (3).
The same graph argument applies with one additional
equation in place of the initial condition. In the
$a$-basis let $b$ be the image of $C_{d_D}^P$.
Its terms other than the diagonal term have
exponents strictly negative on the whole cone,
by the hypothesis and triangularity at each generic
real order. Since $b$ is in the graph we have
\[
                           F\pi_I b=\pi_J b .
\]
In the first quotient this gives $F(t_{d_D})=0$,
identifying coordinate vectors with the corresponding
leading basis vectors. In every subsequent band it
gives $([v^\gamma]F)(t_{d_D})=0$ for an offending
exponent. The intertwining identity forces vanishing
on the entire column since $t_x=t_x f_D$ for
$x\in D$. Evaluation as before proves (3).
\end{proof}

\begin{corollary}[Constancy without P15]\label{cor:nop15}
Assume P1 and P4 on a dense set of positive integral
directions. Assume also P9 and at most one distinguished
element per left cell on a dense set of positive
integral directions, possibly different.
The arrangement of \cite[Corollary~5.7]{SeriesIII} has
constant cell partitions on the open chambers.
On any open chamber with constant two-sided partition,
all three partitions are constant and the cell modules
admit the transport of Theorem~\ref{th:columns}.

If P9 and the stated uniqueness hold at all
nonnegative integral weights, then A{\rm(a)} holds
on all facets of that arrangement. In this case
the equivalence of the three conditions in
\cite[Theorem~6.1]{SeriesIII} and the transport of
Theorem~\ref{th:columns} hold on every relatively
open rational polyhedral cone with fixed coordinate
signs on which the two-sided partition is constant.
\end{corollary}
\begin{proof}
We explain why the extra inputs pass to generic
orders. Under {\rm(T)}, at an order with the
two properties, each $w$ has a unique detecting
index $d(w)$ in \cite[Lemma~4.2]{SeriesII} for
$t_w^*t_w$. This follows from leading support and
\eqref{eq:weakorth}. Every distinguished $z$
has $d(z)=z$. Also, every left arrow at equal
value preserves $d(w)$ by P9. Each of these
three tests at fixed indices uses finitely many
signs. In the first test the whole possible support
lies in the finite support bound for $C_{w^{-1}}C_w$.
Thus the tests hold at every injective weight,
as in \cite[Theorem~4.7]{SeriesII}. Conversely they give
the required uniqueness and P9. Indeed $d(w)$
is in the left cell of $w$ by leading support.
Two indices linked by a comparison at equal value
have the same detector, by P4 along the path.
A distinguished index in a given left cell must
therefore be that common detector. With the
assumption at all nonnegative integral weights
the same finite tests give these conclusions at
all ordered weights by Lemma~\ref{lem:sign}.

At the second dense set we have {\rm(T)} by
\cite[Theorem~4.7]{SeriesII}. Each component of the leading
left graph is contained in a left cell, by P4 and P9.
Thus its corner has trace support of size at most one.
Lemma~\ref{lem:finitetrace} gives both inputs in
the weaker version of \cite[Theorem~3.2]{SeriesIII}.
\cite[Corollary~5.7]{SeriesIII} gives linearity on the stated
arrangement. On any other cone of two-sided constancy
use \cite[Theorem~6.1]{SeriesIII} for linearity.
Apply Theorem~\ref{th:columns}
on each chamber or, under the stronger assumption,
on each facet or cone in question. Sign changes
give the remaining orthants.
\end{proof}

\begin{example}\label{ex:orderonly}
In type $B_3$, let the two adjacent generators on the simple bond have weight $a$ and
the remaining generator weight $b$.
For $b>2a>0$ the shapes $((1),(2))$ and
$(\varnothing,(1,1,1))$ give respectively $2b+2a$ and $3b-3a$
by \cite[Theorem~1.2]{GIAsym}.
The two values coincide at $b=5a$, where both equal $12a$.
The asymptotic cell description in \cite{BI,BonnafeAsym} and
\cite[Corollary~7.12]{GeckRelative} supply the hypotheses for
the column comparison on the entire cone $b>2a>0$.
Here one can use the argument locally on the asymptotic cone.
By \cite[Corollary~7.12]{GeckRelative} P1--P14 hold there, so
both opposite refinements on each segment satisfy {\rm(T)}.
Alternatively the integral degree hypotheses for all of type $B$
follow from \cite[Theorem~4.1]{TangP}. The different slopes $2$ and
$3$ reverse the order of the two values while the two columns
remain separate.
\end{example}

\subsection{Two Bruhat intervals for a change of column}
\label{sub:twointerval}

One can bound the extra signs needed for the one-sided
problem without determining any canonical basis vectors.
For $z\le x$ define a finite subset of $\Lambda$
in the simple class coordinates by
\[
 \mathcal B(z,x)=
 \left\{\beta:
 \begin{array}{l}
 |\beta_i|\le m_i(x)-m_i(z),\\
 \beta_i\equiv m_i(x)-m_i(z)\pmod 2
 \end{array}\ \text{for every }i\right\}.
\]
For a relatively open rational cone $\mathcal C$ use
$\pi:\Lambda\to\Xi=\Lambda_{\mathcal C}$ for the quotient.
An exponent of $p_{z,x}$ at a generic order of $\Xi$
belongs to $\pi\mathcal B(z,x)$. This is the version
of~\eqref{eq:geckbox} with parity and relations among
the variables. Here is a direct verification of these
two details. Take $x=s\cdot y$ and start from $C_s C_y$.
On standard indices a move either uses one occurrence
of the class of $s$ or leaves two extra occurrences
in the bound. A stationary term adds one signed
occurrence. At zero weight $C_s=T_s$ and there is
only a move. This proves the bound before triangular
elimination. Reflection of an exponent in completing
its bar polynomial preserves the bound, as does addition
along a Bruhat chain. Thus elimination gives the
assertion by induction, also for the inverse transition.
Signs of the simple weights may first be reversed.
In particular at entries $(z,x)$ the same bound holds
for products and unitriangular inverses of such matrices,
including restrictions to arbitrary principal subsets.

\begin{theorem}[Two intervals]\label{th:twointerval}
Use the assumptions of Theorem~\ref{th:columns} and take
a joint component $E$. Let $I\subseteq E$ be any union
of columns. For columns $D\subseteq I$, $D'\subseteq
E\setminus I$, set $d=d_D$, $d'=d_{D'}$. Use all indices
$z$ satisfying
\begin{equation}\label{eq:intermediate}
             z\in D',\qquad z^{-1}\in D,\qquad
                         d'<z<d .
\end{equation}
Suppose none of the nonzero forms in
\begin{equation}\label{eq:twobox}
            \pi\mathcal B(z,d)\ \cap\ \pi\mathcal B(d',z)
\end{equation}
changes sign on $\mathcal C$, for any of these choices.
Then inside the two-sided module the canonical span
of $I$ is the evaluation of the same left submodule
throughout $\mathcal C$. Thus no left comparison from
$I$ can reach $E\setminus I$.

It suffices to fix the signs of the integral forms
$\beta$ with
\begin{equation}\label{eq:halfbound}
   0<\|\beta\|_1\le
       \left\lfloor\frac{\ell(d)-\ell(d')}{2}\right\rfloor
\end{equation}
for the indicated pairs. In full dimension the sharper
coordinate bounds $2|\beta_i|\le m_i(d)-m_i(d')$ apply.
\end{theorem}

\begin{proof}
Use the generic order $P$ and the graph $F$ of
\eqref{eq:leftgraph}, now for the given $I$.
The left ideal exists at $P$ by P9. In the
$a$-coordinates there, every exponent of $F_{zx}$
lies in $\pi\mathcal B(z,x)$. Indeed the reduced
representatives are obtained by unitriangular
inversion on the weak lower set, followed by passage
to the section. The change back to $a$-coordinates
and elimination on $I$ use only the operations just
considered.

If a coefficient exponent is not strictly negative
throughout the cone, use the first band in the proof
of Theorem~\ref{th:columns} containing such an exponent
$\gamma$. In particular $\gamma$ is nonzero since
all terms are negative at $P$. As in that proof
$H=[v^\gamma]F$ is a nonzero strictly triangular map
commuting with the leading left action. Choose $D,D'$
for which $u=p_{D'}H(f_D)\ne0$, where $p_{D'}$ projects
to the indicated column. This is possible by the
selector identities. Write $u=\sum_z u_z t_z$.
As in Lemma~\ref{lem:flagrigid}, $f_Du=u$ and
\[
              p_{D'}H(u^*)=u^*u .
\]
The trace of the right side is $\sum_z u_z^2>0$.
Only $d'$ contributes on the left. Hence for at least
one $z$ both $H_{z,d}$ and $H_{d',z^{-1}}$ are nonzero.
The selector identity places $z^{-1}$ in $D$.
Strict triangularity and inversion give
\eqref{eq:intermediate}. Since $m_i(z)=m_i(z^{-1})$,
the two entries place $\gamma$ in~\eqref{eq:twobox}.
It is negative at $P$ and hence strictly negative on
the cone by the sign hypothesis and relative openness.
This is a contradiction.

The evaluation and bar argument of
Theorem~\ref{th:columns} now identifies the canonical
span at every weight. A descending left path with
endpoints in $E$ stays in $E$. Finally $\gamma$ has
two lifts, of respective norms at most
$\ell(d)-\ell(z)$ and $\ell(z)-\ell(d')$. Use the
shorter one for~\eqref{eq:halfbound}. In full dimension
the lifts are identical, so one can add the component
bounds as well.
\end{proof}

\subsection{Finite arrangements for preorders}\label{sub:finitepre}

Say that an arrangement controls a preorder if the whole
relation on $W\times W$ is constant on each facet. This
includes the comparisons between distinct cells. Theorem~\ref{th:orders}
already describes which direction such a comparison can
change as the kernel grows while the partition stays fixed.

\begin{theorem}\label{th:finitepre}
Assume P1 and P4 on a dense set of positive integral
directions.
\begin{enumerate}
\item For this assertion assume P11 at all ordered
weights and A{\rm(a)} for the two-sided partition.
For each fixed $x,y\in W$ the truth of
$x\le_{LR} y$ is given by finitely many rational linear
signs. If there are finitely many two-sided cells at
each integral weight, a single finite arrangement
controls the two-sided preorder.
\item For this assertion assume P9 and at most one
distinguished element per left cell at all nonnegative
integral weights. At a given weight consider all the
triples~\eqref{eq:intermediate} for distinct columns
in the same two-sided cell. Suppose the differences
$\ell(d)-\ell(d')$ are bounded at each integral weight,
with a bound allowed to depend on the weight. Then
for each fixed pair all three preorders are given by
finitely many rational linear signs.
\item Under the P9 and uniqueness assumptions in {\rm(2)},
if there are finitely many left cells at each integral
weight, a single finite arrangement controls all three
preorders. The two extra assumptions of {\rm(1)}
are automatic in {\rm(2)} and {\rm(3)}.
\end{enumerate}
In each finite-cell conclusion there is a common word
ball meeting every cell on the indicated sides in which
all comparisons between its representatives can be
witnessed by paths in a possibly larger fixed ball.
\end{theorem}
\begin{proof}
We first explain the passage from a generic comparison
to finitely many signs. Consider a relatively open cone
with fixed partition. Suppose for all generic orders the
preorder is the same and at every weight of the cone
it is contained in this generic preorder. Fix a pair
of indices. A comparison false generically is false
throughout. For a generically true one, consider all
finite paths of simple multiplication steps between the
indices on the chosen side. Each individual path is
recognized by finitely many signs by Lemma~\ref{lem:sign}.
Finitely many paths suffice on the generic orders.
Indeed otherwise, for each $n$ choose a generic order
with no such path in the ball of radius $n$. The diagonal
argument of \cite[Theorem~5.1]{SeriesIII} gives a limiting order
on $\Lambda_{\mathcal C}$. It is still generic since every
nonzero form has eventually constant nonzero sign.
A path at the limit persists along the subsequence,
a contradiction.

Remove the proper hyperplanes used in these path tests.
At each remaining point all the tests can be matched by
a generic order, so the comparison holds with a path in
the same ball. Treat the pieces on the removed hyperplanes
by induction on relative dimension, provided the generic
comparison argument applies on these smaller cones too.
This also bounds the lengths of indices needed in the
paths for all true comparisons of the fixed pair.
Theorem~\ref{th:orders} supplies precisely this argument
for the two-sided relation. In the finite-cell case take
one representative per cell on each of the original
finitely many facets. Their union is finite by integral
realization of each facet. Apply the argument to every
pair of representatives. This proves (1).

For (2) and (3) we have P9 and uniqueness at all
ordered weights by the proof of Corollary~\ref{cor:nop15},
hence P11. First take a finite arrangement fixing
the ordered levels, forms and partitions, by that
corollary and \cite[Corollary~5.7]{SeriesIII}.
On each facet the distinguished indices are fixed by
\cite[Equation~(7.3)]{SeriesIII}. Thus the bound in (2) holds
uniformly there by integral realization. In (3) such
a bound follows from finiteness. Add all the finitely
many signs of~\eqref{eq:halfbound}. Each new cone,
and every relatively open rational subcone of it,
still satisfies the hypotheses of
Theorem~\ref{th:twointerval}, even though its lattice
may be a further quotient.

Apply that theorem to the individual columns using
a generic real point in this cone. In every two-sided
module all column spans agree under evaluation from
this point. This works also between any generic $P$
and any $L$ there, by inverting the comparison at
$P$ before evaluating at $L$. For use on an entire level, its summands
on different two-sided cells are preserved under
the same comparisons by Lemma~\ref{lem:barcentral},
applied to each projection as in the proof
of Theorem~\ref{th:korderp11}(1). On a summand the
matrix is precisely the two-sided transition block.
Use inversion for the rows.

It follows that every left lower set at $P$ is left lower
at $L$ and its evaluated ideal is the corresponding
canonical span. In fact intersect with the weak cuts,
pass to the levels just considered and apply
Lemma~\ref{lem:idealtest}, as in Theorem~\ref{th:orders}.
This gives generic equality and the required inclusion
on each cone. The finite-path argument now proves (2)
and (3), including the ball assertion. For any prescribed finite
ball of representatives one can use all its pairs in
that argument.
\end{proof}

\begin{example}\label{ex:predih}
Let $W$ be infinite dihedral and $0<a=L(s)<b=L(t)$.
Write $D_t$ for words ending in $t$, and $D_s$ for
words ending in $s$ that contain $t$. These are the
two left cells at value $b$. The descending left
comparisons are generated on the four cells by
\[
     \{1\}\longrightarrow\{s\}\longrightarrow D_s,
          \qquad \{1\}\longrightarrow D_t .
\]
The arrows come from length-additive products.
The two cells at $b$ cannot be compared, and a
comparison from $\{s\}$ to $D_t$ would violate
preservation of a right descent along a descending left
step. Indeed $hC_s=(v^a+v^{-a})h$ holds on the span
of words with that right descent, and this span is
exactly the eigenspace by the simple multiplication
formula \cite[\S6]{LusztigBook}. Thus radius two works
for the representatives $1,s,t,ts$ and these paths.
\end{example}

\section{Incident faces and integral filtrations}\label{sec:incidence}
\subsection{Identifying the cells on the wall}\label{sub:satpre}

Suppose $Y\to X$ and $Z\to X$ are weak specializations
and assume the integral hypothesis on all zero sets. When
$\ker Y\subseteq\ker Z$ on $\Lambda$, the map $A_Y\to A_Z$
is induced by $\Lambda/\ker Y\to\Lambda/\ker Z$. The map of
exponent groups need not preserve the orders.
On the set of two-sided $X$-cells define $\preceq_{Y|X}$
to be the reflexive transitive closure of the pairs
$(E,E')$ with $y\le_{LR}^Y y'$ for some $y\in E$,
$y'\in E'$. Thus a path can change representatives in
an $X$-cell without cost. The two-sided $X$-preorder
on this set is denoted by $\preceq_{X|X}$.
For comparison, \cite[Theorem~1.1(2)]{ZOrder} gives
an equality using the two adjacent orders on character
labels at a positive type $B$ wall. Here we work with
group elements and can use a single refinement, in
arbitrary finite rank.

\begin{theorem}[Preorders on the cells of the coarser weight]\label{th:satpre}
If $\ker Y\subseteq\ker Z$ on $\Lambda$, then
\begin{equation}\label{eq:satpre}
            {\preceq_{X|X}}\ \subseteq\
            {\preceq_{Z|X}}\ \subseteq\
            {\preceq_{Y|X}} .
\end{equation}
In fact, every two-sided $Y$-lower set $I$ which is a
union of two-sided $X$-cells satisfies
\[
             A_Z\otimes_{A_Y}\HH_Y[I]=\HH_Z[I].
\]
In particular the relation on the $X$-cells is the
same for all refinements injective on $\Lambda$.
\end{theorem}
\begin{proof}
It is enough to prove the equality of ideals, as the
lower sets of the displayed preorders correspond to
unions of $X$-cells. We first treat the case of equal
kernels. Use the common lattice
$\Lambda'=\Lambda/\ker Y$ and fix a primary level
$V=\{\ba_X=e\}$. Use $B,R,\circ$ from
Section~\ref{sub:primaryalgebra} for the two orders
on this lattice. They need not be opposite.
With $I_e=I\cap V$, put $S=R_Y(I_e)$, the $B$-span
on $I_e$. The image of $S$ at augmentation is exactly
the coordinate span of $I_e$ in $J_X[e]$, by the
first argument of \cite[Lemma~6.3]{SeriesIII}.
This uses just that $I_e$ is a union of two-sided
$X$-cells.

Take a two-sided $Z$-cell $D$ in $V$ outside $I$.
By \cite[Theorem~4.3]{SeriesIII} it is contained in a single
two-sided $X$-cell $E$ disjoint from $I$. Let $T,T'$
be the $Z$-spans in $R$ of the weak and strict two-sided
lower sets of $D$ restricted to $V$. We claim
\begin{equation}\label{eq:satjet}
                        S\cap T\subseteq T'.
\end{equation}
All three spans are two-sided ideals for $\circ$ and
direct summands as modules. In $J_X[e]$ the projection
$p_E$ onto $E$ preserves the images of $T,T'$. On
any finite list of vectors it is left multiplication
by a finite sum of the appropriate selectors of
{\rm(H3)}. On the specialized section $T/T'$ it is
the identity. In fact in the triangular specialized
$Z$-basis it is a triangular idempotent with diagonal
one on $D$. Its induced matrix is invertible by
unitriangularity and therefore is the identity.
It kills the specialized $S$.

As in~\cite[Equation~(6.5)]{SeriesIII}, apply an arbitrary
integral functional on the kernel lattice, working
over $\Z[t,t^{-1}]$. In the new intersection suppose
$u$ has nonzero image in $T/T'$ of least order $a$
at $t=1$. We have $a\ge1$ by the projection just
described. After removing $(t-1)^a$ choose a
representative at $t=1$ in the specialized $T$ of
the resulting nonzero section vector. Choose a finite
sum of selectors supported on $E$ acting as $p_E$
on this representative and lift it to $f$ in the
whole lattice. Then $f\circ u$ belongs to both ideals
and vanishes at $t=1$ since $S$ specializes outside $E$.
Its class still has order $a$, since the leading
section vector is unchanged. Dividing the product
by $t-1$ in both summands contradicts minimality.
This proves the inclusion after every substitution
and hence over $B$ by separation of finite supports.

Now take $F=\HH_Y[I]$ in $Z$-coordinates. An element
of $F\cap\HH_Z[\downarrow_Z D]$ belongs to the weak
primary cut, common to both orders. Modulo the strict
cut it lies in the two spans in~\eqref{eq:satjet}
extended to $\Z[\Lambda']$. The inclusion survives
extension, since the latter ring is free over $B$
by coset representatives. Thus its coefficients on
$D$ vanish. Apply Lemma~\ref{lem:idealtest} and
unitriangularity to conclude in the equal-kernel case.

Finally lift $Z$ to two orders on $\Lambda'$ by putting
opposite orders on the kernel of $\Lambda'\to\Gamma_Z$.
Both still refine $X$. Their ideals on $I$ coincide
by the case just proved. To see that they give the
canonical span at $Z$, use the primary degree zero
argument of~\eqref{eq:zerocut}, now relative to $Z$.
Indeed the transition between the two bases is over
the group ring of the new kernel, preserves the span
on $I$ in both directions and is unitriangular there.
After primary degree zero extraction and elimination
on $I$, every remaining correction would have strictly
negative exponent in both opposite orders. Thus there
is none, which proves the asserted specialization by
\eqref{eq:trans}. Taking $X$ as the last specialization
also gives the first inclusion in~\eqref{eq:satpre}.
\end{proof}

\begin{corollary}\label{cor:satinc}
Suppose the two-sided partition is constant on the
facets of a finite complete arrangement. Let $X$ lie
in the closure of a chamber $C$ and $P$ be generic in
$C$. On identifying the elements of each two-sided
$X$-cell, the preorder generated by the two-sided
preorder at $P$ is independent of $C$. It contains
the two-sided preorder at $X$.
\end{corollary}
\begin{proof}
The generic order $(X,P)$ belongs to $C$, so its
preorder agrees with that of $P$ by
Theorem~\ref{th:orders}.
For two incident chambers choose injective orders $P$ and $P'$
in the respective chambers. The orders $(X,P)$ and $(X,P')$
have zero kernel on $\Lambda$ and both specialize weakly to $X$.
Applying Theorem~\ref{th:satpre} in both directions gives
equality after identifying the elements of each $X$-cell.
\end{proof}

\subsection{Incidence of two facets}\label{sub:conjb}
Let $\mathcal C$ be a relatively open rational polyhedral
cone with fixed coordinate signs. A weight $X$ lies in its
closure if it satisfies the defining equalities and weak
inequalities. In this subsection we use the integral
hypothesis on the zero sets of $X$ and the weights in
$\mathcal C$.

\begin{theorem}[Integral filtrations under incidence]\label{th:B}
Let $Y\in\mathcal C$ and $X\in\overline{\mathcal C}$.
Suppose the two-sided partition is constant on $\mathcal C$.
For every $X$-cell $E$ on any of the three
sides, the $Y$-cells in $E$ partition it. For any generic
$P\in\mathcal C$ its Hecke module $V_E^X$ has a finite
filtration with sections
\begin{equation}\label{eq:universalfiltration}
       \bigoplus_{\substack{D\subset E\ {\rm a}\ Y\text{-cell}\\
                            \ba_Y(D)=b}} \operatorname{ev}_X V_D^P
       \qquad\text{in decreasing order of } b .
\end{equation}
The underlying inclusions split over $A_X$ and the
statement persists under every base change. When
$\ker Y\subseteq\ker X$ on $\Lambda$, the summand for $D$
can also be written $A_X\otimes_{A_Y}V_D^Y$, using the
map of parameter rings induced by the weights.
After augmentation the integral sections are
\begin{equation}\label{eq:B}
       \bigoplus_{\substack{D\subset E\ {\rm a}\ Y\text{-cell}\\
                            \ba_Y(D)=b}} \widehat V_D^Y
       \qquad\text{in decreasing order of } b .
\end{equation}
The order of the blocks has the property in
Conjecture~B{\rm(a)}. For two-sided
cells the sections preserve both actions, the product and
the involution.
\end{theorem}
\begin{proof}
Reflect both weights by a single choice of signs to make them
nonnegative. This is possible by incidence and the coordinate
signs. \cite[Theorem~6.1]{SeriesIII} gives constant partitions,
a finite list of values and a fixed form $\alpha_w\in\Lambda$
for each $\ba(w)$ on $\mathcal C$. Take $Q=(X,Y)$, which belongs to $\mathcal C$ and
specializes weakly to $X$. By \cite[Theorem~4.5]{SeriesII}
and~\cite[Theorem~4.3]{SeriesIII} its cells refine the $X$-cells and
for $w\in E$ one has
\[
       \ba_Q(w)=(X(\alpha_w),Y(\alpha_w))
               =(\ba_X(E),\ba_Y(w)).
\]
Theorem~\ref{th:transfer} at $Q\to X$ gives the filtration,
split over the coefficient ring, with the specialized $Q$-modules. Apply
Theorem~\ref{th:transport} to these cells at $Q$. Composing
the evaluations $A\to A_Q\to A_X$ gives exactly evaluation
at $X$, proving~\eqref{eq:universalfiltration}. When the
map $A_Y\to A_X$ exists, factor evaluation through $Y$
instead. Augmentation gives~\eqref{eq:B}.
The value is weakly decreasing along the $Y$-preorder
from smaller cells to larger ones. The simultaneous sign
twists give the signed statement.
\end{proof}

\begin{corollary}[Semicontinuity and integral filtrations]\label{cor:AB}
Under the integral hypothesis on all zero sets, the
arrangement of \cite[Corollary~5.7]{SeriesIII} satisfies
A{\rm(a)}. For any complete arrangement satisfying
A{\rm(a)}, in particular the smallest one, each
incidence of facets gives refinement on all three
sides and the filtrations~\eqref{eq:universalfiltration}
and~\eqref{eq:B}, whether or not generation holds.
At a source weight $Y$ the number of nonzero sections
is at most $\dim_k V_{|Y|}\le c_{\rm tor}(W)$, using
the numerator space of \cite[Section~3.3]{SeriesIII}.
Thus, under the integral hypothesis, Conjecture~A implies Conjecture~B.
\end{corollary}
\begin{proof}
Apply Corollaries~\cite[Corollary~5.7]{SeriesIII} and~\cite[Corollary~6.7]{SeriesIII}
and Theorem~\ref{th:B} on each facet. The distinct
indices of the nonzero sections are values at $Y$,
so use~\cite[Equation~(5.3)]{SeriesIII}, replacing signed weights
by their absolute values. If A holds,
\cite[Corollary~6.7]{SeriesIII} identifies the smallest
arrangement with the essential one.
\end{proof}

\begin{example}\label{ex:twoincidence}
For the infinite dihedral group, the specialization considered in
Example~\ref{ex:infdih} illustrates Theorem~\ref{th:B}. The filtration of the wall
module has two nonzero layers, indexed by the letters of smaller weight and the
alternating words containing the larger-weight letter. This remains a split
filtration of coefficient modules after any extension of the coefficient ring,
although it need not split as a filtration of Hecke modules.
\end{example}

\subsection{Chamber filtrations without P15 on the wall}
\label{sub:weakinc}

We give a second set of hypotheses for the incidence
theorem. In passing from a chamber to a wall, the
operators at the wall enter only through ordinary
multiplication in the leading ring. The following
result does not presume that weights of the wall
give the same partition.

Assume the density hypotheses of
\cite[Theorem~7.13]{SeriesIII} and any of its three equivalent
conditions. Use any arrangement as in part (2)
of that theorem. Thus we may use the smallest one.
For an incident chamber $C$ and $X\in\overline C$,
the following are the two tests.
\begin{enumerate}
\item[(i)] The rational leading rings on the
levels at $X$ are right $s$-unital.
\item[(ii)] At one weight of $C$ every column
satisfies~\eqref{eq:corneroptions}.
\end{enumerate}
There is no product spanning requirement at the
chamber weight in (ii).

\begin{theorem}[Tests at a chamber and a boundary point]\label{th:weakB}
Let $Y\in C$. Under {\rm(i)} the containment and all
filtration statements of Theorem~\ref{th:B} hold
for two-sided cells at $X,Y$. Under {\rm(i)} and
{\rm(ii)} they hold on all three sides. In each
case the chamber equivalences and the corresponding
zero-weight translations are contained in the
equivalence of the relevant multiplication graph
at $X$. Thus the two-sided graph gives the ordinary partition
if incident chamber equivalences and zero-weight translations
generate that partition. On either one-sided partition the same
conclusion holds if every chamber used in the generation satisfies
{\rm(ii)}.
\end{theorem}
\begin{proof}
On $C$ we have {\rm(T)} and {\rm(H4)} by
\cite[Theorem~4.7]{SeriesII} and~\cite[Theorem~7.13]{SeriesIII}. Thus
Theorem~\ref{th:transport} applies. On $C$ both the leading
multiplication table and the leading trace are constant by
\cite[Theorem~6.1 and Proposition~6.5]{SeriesIII}, even across a
change in the order of two values. Hence each column $D$, its
corner $B_D$ and the trace support $S_D$ are independent of the
weight, so the same is true of {\rm(ii)}.

Use $Q=(X,Y)$ and repeat the proof of
Theorem~\ref{th:B} with Theorem~\ref{th:weaktransfer},
using (i) at $X$ and, for the one-sided assertions,
(ii) at $Q$. The order reversing the kernel also
satisfies {\rm(T)} by \cite[Theorem~4.7]{SeriesII}. The
stronger containment in the multiplication graph
is part of Theorem~\ref{th:weaktransfer}. For
$g$ in the zero-weight parabolic we have
$C_{gw}=T_g C_w$ at $X$ by~\eqref{eq:zero}, hence
\[
                t_{gw}^*t_{gw}=t_w^*t_w\ne0 .
\]
Here $gw$ and $w$ have the same value since the
translation is reversible. The common product is
supported on both columns, proving that they
coincide. Invert indices for the other side.
Finally the graph equivalence is contained in the
cell equivalence by cyclic symmetry.
\end{proof}

\begin{corollary}\label{cor:weakAB}
Under the same density hypotheses suppose
Conjecture~A holds. Assume the following two
conditions.
\begin{enumerate}
\item At one point of every proper nonnegative
facet of a finite complete arrangement refining
the essential one and fixing the ordered levels,
their forms and their leading tables, the rational
leading rings are right $s$-unital.
\item At one point of every positive chamber of
the essential arrangement all columns
satisfy~\eqref{eq:corneroptions}.
\end{enumerate}
Then Conjecture~B holds, with the Hecke module
filtrations of Theorem~\ref{th:B}. A refinement fixing the ordered levels, forms and tables
exists. Both additional hypotheses can be tested at integral
points.
\end{corollary}
\begin{proof}
By A{\rm(a)} and \cite[Theorem~7.13]{SeriesIII} one can
take the arrangement of comparisons of
\cite[Theorem~7.14]{SeriesIII}, adding the essential
hyperplanes. The first test depends only on the tables and holds on
every proper nonnegative facet of the refinement.
These cover all proper nonnegative essential facets.
The essential arrangement is invariant under independent
sign changes by \cite[Remark~3.12]{BonSemi}. Thus we can
move an incident chamber and its boundary point together
to the nonnegative orthant.
Apply Theorem~\ref{th:weakB}, using sign changes,
at proper faces and Theorem~\ref{th:transport}
inside the chambers. Rationality gives integral
points on all these facets.
\end{proof}


\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{3pt}
\bibitem{BjBr}
A.~Bj\"orner and F.~Brenti, Combinatorics of Coxeter Groups, Graduate Texts in
Mathematics 231, Springer, 2005.

\bibitem{BonSemi}
C.~Bonnaf\'e, Semicontinuity properties of Kazhdan--Lusztig cells, New Zealand
J.~Math. 39 (2009), 171--192, \arxiv{0808.3522}.

\bibitem{BonnafeCells}
C.~Bonnaf\'e, On Kazhdan--Lusztig cells in type $B$, J. Algebraic Combin. 31 (2010),
53--82, \arxiv{0806.0214v2}.

\bibitem{BonnafeAsym}
C.~Bonnaf\'e, Two-sided cells in type $B$ in the asymptotic case, J. Algebra 304
(2006), 216--236, \arxiv{math/0502086v3}.

\bibitem{BonDyer}
C.~Bonnaf\'e and M.~Dyer, Semidirect product decomposition of Coxeter groups, Comm.
Algebra 38 (2010), 1549--1574, \arxiv{0805.4100}.

\bibitem{BI}
C.~Bonnaf\'e and L.~Iancu, Left cells in type $B_n$ with unequal parameters,
Represent. Theory 7 (2003), 587--609, \arxiv{math/0302037v1}.

\bibitem{CHbound}
X.~Chen and H.~Hu, Boundedness of Lusztig's $\mathbf a$-function for Coxeter groups
of finite rank, \href{https://doi.org/10.1007/s00222-026-01453-1}{Invent. Math.},
\arxiv{2503.06432v10}.

\bibitem{Gal}
\'{S}.~R.~Gal, On normal subgroups of Coxeter groups generated by standard parabolic
subgroups, Geom. Dedicata 115 (2005), 65--78, \arxiv{math/0502563}.

\bibitem{GeckMurphy}
M.~Geck, Kazhdan--Lusztig cells and the Murphy basis, Proc. London Math. Soc. 93
(2006), 635--665, \arxiv{math/0504217}.

\bibitem{Gcompute}
M.~Geck, Computing Kazhdan--Lusztig cells for unequal parameters, J. Algebra 281
(2004), 342--365, \arxiv{math/0312392v1}.

\bibitem{GeckInd}
M.~Geck, On the induction of Kazhdan--Lusztig cells, Bull. London Math. Soc. 35 (2003), 608--614.

\bibitem{Giso}
M.~Geck, On Iwahori--Hecke algebras with unequal parameters and Lusztig's isomorphism
theorem, Pure Appl. Math. Q. 7 (2011), 587--620, \arxiv{0711.2522v4}.

\bibitem{GeckRelative}
M.~Geck, Relative Kazhdan--Lusztig cells, Represent. Theory 10 (2006), 481--524,
\arxiv{math/0504216v2}.

\bibitem{GIAsym}
M.~Geck and L.~Iancu, Lusztig's $a$-function in type $B_n$ in the asymptotic case,
Nagoya Math. J. 182 (2006), 199--240, \arxiv{math/0504213v2}.

\bibitem{GrahamLehrer}
J. J. Graham and G. I. Lehrer, Cellular algebras, Invent. Math. 123 (1996), 1--34.

\bibitem{Higman}
G.~Higman, Ordering by divisibility in abstract algebras,
\href{https://doi.org/10.1112/plms/s3-2.1.326}{Proc. London Math. Soc. (3) 2 (1952),
326--336}.

\bibitem{Humphreys}
J.~E.~Humphreys, Reflection Groups and Coxeter Groups, Cambridge Studies in Advanced
Mathematics 29, Cambridge University Press, 1990.

\bibitem{KL}
D.~Kazhdan and G.~Lusztig, Representations of Coxeter groups and Hecke algebras,
Invent. Math. 53 (1979), 165--184.

\bibitem{LusztigBook}
G.~Lusztig, Hecke Algebras with Unequal Parameters, CRM Monograph Series 18, American
Mathematical Society, 2003. Revised edition (2014), \arxiv{math/0208154v2}.

\bibitem{Nystedt}
P.~Nystedt, A survey of $s$-unital and locally unital rings,
\href{https://doi.org/10.18273/revint.v37n2-2019003}{Rev. Integr. Temas Mat.} 37
(2019), no.~2, 251--260. Proposition~2.11 is Proposition~11 in \arxiv{1809.02117v2}.

\bibitem{Schensted}
C.~Schensted, \href{https://doi.org/10.4153/CJM-1961-015-3}{Longest increasing and
decreasing subsequences}, Canad. J. Math. 13 (1961), 179--191.

\bibitem{TangDom}
Q.~Tang, Domino insertion and cells in type $B$, \hexa{2611.00405v1} (2026).

\bibitem{TangP}
Q.~Tang, Lusztig's conjectures for $B_n$, $\widetilde B_n$, and $\widetilde C_n$,
\hexa{2611.00205v3} (2026).

\bibitem{TangNotes}
Q.~Tang,
\href{https://github.com/tqyqiqi1509/Lusztig-P1-P15/releases/tag/rounds-1-18}{Research
archives, rounds 1--18}, Lusztig-P1-P15, public research notes, 15 November 2026.

\bibitem{XieComplete}
X.~Xie, Conjectures P1--P15 for Coxeter groups with complete graph,
\href{https://doi.org/10.1016/j.aim.2021.107565}{Adv. Math.} 379 (2021), 107565,
\arxiv{1903.00078v2}.

\bibitem{ZAffine}
Y.~Zhang, Affine cellular filtrations and sharp parameter walls, \hexa{2612.08371v1} (2026).

\bibitem{SeriesII}
Y.~Zhang, \emph{Degree detection and the lowest cells of Coxeter groups}, companion
manuscript II (2026).

\bibitem{ZFinite}
Y.~Zhang, Integral cellular bases and wall filtrations for finite Coxeter groups,
\hexa{2612.08370v1} (2026).

\bibitem{ZS}
Y.~Zhang, Integral and Hecke-algebra semicontinuity of Kazhdan--Lusztig cells in type
$B$, \hexa{2612.03882v2} (2026).

\bibitem{ZOrder}
Y.~Zhang, The Kazhdan--Lusztig order, recursive induction and alternating paths,
\hexa{2612.03881v2} (2026).

\bibitem{SeriesIII}
Y.~Zhang, \emph{Semicontinuity of Kazhdan--Lusztig cells for finite-rank Coxeter
systems under four of Lusztig's properties}, companion manuscript III (2026).

\end{thebibliography}
\end{document}